\documentclass[11pt,letterpaper]{article}
\usepackage[margin=0.95in,top=0.95in,bottom=0.94in,headheight=15pt]{geometry}
\usepackage{amsmath,booktabs,array,xcolor,fancyhdr,hyperref,graphicx}
\definecolor{ink}{HTML}{152D41}
\definecolor{sea}{HTML}{006D66}
\definecolor{mut}{HTML}{425C6E}
\definecolor{mist}{HTML}{EAF4F2}
\definecolor{rust}{HTML}{964321}
\hypersetup{colorlinks=true,urlcolor=sea,linkcolor=sea,pdftitle={What Must Memory Preserve? Conditional Information, Revision and the Timing of Deletion},pdfkeywords={conditional coding, deletion, version 1.0, 10.5281/zenodo.25801763},pdfauthor={Justin Candler},pdfsubject={Conditional Information, Revision and the Timing of Deletion}}
\renewcommand{\arraystretch}{1.19}
\newcommand{\pagehead}[3]{\newpage\markright{#2}\hypertarget{s#1}{}\pdfbookmark[1]{#3}{b#1}{\small\bfseries\rmfamily\color{sea}#2\par}\vspace{1pt}{\LARGE\bfseries\color{ink}#3\par}\vspace{3pt}}
\newcommand{\topic}[1]{\par\vspace{4pt}{\large\bfseries\color{ink}#1\par}\nopagebreak\vspace{-3pt}}
\newcommand{\note}[1]{\par\smallskip\noindent\begingroup\setlength\fboxsep{10pt}\colorbox{mist}{\parbox{\dimexpr\linewidth-20pt}{\color{ink}#1}}\endgroup\par}

\newcommand{\go}[2]{\hyperlink{s#1}{\textrm{\textbf{#1}}\hspace{7pt}#2}}

\newcommand{\val}[1]{\textbf{\color{sea}#1}}
\newcommand{\refn}[1]{\ifnum#1>22\hyperlink{s80}{[#1]}\else\ifnum#1>16\hyperlink{s79}{[#1]}\else\hyperlink{s78}{[#1]}\fi\fi}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\finish}{\hfill\textcolor{sea}{\rule{5pt}{5pt}}}
\begin{document}\color{ink}\linespread{1.055}\selectfont
\pdfbookmark[1]{What Must Memory Preserve?}{opening}
\markright{Information theory and learning}
{\small\color{sea}\textbf{INFORMATION THEORY AND LEARNING}\par}
{\fontsize{29}{34}\selectfont\bfseries What Must Memory Preserve?\par}
{\Large\color{mut}Conditional Information, Revision and the Timing of Deletion\par}
\vspace{2pt}
{\large\bfseries Justin Candler}\quad Nous Enterprises LLC\quad {\small\href{https://orcid.org/0009-0000-8579-5495}{0009-0000-8579-5495}}
\topic{Abstract}
A learner that deletes an observation may have to reconstruct a decision it never made. How many extra bits must it keep? For finite histories, we count the distinct answer profiles compatible with each visible record. When the remaining answers are functions of the original answers, the conditional information theorem separates three sources of savings in this count. An updater can attain the new optimum exactly when its record determines both the revised observation and all remaining answers.

We apply the count to a 300-node spring learner. A one-mebibyte image supports 4,510 clock ticks under the specified replay rules. A structural update recovered two inputs in all 512 trials, yet improved search against both controls on only two of eight networks. A strict energy test saved no calls in 6,720 decisions. A statistical screen lost a necessary bit in one case.

Running majority isolates the role of the reader. Given the decision log of independent fair votes, supplying the deleted vote on each request reduces the additional fixed width from linear to square-root growth at fixed error probability strictly between zero and one. Under zero-error prefix coding, the placement of missing signs changes expected length. We bound the crossover between alternating omissions and omissions in the first block of each period by \(2.003614<\lambda_*<2.058706\) in units of block length divided by the square root of the horizon.

\topic{Contents}
{\small\renewcommand{\arraystretch}{1.06}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\go{02}{Introduction and related work}&\go{41}{Deletion with query-specific evidence}\\
\go{04}{Model and conditional information}&\go{47}{Alternation and blocks}\\
\go{08}{Finite example and the 1 MiB learner}&\go{53}{Deterministic crossover bounds}\\
\go{12}{Structural memory and search}&\go{61}{Placement and finite budgets}\\
\go{15}{Replay, bounds and verification}&\go{66}{Joint timing and the critical window}\\
\go{19}{Separation and random histories}&\go{69}{Correlated votes}\\
\go{23}{Passage times and feedback}&\go{72}{The sign at the critical scale}\\
\go{28}{Forecasts and held-out tests}&\go{75}{Discussion and limitations}\\
\go{33}{Energy certificates and failure}&\go{77}{Conclusion and citation}\\
\end{tabular*}}
\par{\small\hyperlink{s78}{References, data availability and reproduction instructions\hfill 78--80}}

\pagehead{02}{1\quad Introduction}{Reconstructing a decision after withdrawal}
Two histories can lead to the same trained system and still require different answers after a withdrawal. Consider a learner with fifteen records. At clock tick 24 a new record arrives. At tick 25 the learner revises a record. Its previous search may recommend a position directly. Otherwise the learner takes an outside integer \(u\) and uses the remainder after division by the list length. It also uses \(u\bmod 97\) to construct the training input.
\topic{Two inputs, one factual record}
Compare the real input with a second one larger by \(1,552=97\times16\). Both provide the same training component. In a list of sixteen they also select exactly the same fallback position. This remains true if the previous search chooses a position directly. The factual learner has no reason to distinguish them.

Withhold the addition, leave the clock running and ask the same learner to choose again. All four networks now fall back to a list of fifteen. Since \(1,552=103\times15+7\), the second input selects a position seven places farther along, wrapping around the list if necessary.
\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lcc@{}}\toprule
& \textbf{Input \(u\)} & \textbf{Input \(u+1,552\)}\\\midrule
Training component & \(u\bmod97\) & \(u\bmod97\)\\
With the addition, fallback & \(u\bmod16\) & \(u\bmod16\)\\
Without it, fallback & \(u\bmod15\) & \((u+7)\bmod15\)\\\midrule
Example from network 775000 & \val{Revise record 5} & \val{Revise record 12}\\\bottomrule
\end{tabular*}
\end{center}
In each pair the actual actions, lists, displacement and bank digests, and responses agreed through tick 55. After withholding the addition, the two versions returned different coordinates at every one of the next 31 probes. These four demonstrations were constructed to expose the ambiguity. They do not estimate how often it occurs.
\topic{What must a correctable learner remember?}
A reader given the factual decisions and responses receives the same record and the same request in these two histories. It must give one answer to both. At least one answer must be wrong. A longer log of the same decisions leaves the problem unchanged.

Our earlier work distinguished the influence of stored experience on search from the need to preserve a source for revision \refn{1}. Here the missing information concerns a decision the learner never made. We ask how much must survive after the learner has already carried out one correction.

Our unit of analysis is the complete set of answers a single record must support. Sections 3--4 count its possible values and determine when a corrected record can be written. Sections 5--12 test the count, first in a physical learner and then in simpler decision processes that isolate the cost of replay. Sections 13--19 vary the evidence supplied by the caller. This last comparison holds the votes and the decisions fixed.

\pagehead{03}{2\quad Related work}{What the information count measures}
\topic{Zero-error coding with side information}
Witsenhausen distinguished common side information from the harder case where only the decoder knows it \refn{2}. With a common observation, each possible observation has its own catalogue. The largest catalogue sets a common fixed width. With information hidden from the encoder, the same label can create conflicts across several catalogues. In function coding the edges join inputs with conflicting answers on a shared request \refn{33}.

The logarithm of our largest conditional range is a worst-case order-zero entropy in the nonstochastic setting of Nair \refn{3}. We use no probability law on inputs. An average code length would answer a different question. We take the elementary coding result as the starting point. Our analysis follows the catalogue through an edit, determines when the bound on its new size is attained, and asks whether an existing record can be rewritten without the original inputs.

\topic{Editing a history and deleting training data}
Retroactive data structures support changes to earlier operations \refn{4}. Historical database queries can similarly replay a modified transaction history to determine the resulting state \refn{5}. Our controller regenerates later operations from the altered state and the same outside inputs. A log of realized commands can therefore be insufficient even if it contains every command ever issued.

Ticketed learning--unlearning schemes distribute some information to the holders of examples who later request deletion \refn{6}. Cherapanamjeri et al.\ study storage lower bounds for exact unlearning, including realizability testing and the effect of restricting deletion sets \refn{7}. Gupta et al.\ study sequences of deletion requests chosen adaptively from released models \refn{8}. In our model the changing choices are made by the learner itself. The reader receives dates to suppress and no ticket returning the missing input. The reference output can be the entire trace generated in the altered world. We make no privacy guarantee about the resulting state.

\topic{A memory that changes search}
Directed aging supplies a physical example of imposed strains leaving a persistent change in a material's response \refn{9}. Here the graph and numerical optimization rules are specified by software. An edge variable can guide later search, carry evidence about an earlier input, or do both. A measurement showing that two outputs differ establishes influence. A comparison against matched controls is required to determine whether the change is useful.

Our comparison concerns an exact finite reader and a particular replay controller. The numerical storage interval does not transfer to arbitrary learning algorithms, and the simulation supplies no evidence about biological forgetting.

\pagehead{04}{3\quad Model}{The information available to a reader}
Let \(\mathcal H\) be a nonempty finite set of admissible histories. A history specifies the outside inputs and any prior withdrawals. The initial checkpoint, transition law, clock and public constants are fixed. For a question \(q\) in a common finite family \(Q\), write \(a(h,q)\) for the unique required answer. Define the \emph{answer profile}
\[
              A(h)=(a(h,q))_{q\in Q}.
\]
An entry may be a record list, a numerical observation or a whole message trace. Asking for all answers means being able to return any one on request. There is no obligation to store the vector explicitly.

The reader sees evidence \(C(h)\). The writer may inspect the history when preparing a supplementary label \(e(h)\). A code of size \(k\) consists of a label in \(\{1,\ldots,k\}\) and a decoder \(D\) satisfying
\[
               D(C(h),e(h),q)=a(h,q)\qquad (h\in\mathcal H,\ q\in Q).
\]
The cost is the maximum fixed width of the label. We charge the visible state separately when measuring a physical implementation. Public catalogues and temporary computation are free in the abstract count.

\topic{Lemma 1. Conditional catalogue size}
Write \(K(A\mid C)\) for the minimum number of labels. Over attained values of \(C\),
\[
 K(A\mid C)=\max_c |\{A(h): C(h)=c\}|,\qquad
 \bits(A\mid C)=\ceil{\log_2 K(A\mid C)}.                 \tag{1}
\]
\textit{Proof.} At a fixed reading \(c\), two different profiles disagree on a question. The same label would make the decoder give one answer to both histories. Conversely, order the distinct profiles at each reading and store the profile's rank there. The decoder uses \(c\) to select the catalogue and the rank to select its entry. One label means zero extra bits. \finish

\topic{What changes on correction}
A fixed, publicly known edit replaces \(C\) with \(Z\) and \(A\) with the remaining profile \(B\). Assume \(B=f(A)\) for a known map \(f\). For example, every remaining question may translate to an original question. Nothing here requires that \(Z\) be a function of \(C\), or that \(Z\) reveal the old reading.

With \(C\) held fixed, \(f\) can merge profiles and cannot create additional ones. Replacing \(C\) with \(Z\) can put previously separated profiles in the same catalogue. The next result quantifies the interaction.

\pagehead{05}{4\quad Main result}{The conditional information theorem}
Fix a repaired reading \(z\). Let \(I_z=\{C(h): Z(h)=z\}\) and \(m_z=|I_z|\). For each compatible old reading \(c\in I_z\), form two sets
\[
 P_c=\{A(h):C(h)=c,\ Z(h)=z\},\qquad T_c=f(P_c).
\]
The dependence on \(z\) is implicit. Let \(k=K(A\mid C)\) and let \(q_z\) be the number of labels needed locally after repair. Each \(P_c\) contains at most \(k\) old profiles.

\topic{Theorem 1. Exact cost and equality}
The new optimum is \(K(B\mid Z)=\max_z q_z\), where
\[
 q_z=\left|\bigcup_{c\in I_z}T_c\right|\le m_z k.                     \tag{2}
\]
The following nonnegative integers account for the entire gap.
\begin{align*}
 S_z &= \sum_c (k-|P_c|) &&\text{unused positions in the old catalogues},\\
 L_z &= \sum_c (|P_c|-|T_c|) &&\text{mergers within an old reading},\\
 O_z &= \sum_c |T_c|-q_z &&\text{overlap across old readings}.
\end{align*}
Then
\[
                   m_z k-q_z=S_z+L_z+O_z.                           \tag{3}
\]
Equality in (2) holds exactly when each compatible reading contributes \(k\) old profiles, \(f\) is injective on each \(P_c\), and the \(T_c\) are pairwise disjoint. In that case the repaired reading and remaining answers uniquely determine \((C,A)\).

\textit{Proof.} The union in (2) is precisely the set of attainable remaining answer profiles at \(z\). Apply Lemma 1, then add and subtract the two sums of cardinalities. The three terms are nonnegative by the definition of \(k\), the image bound and the union bound. The three equality conditions follow by setting each term to zero. Disjointness identifies the old reading, and injectivity there identifies the old profile. \finish

\topic{How much ambiguity can remain near equality?}
Put \(\delta=m_z k-q_z\). Count the pairs \((c,a)\) with \(a\in P_c\) mapping to each attained remaining profile \(b\), and call this multiplicity \(r_b\). Then
\[
           \sum_b(r_b-1)=L_z+O_z=\delta-S_z .
\]
At most \(\delta-S_z\) remaining profiles have multiple preimages. At most \(2(\delta-S_z)\) old pairs lie in those groups, since \(r\le2(r-1)\) for \(r\ge2\). This counts distinct pairs. It gives no probability guarantee and says nothing about recovering details already absent from \(A\).

\pagehead{06}{4.1\quad Recoding}{Can the learner rewrite the code it has?}
Theorem 1 lets the original writer inspect a history. At correction time that history may be gone. A cheaper post-edit description is useful only if the system can produce it from what remains.

\topic{Theorem 2. Exact recoding from a fixed record}
Let \(R(h)\) be everything available to the updater before it overwrites memory. An updater receiving \(R\) alone can output the correct \(Z\) and a label of size \(p\) sufficient for \(B\) if and only if
\[
 \begin{split}
 R(h)=R(h')&\ \Longrightarrow\ Z(h)=Z(h')\ \text{and}\ B(h)=B(h'),\\
 p&\ \ge K(B\mid Z).
 \end{split}                                                        \tag{4}
\]
\textit{Proof.} Equal records produce equal outputs. The decoding requirement then forces equal remaining profiles. The second condition follows from Lemma 1. Conversely, tabulate the unique pair \((z,b)\) for every attained \(R\). Return \(z\) and the rank of \(b\) among the distinct profiles at \(z\). No choice of the original hidden history is needed. \finish

For an exact old record \(R=(C,e)\), the decoder determines \(A\), hence \(B=f(A)\). If \(Z\) is also determined by \(A\), the optimal new width is attainable from the old record. If the updater receives \(Z\) independently, apply (4) to \((R,Z)\). Both conclusions are existence statements. Enumerating the catalogue may be impractical.

\topic{Why equality in bits can mislead}
Suppose two old readings each allow three profiles. Their images are \(\{a,b,c\}\) and \(\{c,d,e\}\) at one repaired reading. Equation (3) gives \(S_z=L_z=0\) and \(O_z=1\). Both five labels and the bound of six require three bits. Nevertheless, seeing \(c\) leaves the old reading ambiguous. The equality test in Theorem 1 uses label counts.

\topic{Application to permanent withdrawals}
Let \(F(h,M)\) be the observed endpoint after replay with dates \(M\) blanked. Allow all subsets of the clock list, including the empty set. For an existing commitment \(M\), the reader answers every query \(Q\) with \(F(h,M\cup Q)\). If a later commitment is \(N\supseteq M\), the new query \(Q\) translates to the old query \(N\cup Q\). In particular the repaired reading \(F(h,N)\) is the old answer at \(N\). This gives both conditions on the first line of (4) for any exact old record.

\note{\textbf{Why timing matters.} Suppose an old record identifies \(i\) and the decoder alone will later see an unordered pair \(\{i,j\}\). If every pair is possible and the remaining question asks for \(i\), one bit suffices when the writer sees the pair. Without it, every two values of \(i\) need different labels because they could share that pair. This is the side-information distinction in \refn{2}.}

\pagehead{07}{4.2\quad Sharpness and erasure}{How a withdrawal can raise the cost}
\topic{A three-clock construction that attains the bound}
Fix any positive integers \(m,k\). The first input sets a switch, the second contains a pair \((i,j)\) with \(m\) possibilities for \(i\) and \(k\) for \(j\), and the third closes a cover. Each clock may be suppressed. The fixed reader reports an empty display if the pair never arrived. Otherwise an open cover displays the pair, and a closed cover displays \(i\) if the switch is on or a common mark if it is off.

Consider histories with all three inputs present. Before correction \(i\) is visible. Suppressing the cover reveals \((i,j)\), so at fixed \(i\) we need exactly \(k\) labels. Now suppress the switch permanently. All histories have the same display. Removing the cover still reveals the pair. We need exactly \(mk\) labels, attaining (2) for an actual withdrawal.
\begin{center}\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lccc@{}}\toprule
& Current reading & Remove cover & Extra labels\\\midrule
Before commitment & \(i\) & \((i,j)\) & \(k\)\\
Switch suppressed & Common mark & \((i,j)\) & \val{\(mk\)}\\\bottomrule
\end{tabular*}
\end{center}
Set \(m=2^n,\ k=1\). The extra cost rises from zero to \(n\) bits. The old display also grows with \(n\). This construction moves the burden from visible evidence to the supplementary code. It implies no increase in total necessary storage.

\topic{Proposition 3. The last surviving clock}
Fix a clock list and a known withdrawal mask. Allow all further suppressions and unrestricted input tapes. The current endpoint suffices for every deterministic learner, initial state, blank law and terminal observation exactly when at most one distinct clock remains unsuppressed. Each reader knows its learner and initial state.

\textit{Proof.} With one clock, the question either leaves its input in place or blanks everything. Return the present endpoint or the known all-blank endpoint accordingly. The same rule handles zero surviving clocks. If two distinct clocks remain, let a learner report whether it saw any pulse. Blanks and nonpulse inputs do nothing. A pulse on the first clock and a pulse on the second in separate histories produce the same present reading. Suppressing the first clock distinguishes them. \finish

The quantifier over learners matters. Some learners need no extra information even with many surviving events. The guarantee concerns terminal observations. Undoing a permanent withdrawal, asking for the old trace or changing the observation law can invalidate it.

\pagehead{08}{5\quad A finite test}{Two corrections worked out}
At the checkpoint on page 2, suppress neither action, the addition, the revision or both. The answer in this section is the ordered list of live records at the end. On each network, each date admits a 64-bit word or a blank.

\topic{Counting the alternatives}
There are 97 addition residues and one blank. If the addition is blank, an ordinary revision can expose \(97\cdot15\) possibilities. If the addition is present and the search recommends no row, the revision word may be read modulo 16 with the addition and modulo 15 without it. Together with its training residue, this gives \(97\cdot16\cdot15\) possibilities. A direct recommendation removes the factor of 16. Each branch also permits a blank revision.

All 97 additions led to fallback on network 775000. On 775003, 74 led to fallback and 23 gave a direct choice. Without the addition both networks fell back. Enumerating these cases gives 2,259,713 and 1,757,738 profiles respectively. Removing the revision exposes the first input. Removing the addition exposes the shorter-list target.

The revision can overwrite the new record. On 775000 the feedback term in the surviving token (Section 6) leaves at most two compatible additions. On 775003 feedback is zero and 87 additions permit the overwrite. Each allows fifteen targets without the addition. The largest catalogues at one observed list therefore contain 30 and 1,305 profiles. The graph with fewer total profiles needs more supplementary bits.

\topic{Replacing the evidence}
Each cell gives widths in bits for 775000 and 775003. Holding the original evidence fixed isolates the effect of restricting questions. With the repaired list, Proposition 3 applies.
\begin{center}\small
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lcc@{}}\toprule
Permanent suppression & Keep the original list & Use the repaired list\\\midrule
Neither & 5 / 11 & 5 / 11\\
Addition & 4 / 4 & \val{0 / 0}\\
Revision & 1 / 7 & \val{0 / 0}\\
Both & 0 / 0 & 0 / 0\\\bottomrule
\end{tabular*}
\end{center}
\topic{Reusing the bytes}
We tested 1,455 profiles across six ambiguous endpoints. A one-mebibyte (1 MiB) file reserved 1,008 bytes for the header, anchor and current list. The extra label occupied one or two bytes. After each of 2,910 first corrections, we overwrote its exact location with unrelated data, reopened the file and checked both remaining answers. All \val{5,820} agreed with replay. The unrelated bytes survived the second correction.

This test used a compact list representation. The file length stayed fixed. It establishes reusable space under the stated questions. Undo rights, secure erasure and durable recovery from an interrupted write require separate guarantees.

\pagehead{09}{6\quad Computational demonstration}{A learner with one mebibyte of storage}
\textbf{Equation (3) in the solver.} On 775000, withdraw the revision and fix one surviving addition. Before the edit there were \(m_z=1+97\cdot16=1{,}553\) possible lists at that repaired reading. One had a blank revision. The other 1,552 each allowed fifteen shorter-list choices. Thus \(23{,}281\) old profiles contribute. Every remaining answer is fixed. With \(k=30\), the unused positions, mergers and overlap are respectively \(23{,}309\), \(21{,}728\) and \(1{,}552\). Their sum is \(1{,}553\cdot30-1\), leaving one label and zero bits.

We now ask for a more demanding answer. A question can suppress any subset of retained dates and request the \emph{full issued trace}. This includes the action, target and version where applicable, training token even on a drop, and a null at every blank. The public graph, solver law and checkpoint determine lists and probes from those commands.

\topic{Controller and intervention}
The learner stores at most sixteen ordered records in a 300-node spring network. An addition at capacity evicts the oldest record. Revision updates the target in place and increments its version. A drop removes it. Starting at zero, the first sixteen clocks are additions. The next eight actions repeat in this order
\[
    \text{add, revise, drop, add, revise, add, revise, drop}.
\]
An empty list forces an addition. An ordinary input \(u_t\) produces the token
\[
        3{,}000{,}000+100{,}000t+1{,}000(u_t\bmod97)+\eta_t .
\]
The offset \(\eta_t\) is zero on odd graph seeds and at time zero. Otherwise it is a fixed function of the previous probe's coordinate digest, in the range 0 to 999. A nonnegative probe slot selects a target directly. A negative slot triggers fallback modulo the live count. A blank leaves the records unchanged and runs the dated probe. Later choices use the new path's probes and the original outside inputs.

\topic{The storage boundary}
One mebibyte (MiB) is 1,048,576 bytes. A single writer alternates two equal images. Only the current image supplies evidence to the reader. The other stages a replacement.
\begin{center}\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lr@{}}\toprule
Per-image allocation & Bytes\\\midrule
Conventional solver, bank, exceptions and control at maximum size &513,140\\
Replay header and sixteen reserved checkpoint descriptors &584\\
History field, including prior suppression marks &\val{10,564}\\\midrule
Total &524,288\\\bottomrule
\end{tabular*}
\end{center}
The history field has 84,512 bits. The count excludes transient solver memory and public software. It forbids reading a retired image, an output log, spare padding or a history-dependent checksum as an extra channel. These restrictions define the implementation whose limits we measure. They leave open other ways to allocate the same file.

\pagehead{10}{6.1\quad Information bounds}{How to expose one choice at a time}
Let \(w_H\) be the least fixed supplementary width for every admissible window of length \(H\) under Section 6. The public context includes the graph, clock and starting checkpoint. Visible evidence includes the final records and the numerical state reconstructed from them. Prior blank positions belong in the history field. The lower bound uses one context. The upper construction covers all contexts under the specified replay law.

\topic{A common family of distinguishable histories}
Take network 775005, an empty start and a window beginning at zero. Keep the first seventeen inputs active and equal to zero. They are scheduled additions. To examine a later date \(t\), retain a chosen subset of those additions and suppress every intervening active operation before \(t\). The preceding probe now sees a known bank at a known date, irrespective of the variable inputs.

For each non-addition date let \(S_t\) collect the list lengths for which such a probe produced a negative slot. Set \(S_t=\emptyset\) at scheduled additions. Choose the word at each active variable date independently in \(0,\ldots,d_t-1\), where
\[
                 d_t=\lcm(\{97\}\cup S_t).
\]
Two different words disagree modulo 97 or at some witnessed length. In the first case the issued token exposes the difference. In the second, the witnessing question exposes a different target. All the distinguishing questions use the same seventeen known additions. This is why the product counts simultaneous choices even though different questions examine different branches.

\topic{From distinct profiles to extra bits}
Write \(P=\prod_{t=17}^{H-1}d_t\). Choose exactly \(b\) blanks among \(a\) scheduled additions after the prefix and before the final 256 clocks. Every removed factor is 97. Fill those positions first and then withdraw them to keep the operation count fixed. Two different blank sets are separated by suppressing tick zero in both histories and reading null versus active commands. For equal sets, suppress only still-active predecessors in the isolating test. All these requests can be made as successive single suppressions. With \(E\) an upper bound on the possible terminal readings, Lemma 1 gives
\[
              W=P\binom{a}{b}/97^b,\qquad E\,2^{w_H}\ge W .           \tag{5}
\]
This proves that some reading has a large catalogue. It does not identify a particular hard endpoint. The seventeen dates must still be editable. The initial window suffices to constrain a universal guarantee even if those witnesses disappear after rollover.

\pagehead{11}{6.2\quad Implementation results}{How much history fits?}
At \(H=4{,}510\), 2,391 of 2,808 later non-addition dates reached the full radix \(69{,}909{,}840=\lcm(97,1,\ldots,16)\). Smaller witnessed sets still give valid factors. For the stronger lower bound we chose sixteen prior blanks among 1,589 eligible additions. Every history in the family uses the same number of operations.
\begin{center}\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lr@{}}\toprule
At 4,510 ticks & History bits\\\midrule
Lower bound using only the 97 token choices at each date &29,546\\
Lower bound using witnessed choices, all dates active &76,770\\
Lower bound allowing sixteen prior blanks &\val{76,790}\\
Sufficient width using the visible endpoint &\val{84,504}\\
Allocated width &84,512\\\bottomrule
\end{tabular*}
\end{center}
The first row varies every date. The next two fix the seventeen prefix inputs. Section 8.1 constructs the upper code. Section 8.2 bounds \(E\) and gives the horizon exclusion. These are integer calculations conditional on deterministic, total replay and the measured fallback branches. The minimum remains uncertain by 7,714 bits. The lower end is 90.87\% of the sufficient width.

\topic{Where the gain came from}
A uniform 27-bit field reaches 3,130 ticks. Reserving less space for additions reaches 4,333. Jointly packing the scheduled possibilities reaches 4,502. Tracking reachable counts, reading recent tokens and ranking compatible suffixes then give 4,505, 4,506 and 4,510. Thus 1,372 of the 1,380 additional ticks came from the schedule and packing. The final eight show the additional benefit of exploiting the state that the learner already stores.

\topic{What was executed}
A sparse 4,510-tick numerical repair and eight subsequent appends matched a separate replay. A dense comparison used 330 ticks. Synthetic complete graphs tested maximum byte occupancy. The ranked encoder was exercised on 432 encodings covering 1,041,084 positions, including 204 full windows. These tests establish different properties. A dense numerical repair at maximum occupancy for 4,510 ticks remains untested.

\note{The longest window supportable for every admissible stream under this allocation lies between \textbf{4,510 and 4,965 ticks}. At 4,511 the known upper code has no guarantee. At 4,966 the lower bound rules out every code using just this field.}

\pagehead{12}{7\quad Structural memory}{Can the physical state preserve the inputs?}
The replay code deliberately retains outside inputs. Suppose instead that a spring receives only the states visited by the solver. Two facts matter in the example on page 2. One is the overwritten record. The other is the target that a shorter list would have selected.
\topic{Retaining a trace of an earlier state}
We let each spring keep a quarter of its displacement just before the revision and take three quarters from the rebuilt state. No spring receives an event identifier, a time address or the alternative choice. This is a deliberately chosen persistence rule. The intervention affects the revision under study.

On eight further networks we tried all 97 addition residues. We fixed the revision word modulo 97 at zero and modulo 16 at fifteen. In six of 776 cases the learner revised an older record. The remaining 770 overwrite cases gave the following counts. Each comparison conditions on the network, starting checkpoint and final ordered list.
\begin{center}\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lr@{}}\toprule
Evidence available to the reader & Predecessor classes\\\midrule
Current list alone &369\\
List and ordinary selection from the changed field &370\\
List and a trace based only on winning shapes &668\\
List and the resulting probe coordinates &759\\
List and the persistent displacement &\val{770}\\\bottomrule
\end{tabular*}
\end{center}
The first sixteen springs sufficed to identify every eligible predecessor against a regenerated catalogue. This is fragile. Two projected signatures on one graph were only \(5.84\times10^{-7}\) apart in maximum coordinate difference. An error of that size can substitute one for the other, although two simple alternating noise tests passed.
\topic{The missing input cannot be learned from this experience}
The revision input can still take all fifteen remainders modulo 15. For each predecessor the fifteen cases present identical factual experience to the learner. Withholding the addition makes them select fifteen different records. Even a perfect trace of the visited states leaves \val{four more bits} necessary and sufficient for this restricted family of 11,550 answer profiles.

A deterministic rule given the same observations at every step must end in the same state. More springs cannot overcome that restriction. Under a uniform choice among those fifteen possibilities, even independent randomization cannot raise success above \(1/15\). Giving the learner access to the original input before it is discarded changes the result.

\pagehead{13}{7.1\quad Selecting a shared update}{Two overwritten records, one update}
What happens when the information needed later really did reach the learner? In a separate four-write protocol, we added two records and then revised each in turn. The two starting inputs each had eight levels. Both revisions were fixed and named their targets. Every one of the 64 histories ended with the same list. Withdrawing either revision exposes one old input. Withdrawing both exposes the pair. Exactly six bits distinguish these pairs in a catalogue.

\topic{Selecting the rule before testing it}
Each spring accumulated a local quantity using \(h\leftarrow\lambda h+x\), starting at zero. We tested \(\lambda=0,0.25,0.5,0.75,1\) on four development networks. For \(x\) we used the displacement, its increment, the winning shape's scaled extension, the starting shape's scaled extension or their average. We ranked the 25 rules by the smallest distance between pairs of sign patterns on the first 256 springs. Ties favored the larger mean minimum distance, then menu order. Of the best three, we chose the lowest mean energy on the four even diagonal pairs per development graph.

The selected rule had \(\lambda=1\). Its input was the average of the starting and winning spring extensions, each scaled by 0.02. After the fourth write we kept just the sign at each spring in the existing displacement array. Search used the ordinary displacement reconstructed from the bank plus a shift of \(+0.002\) or \(-0.002\). The same rule applies at every spring and write.

\topic{Testing recovery and search separately}
On eight held-out networks we reopened a 1 MiB image after each write. The largest active slot used 190,684 bytes. A reader chose the closest regenerated pattern by counting sign disagreements. The checks below used all 64 histories per network.
\begin{center}\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lr@{}}\toprule
Test & Result\\\midrule
Correctly distinguished input pairs & \val{512 / 512}\\
Canonical state matching replay & \val{1,536 / 1,536}\\
Smallest separation on the 256 signs & 16\\
Successful single-sign error checks & 131,072 / 131,072\\
Networks improving on both search controls & 2 / 8\\\bottomrule
\end{tabular*}
\end{center}
Distance sixteen protects the readout against any seven sign flips on this catalogue. Seven rules separated every pair. Accumulating the starting shape alone gave greater minimum distance, 28. An update retaining only the current displacement left one pattern.

\note{The 1,536 checks compare edited lists, bank, canonical displacement and exceptions. They do not test the learned sign field after editing or any subsequent decision. The reader knew the input family. Each stored sign occupied a binary64 value.}

\pagehead{14}{7.2\quad Search performance}{Recovery and search performance}
We scored the same probe with the tested shift active, with the shift removed (off), and with it rotated cyclically by 113 edges. The bank, canonical displacement and scoring objective were common. Rotation preserves the multiset of shifts while disrupting their placement. The unit of comparison is one graph. A negative difference favors the active shift.

The assigned and selected rules required lower average energy against both controls and joint wins on at least seven of eight graphs. The persistence panel was descriptive. The rules and their controls are specified in Section 8.3.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
&\multicolumn{2}{c}{Mean active minus} &\multicolumn{2}{c}{Wins out of eight}\\
Update & Off & Rotation & Off / rotation & Both\\\midrule
Assigned coordinates & \(-0.099\)&\(-0.429\)&4 / 7&3\\
Persistent displacement & \(+1.025\)&\(-0.370\)&3 / 5&3\\
Selected rule & \(-2.538\)&\(-0.445\)&4 / 4&\textcolor{rust}{2}\\\bottomrule
\end{tabular*}
\end{center}
\topic{The eight held-out graphs for the selected rule}
{\small Each bar is the mean difference over 64 input pairs. Both columns use the same scale. Bars extend left for improvement and right for deterioration.}
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcrcr@{}}\toprule
Graph&\multicolumn{2}{c}{Active minus off}&\multicolumn{2}{c}{Active minus rotation}\\\midrule
\val{775310}&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(2.939,2.4){\color{sea}\rule{84.061pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$-14.010$&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(61.757,2.4){\color{sea}\rule{25.243pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$-4.207$\\
775311&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(87.000,2.4){\color{rust}\rule{12.945pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$+2.158$&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(87.000,2.4){\color{rust}\rule{5.409pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$+0.901$\\
775312&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(60.886,2.4){\color{sea}\rule{26.114pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$-4.352$&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(87.000,2.4){\color{rust}\rule{7.427pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$+1.238$\\
\val{775313}&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(36.501,2.4){\color{sea}\rule{50.499pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$-8.417$&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(86.638,2.4){\color{sea}\rule{0.362pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$-0.060$\\
775314&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(69.883,2.4){\color{sea}\rule{17.117pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$-2.853$&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(87.000,2.4){\color{rust}\rule{2.393pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$+0.399$\\
775315&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(87.000,2.4){\color{rust}\rule{3.633pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$+0.605$&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(65.607,2.4){\color{sea}\rule{21.393pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$-3.566$\\
775316&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(87.000,2.4){\color{rust}\rule{26.011pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$+4.335$&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(87.000,2.4){\color{rust}\rule{17.835pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$+2.972$\\
775317&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(87.000,2.4){\color{rust}\rule{13.398pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$+2.233$&\begin{picture}(118,10)\put(0,4){\color{mist}\rule{117pt}{.7pt}}\put(79.584,2.4){\color{sea}\rule{7.416pt}{4pt}}\put(87,0){\color{mut}\rule{.6pt}{9pt}}\end{picture}&$-1.236$\\
\bottomrule\end{tabular*}
\end{center}
Relative to off, rotation itself lowered energy by 2.093 units on average. Much of the apparent gain was therefore also available after scrambling the shifts. The median graph difference for active versus rotation was \(+0.169\).

Dropping one graph at a time left every mean difference versus off negative, from \(-3.519\) to \(-0.899\). Against rotation the range was \(-0.933\) to \(+0.093\). Omitting 775310 or 775315 reversed the sign. We retain both graphs. These sensitivity checks describe eight graphs, without a population confidence claim.

\pagehead{15}{8\quad Implications for replay}{What a replay guarantee requires}
\topic{An edit can destroy a useful distinction}
A learner can lose access to a fact while remaining responsible for answers that depend on it. In the covered-pair example, removing the switch eliminates the reading \(i\) but leaves the obligation to reveal the pair if the cover is later removed. In the two-tick solver, the repaired list instead supplies every answer except the known all-blank result. The same act of permanent withdrawal can move the supplementary cost in either direction.

The equality condition in Theorem 1 explains when the first effect is as large as possible. The remaining answers must then distinguish all the old readings within the repaired group. This concerns an entire answer profile. It does not imply that any single question exposes a past record or that an observer can reconstruct private inputs in general.

\topic{What the numerical comparison rules out}
The selected update demonstrates that a uniform local rule can retain distinctions that were actually present in its inputs. We chose the rule partly for recovery and supplied a reader that knows the finite input family. Neither spontaneous emergence nor generalization to unseen input levels follows. The rule with the largest test separation used the starting shape alone. The held-out energy panel does not compare the selected rule with all other finalists.

The search test asks whether the stored shifts help immediately on a fixed problem. Its failure is consequential. A design decision based on mean improvement over an unshifted baseline would favor the selected update. The rotated comparison and graph-level results give little support for attributing that improvement to the placement of the remembered information. Independently evolving control policies, latency and equal total resource costs remain unmeasured.

\topic{Earlier search failures}
In the matched retrieval test \refn{1}, both methods picked the same incumbent on 631 of 684 queries. Only 14 of 114 graphs improved. None cleared the required \(0.25\%\) gain. A \href{https://github.com/nousentllc/nous-memory-research/tree/14b75ae5d7a800e66e88c1812ffb9e9f51d038e6/research/morphogenetic-memory/VI-02/waves-d-e-v1/D}{separate test with changed objectives} found lower mean energy on 69 of 114 graphs, yet only 27 cleared that margin against a requirement of 68. Different policies and graph samples preclude pooling these results. Each failure shows why a small favorable mean is insufficient to justify a new memory mechanism.
\topic{Conclusion}
For exact correction, preserve the distinctions that a permitted future question can expose after accounting for what the reader will still know. With an error allowance, Sections 9 and 10 weight the distinctions by probability. Section 11 tests whether their cost can be predicted before a correction.

For this solver the compact replay code is the practical reference. It guarantees a 4,510-tick window under the specified allocation. The exact limit remains open. A structural alternative has a separate burden of evidence. It must keep the required distinctions and improve ordinary search at a comparable cost. The tests here establish conditional recovery on the specified tasks and leave the search advantage unproven.

\pagehead{16}{8.1\quad Constructive encoding}{Why 84,504 bits suffice}
Let \(M=\lcm(97,1,\ldots,16)=69{,}909{,}840\) and \(A=M/97=720{,}720\). A blank has its own symbol. For an ordinary action, store the residue needed by every reachable use of that input. Recomputing the preceding probe supplies the direct slot or the instruction to fall back. If an input can be read modulo any of several counts, its remainder modulo their least common multiple suffices.

\topic{A.1\quad The earlier part of the window}
Start from the checkpoint count. Propagate a set of counts by including both holding the count and performing each scheduled action, forcing an addition at zero. A prior blank permits only the hold. Further suppressions only restrict these sets. At rollover the oldest action enters the checkpoint, restricting the remaining paths again. A representative of each residue therefore suffices for subsequent rewrites. This yields the possible counts before each date. For the radix use one plus the least common multiple of 97 and all positive counts at a scheduled non-addition. At an addition the radix is 98.

Use the earliest symbol as the least significant digit. Decoding its residue tells us whether to advance the set of counts before reading the next digit. Omitting prior blanks in the bound enlarges the count sets and can only increase each radix. The product therefore bounds the integer plus one. The first 4,318 positions of a full window require at most 81,000 bits. Windows shorter than 288 ticks use this method alone.

\topic{A.2\quad Conditioning the last 192 positions}
A live token reveals its last write date and residue modulo 97. Let \(v\) be the number written in the suffix. At most \(v\) final births can be from that suffix. Track a lower bound \(b\) on surviving suffix births from zero. An active scheduled addition raises \(b\) by one up to 16. Every scheduled drop lowers it by one down to zero, even on a blank. Other dates leave it unchanged. Oldest-first eviction can remove a suffix birth only when all sixteen records were born there. Forced additions can only help.

There are 72 scheduled additions. Let \(C_v\) count their strings ending at \(b\le v\), weighting each active addition by 97 and a blank by one. A visible scheduled addition fixes its residue and status. Each visible other date needs only \(A\) residues, since \(A\) is coprime to 97. Thus the tail count is at most
\[
                  \left\lfloor C_v(M+1)^{120}/97^v\right\rfloor .
\]
Rank the suffix by the counts of legal continuations, given the endpoint. Multiply the prefix bound by the tail bound before rounding. The maximum combined logarithm at 4,510 is 84,503.888331 to six decimal places. Its ceiling is 84,504. The calculation checks all initial counts and clock phases, and 5,814 local transitions for the birth invariant.

\pagehead{17}{8.2\quad Lower certificate}{How much can the endpoint disclose?}
The lower construction uses the odd graph seed 775005, so the offset in every token is zero. At fixed graph, clock, sequence number and starting state, chronological training from the ordered descriptors determines the canonical numerical state. It suffices to bound the number of possible ordered terminal lists.

\topic{B.1\quad A finite description of the survivors}
Keep the last 256 ticks active. The list-size recurrence, checked from all seventeen incoming counts, ends at fifteen or sixteen records depending on phase. In the last 128 clocks there are 48 additions, 32 drops and 48 revisions. An older survivor would prevent the eviction of any younger birth under oldest-first eviction. At least sixteen younger records would survive alongside it, exceeding capacity. Thus every survivor was born in these 128 clocks.

In any suffix containing \(a\) additions and \(d\) drops, at least \(\min(n,\max(0,a-d))\) of the \(n\) terminal records were born there. Either an older survivor protects the younger births, or all \(n\) survivors are new.

\topic{B.2\quad The counting recurrence}
Scan the 128 dates backwards. Start with weight one at \((s,p,r)=(0,0,0)\), counting assigned survivor births, unmatched final revision dates and charged revisions. Each date permits an unchanged branch. A revision can also open a pending match, increasing \(p,r\) by one each. An addition can also do either of the following.
\begin{itemize}\renewcommand\labelitemi{\ensuremath{\bullet}}\setlength{\itemsep}{1pt}\setlength{\topsep}{2pt}
\item Record an unrevised survivor by increasing \(s\) by one.
\item Match a revised survivor to one of \(p\) pending dates. Multiply weight by \(p\), increase \(s\), decrease \(p\), and add \(v-1\) to \(r\) for each possible positive version \(v\).
\end{itemize}
Enforce the suffix birth floor, \(s+p\le n\), and \(r\) at most the number of revisions already scanned. Each assigned survivor's revisions lie in the scanned suffix, as do unmatched final edits. Sum weights at \(s=n,p=0\) and multiply by \(97^n\). This overcounts infeasible placements and so gives a valid upper bound \(E\). A second forward count agreed for all eight phases.

\topic{B.3\quad Excluding longer windows}
Equation (5) gives 84,514 bits at 4,966 with 17 blanks among 1,760 dates. At 4,967 the all-active family alone requires 84,515. With seventeen blanks even the largest phase bound on \(E\) forces 84,531. Keep this last family and append independent 97-way choices. The same bound on \(E\) applies, excluding all longer legal windows.

\pagehead{18}{8.3\quad Verification}{Formal coverage and numerical methods}
\topic{C.1\quad What the proofs establish}
The formal development uses Lean 4.34.1. The earlier \textrm{Mem06.Reach.endpoint\_minimum} gives the terminal version of the conditional count. The following names are in \textrm{Mem06.Residual}. All 15 modules passed replay in three groups after a combined run timed out. Nanoda and con-ron checked one export of the six new results.

{\small
\textbf{Theorem 1.} \textrm{coarsening\_bound} handles translated queries. \textrm{joint\_product} bounds the pair of old reading and remaining profile when the old profile determines the new one. \textrm{saturation\_recovers} establishes recovery of the old reading at equality for a uniform compatibility bound. Restricting the history type to a fixed repaired group gives the local version. The three-term identity, near-equality count and general three-clock example are paper proofs.

\textbf{Theorem 2.} \textrm{recodes\_iff} establishes (4) in terms of feasibility. \textrm{with\_new\_iff} handles a supplied reading and \textrm{nested\_recode\_iff} proves the nested-mask application. These are existence results. The abstract decoder may use classical choice.

\textbf{Proposition 3 and size bounds.} \textrm{universal\_iff} gives the one-clock threshold. \textrm{Gate.unbounded} proves a family with the increase from zero to \(n\) bits. \textrm{bit\_bound} supplies the counting implication behind (5). The numerical witnesses, byte layout and solver are outside these proofs.\par}

\topic{C.2\quad Experimental protocol}
For an edge \(e=(i,j)\) of a seeded random graph, put \(r_e(X)=(\|X_i-X_j\|^2+10^{-24})^{1/2}\). Each possible edge is sampled with probability one half. The array \(q\) specifies target lengths. The score is \(E_q(X)=\tfrac12\sum_e(r_e(X)-q_e)^2\). A first pass uses \(q+d\). The solver compares the resulting proposal, a fresh start and bank entries at \(q\), perturbs the incumbent and refines at \(q\). It keeps the better score. The slow offset updates by \(0.02(r_e(V)-1-d_e)\) using the refined endpoint \(V\), even if it loses.

The assigned rule stored input residues as calibrated shifts at designated spring coordinates. Its panel used seeds 775006--775013 and 331 paired probes per graph. Only the active policy drove later choices. Persistence used 775200--775207. Selection used 775300--775303 for development and 775310--775317 for evaluation. These are internal simulations with shared software and repeated histories. Trial definitions were recorded locally. The leave-one-out comparisons are retrospective.

A value of zero in the local accumulator counted as a positive sign. For the selected rule, the test of search value used the final probe only. Each graph contributed its mean across 64 histories. The three panels used distinct graphs and protocols. Pooling their graph counts would change the question.

\topic{C.3\quad Finite checks}
We tested the gap, equality conditions and constructive recoding on all \(7^4-1=2{,}400\) nonempty tables with two old readings and two distinct profile positions per reading. Each position is absent or carries one of six pairs consisting of a repaired reading and a retained answer. The tests covered 4,290 repaired groups, 600 at equality, and 8,232 record updates. All are finite regression checks.

\pagehead{19}{9\quad Separation}{Identical observations, different costs}
Can the supplementary cost diverge for two ordinary rules? Consider a demand estimator that records the first choice of each arrival and updates empirical sales counts. Three items are always available in the observed stream. Each customer has a strict ranking. Under withdrawal of one item the first model loses the sale if that item was preferred. The second sells the highest remaining item. Preference-based substitution is a standard assortment model \refn{10}. No controller reads a mask identifier, clock parity or specially encoded input. Each model uses the same rule at every arrival.

The reader gets the entire first-choice log free, without the rankings. One item is removed before replay, with the same customers in the same order. The question can name any of the three items after encoding. Both models agree on every ordinary history. They can disagree on the meaning of a corrected history.

\topic{Theorem 4. The output determines the separation}
Let \(n_i\) count first choices for item \(i\), with total \(N\). Lost sales need zero supplementary bits. For substitution, the minimum number of labels for the complete revised sequence is \(2^N\). For the final sales counts alone it is
\[
                   (n_1+1)(n_2+1)(n_3+1).
\]
\textit{Proof.} Every record has two possible second choices. Removing its favorite exposes exactly that choice. All assignments are possible and the vector of second choices suffices. For counts, removing item \(i\) sends its customers to two survivors. The split is specified by a single integer from zero to \(n_i\). Subtracting the known first choices of the survivors recovers that integer. The three groups vary independently. For lost sales simply remove the affected purchases. \finish

Balancing the three counts maximizes the product, since moving one customer from a group at least two larger increases it. The aggregate gap therefore grows as \(3\log_2 N+O(1)\) bits. Even with a preannounced removal and every customer choosing that item, the final split alone requires \(\lceil\log_2(N+1)\rceil\) bits. One binary winner per removal instead takes at most three bits with fixed tie breaking.

\topic{A single decision at a date chosen later}
Fix one removal and give every customer the removed favorite. In each successive pair let the second choices be either BC or CB. Both contribute one sale to each survivor. At the first date of each pair the leader reveals the ordering bit. Thus even one binary query about the empirical leader at a requested date requires at least \(\lfloor N/2\rfloor\) bits in the worst case, and \(N\) suffice. Append a fixed last choice for odd \(N\). Lost sales always give a tie with a public decision rule. The log is identical throughout this family.

\note{This is a separation between behavioral models. An unrestricted mathematical horizon permits unbounded growth. Any fixed file eventually fails to cover the larger family. The original one-mebibyte experiment remains finite.}

\pagehead{20}{9.1\quad Scope}{When separation is impossible}
\topic{Proposition 5. Closure under edits}
Let two deterministic response maps agree on all histories in a domain. If every permitted edit sends each history to a common history inside that domain, their answers agree after every edit. With identical visible evidence, the same decoder and code work for either model, so their minimum widths coincide.

\textit{Proof.} Evaluate the assumed equality at the edited history and then apply Lemma 1. For ordinary deletion from unrestricted finite input sequences this covers the shorter sequence. Dated blanks require that blanked sequences also belong to the agreement domain. \finish

In Theorem 4 the missing assortment is outside the observed domain. If observations include every assortment, a preference for an unavailable product can expose the disagreement immediately. The two models do not solve one fixed intervention specification more or less efficiently. They attach different responses to the same intervention. A difference between observation and intervention has established precedent \refn{11}.

\topic{How much does the ranking assumption matter?}
At a fixed log, restrict the possible rankings in any way. For each history form the three counts of transfers to a designated survivor, one per removed item. The exact catalogue size is the number of attainable triples, by the same subtraction argument. Thus an unbounded aggregate gap requires and suffices that these cardinalities be unbounded across logs. If all customers share one ranking, the log leaves at most two possibilities. The bound also disappears if the reader has the original rankings.

\topic{Checks and limitations}
Enumeration of every ranking stream through seven arrivals gives 279,936 streams at length seven. For each of the 2,187 first-choice logs the sequence count is 128. The largest tally catalogue has 36 entries. These are exact synthetic checks. They give no estimate of how common independent substitutions are in actual demand.

Lean 4.34.1 checks injectivity for the binary transfer trace at a common favorite, constancy under exhaustion, reachability of every split count, equality on common edited inputs, and the balanced pairs, odd-date readout and prefix injection. The product, catalogue maximization and bit counts are paper arguments. The ordered log itself may take linear space. These are extra bits. The prefix result permits a growing set of possible dates. With only three fixed binary queries the entire answer table fits in three bits. The construction uses ordinary choice rules but a deliberately restricted observation domain. It does not establish a separation for a common fully specified learning task or a universal search benefit.

\pagehead{21}{9.2\quad Random histories}{How much does a typical history cost?}
Fix the removal of A. All customers first choose A. Independently, each ranks B above C with probability \(p\). The ordinary log is constant. After removal the sales margin \(S_t\) starts at zero and moves by \(+1\) or \(-1\). Break ties in favor of B. The encoder sees the rankings once. Define \(b_N(\delta)\) as the least fixed number of retained bits allowing the reader to recover the leader at \emph{every} date through \(N\) on a set of histories of probability at least \(1-\delta\). Computation and temporary workspace are free.

\note{\textbf{Theorem 6.} For fixed \(0<\delta<1\), fair substitution gives \(b_N(\delta)=\Theta_\delta(\sqrt N)\). For fixed \(p\ne 1/2\), \(b_N(\delta)=O_{p,\delta}(1)\). Lost sales cost zero throughout.}

\topic{Why a short record must fail}
Let \(K\) count returns to zero through date \(N\), excluding the start. Give the reader the entire absolute path for free. In the fair case each completed excursion has an independent fair sign, since reflecting any subset preserves probability. Its first step reveals the sign through the leader. Even ignoring an unfinished excursion, a \(b\)-bit record therefore succeeds with probability at most
\[
                 {\mathrm E}\min\{1,2^{b-K}\}.
\]
Write \(H_k\) for the first time a fresh fair walk hits \(k\). Each return takes one step out and an independent copy of \(H_1\) to come back. By restarting at successive levels the time to return \(k\) times has law \(k+H_k\). Reflecting paths after their first hit of \(k\) gives, for \(m=N-k\) and \(1\le k\le N/2\),
\[
 \Pr(K\ge k)=\Pr(S_m\ge k)+\Pr(S_m>k).
\]
Thus \(K/\sqrt N\) converges in law to the absolute value of a standard normal by the central limit theorem. Split the success bound at \(K=b+\lceil N^{1/4}\rceil\). Above this threshold the contribution vanishes. Consequently
\[
 \liminf b_N(\delta)/\sqrt N\ \ge\ \Phi^{-1}(1-\delta/2),
\]
where \(\Phi\) is the standard normal distribution function. At 95\% coverage the asymptotic lower constant is about 1.96.

\pagehead{22}{9.3\quad Coding and stress tests}{When the lead stops changing}
\topic{A matching order of growth}
For each completed excursion store a continuation bit, its sign and its half-length \(j\) in binary preceded by one zero per binary digit after the first. This costs \(3+2\lfloor\log_2 j\rfloor\) bits. End with a stop bit and, if dates remain, the last sign. Durations locate every tie. The public horizon determines when to stop.

For a fair walk the first return time \(T\) satisfies \(\Pr(T>2j)=\binom{2j}{j}4^{-j}=O(j^{-1/2})\) by the preceding reflection formula and Stirling's estimate. The mean code length per excursion is finite by summing the tail at powers of two. Charge even the entire next excursion after each return through \(N\). Independence at each start bounds the mean cost by a constant times \(1+{\mathrm E}K=O(\sqrt N)\), since the probability of a tie at \(2j\) is the same central binomial mass. Markov's inequality permits a fixed budget of this order at fixed \(\delta\). Pad shorter records and allow failure on overflow.

For biased choices the strong law implies an eventually permanent sign almost surely. Choose a deterministic cutoff after which the drift sign holds forever with probability at least \(1-\delta\). Store the prefix leaders and use that sign thereafter. The cutoff can diverge as the bias vanishes. \finish

\topic{Bits for 95\% coverage}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{}}
\toprule
Customers&Fair lower bound&Fair code&55/45 code\\\midrule
256&28&140&113\\
1,024&59&317&137\\
4,096&122&689&141\\
16,384&247&1,382&146\\
65,536&498&2,835&140\\\bottomrule
\end{tabular*}}

{\small The lower column numerically inverts the success bound using binomial tails. The last two columns are empirical 95th percentiles for the excursion code on 4,000 independent simulated paths per cell (seed 120529). The return formula also passed exhaustive checks through 12 steps at even horizons. These are paper proofs and synthetic checks. The first seven separation proofs cover the deterministic claims.}

\topic{One random date is easier}
{\normalsize Divide the horizon into \(M\) nearly equal blocks and store each starting leader. For a uniform independent date the fair-walk error is \(O(M^{-1/2})\). Indeed, in block \(i+1\) the starting margin has maximum atom \(O((iN/M)^{-1/2})\) for \(i\ge1\). A change requires its magnitude to be at most the independent maximum absolute displacement in the block, of mean \(O(\sqrt{N/M})\) by reflection. Average \(O(i^{-1/2})\) over blocks, charging the first in full. Thus fixed average error costs bounded memory. For \(N<M\) store all leaders.}

\pagehead{23}{10\quad Conditional coding}{What makes a return expensive?}
A tie that leaves the answer unchanged need never appear in a compressed record. Instead, mark each date at which the answer flips. A binary answer and its change dates determine the entire record once the initial answer is public. This observation lets us sharpen Theorem 6 while retaining the visible evidence from Theorem 1.

\topic{Theorem 7. Conditional cost of change times}
Let \(Y_0\) be public and let \(Y_1,\ldots,Y_N\) be the binary answers. Both parties see \(Z_N\). Success means recovering the entire answer vector. Write \(J_N\) for its number of flips, counting the first comparison with \(Y_0\). On a pre-sampled extension of this process, \(D_i\) is the time between successive flips, measured from zero for the first flip. An infinite wait ends the record. For analysis we may sample unused later waits. Define
\[
 I_m=-\log_2 P(D_1,\ldots,D_m\mid Z_N)
\]
at the realized prefix. Assume discrete variables throughout. For any \(m\ge1\), \(\gamma>0\), the best success probability \(s_N(b)\) with \(b\) additional bits satisfies
\[
\begin{split}
 P(J_N<m,\ I_m\le b)&\le s_N(b),\\
 s_N(b)&\le P(J_N<m)+P(I_m<b+\gamma)+2^{-\gamma}.
\end{split}
\]
\textit{Proof.} For each log, at most \(2^b\) wait prefixes have probability at least \(2^{-b}\). Project those whose \(m\)th change is after \(N\) onto their answer vectors. The encoder indexes the observed vector in this list. It needs no future sample. Conversely, on \(J_N\ge m\) every correct reconstruction identifies the first \(m\) waits. The decoder offers at most \(2^b\) such prefixes per log. Those with conditional mass at most \(2^{-b-\gamma}\) contribute at most \(2^{-\gamma}\). Average over logs. \finish

\topic{A sharp asymptotic consequence}
Let \(a_N\to\infty\), and suppose for each fixed \(x>0\) and \(m=\lfloor x a_N\rfloor\) that \(I_m/m\to h\) in probability, \(0\le h<\infty\). Let \(q>0\) be a strict coverage quantile. For every \(0<x<q<y\), the limiting upper probability of \(J_N<x a_N\) is below \(1-\delta\), and the limiting lower probability of \(J_N<y a_N\) exceeds it. Then
\[
                  b_N(\delta)/a_N\ \longrightarrow\ hq .
\]
Use \(m\) near \(x a_N\) for the converse with \(\gamma=\sqrt{a_N}\), and near \(y a_N\) for achievability. Absorb integer rounding by taking intermediate \(x,y\). Let both approach \(q\). For \(h=0\) the lower bound is immediate. No independence between the count and waits is used.

\pagehead{24}{10.1\quad Passage times}{The exact square-root constant}
For a fair walk let B lead at zero. A change crosses the edge between \(0\) and \(-1\). By restarting there and reflecting alternate runs, the waits are independent copies of \(F\), the first time a fair walk reaches \(+1\). Thus the \(k\)th change time has the law of the first hit of \(k\). Reflection gives
\[
 P(J_N\ge k)=P(S_N\ge k)+P(S_N>k).
\]
Consequently \(J_N/\sqrt N\) converges in distribution to the absolute value of a standard normal. The ballot count gives
\[
 f_j=P(F=2j+1)=\frac{1}{2^{2j+1}(j+1)}\binom{2j}{j},
 \qquad h_0=-\sum_{j\ge0} f_j\log_2 f_j.
\]
Indeed the initial \(2j\) steps form a nonpositive bridge, followed by one positive step. Since \(f_j=O(j^{-3/2})\), entropy is finite. The law of large numbers for the log probabilities verifies Theorem 7 for the constant retail log.

\note{\textbf{Corollary 8.} At fixed confidence, \(b_N(\delta)/\sqrt N\to h_0\Phi^{-1}(1-\delta/2)\). Numerically \(h_0\simeq3.848164\) bits per change. At 95\% coverage the coefficient is \(7.54226\). This is an asymptotic optimum. The simpler excursion code on page 22 explicitly records ties and can cost more.}

\topic{Serially correlated substitutions}
Suppose each next choice repeats the preceding one with probability \(\rho\in(0,1)\), independently of earlier choices given that one. Initialize the previous choice at B. After each crossing the last step points away from the next target. Restarting again gives independent waits. Let \(f(z)\) and \(g(z)\) generate the passage time from one step away, given a previous step away from or toward the target. Conditioning on the next step gives
\[
 f=z(1-\rho)+z\rho fg,\quad g=z\rho+z(1-\rho)fg,\qquad
 \frac{(1-f)^2}{f}=\frac{(1-z)(1+(2\rho-1)z)}{z(1-\rho)} .
\]
Thus \(f(1)=1\) and \(1-f(e^{-s})\sim\sqrt{2s\rho/(1-\rho)}\). The tail at \(n\) is at most \((1-f(e^{-1/n}))/(1-e^{-1})\), giving finite mean log length and finite entropy \(h_\rho\) by the integer code on page 22.

For \(k\sim x\sqrt N\), the Laplace transform \(f(e^{-s/N})^k\) has the same limit as in the fair case with \(x\) replaced by \(x\sqrt{\rho/(1-\rho)}\). Continuity of the hitting-time limit gives coefficient \(h_\rho\sqrt{(1-\rho)/\rho}\,\Phi^{-1}(1-\delta/2)\). Fixed persistence changes the constant while preserving the exponent.

\note{For \(\rho=0.2,0.5,0.8\), direct probability propagation over position and previous step agreed with the generating equation through 256 steps. The largest absolute coefficient residual was below \(2\cdot10^{-16}\) in floating point.}

\pagehead{25}{10.2\quad Feedback}{When a learner changes the data}
Consider a learner predicting the next binary label by cumulative majority, with ties going to B. The next label contradicts the prediction with probability \(r\), using a fresh random draw. This is a model of feedback. It also describes a choice process in which the less popular option receives extra demand when \(r>1/2\). The required answers are the successive predictions. We give the reader only the initial rule and horizon. Giving it all the labels would make the cost zero.

\topic{Proposition 9. A change in the order of growth}
In the coordinate pointing toward the opposite decision, each fresh run is a walk toward \(+1\) with step probability \(r\). Its first passage law \(F_r\) has masses
\[
 P(F_r=2j+1)=\frac{\binom{2j}{j}}{j+1}\,r^{j+1}(1-r)^j .
\]
Restarting at the decision edge gives independent draws until a possible infinite wait. The probability of a finite passage is the smaller root of \(u=r+(1-r)u^2\), obtained by iterating the first-step decomposition from zero.

\textbf{Reinforcement.} For \(0<r<1/2\) each passage has a positive chance to be the last. The last change occurs at a finite date almost surely. For fixed \(\delta\), take a deterministic cutoff containing that date with probability \(1-\delta\), store the answers through it and repeat the last answer. This costs \(O_{r,\delta}(1)\) bits. At \(r=1/2\) Corollary 8 applies.

\textbf{Correction.} For \(1/2<r<1\) the wait has an exponentially decreasing tail and mean \(1/(2r-1)\), by differentiating \(f=z(r+(1-r)f^2)\) at one. The law of large numbers gives \(J_N/N\to2r-1\) almost surely. Theorem 7 yields
\[
           \lim_{N\to\infty} b_N(\delta)/N=(2r-1)H(F_r)>0.
\]
At \(r=0.60\) the limit is about \(0.465\) bits per date. This linear example needs neither balanced pairs nor an adversary choosing the history. \finish

\topic{An exact control for recurrence alone}
At \(r=1\) every step changes the answer, yet the public initial bit determines every date. For a comparison at identical counts, consider \(2m\) waits in pairs \((1,3)\) or \((3,1)\). There are exactly \(2m\) changes by \(4m\) in either case. Publicly fixed order costs zero. Independent fair orders cost \(\ceil{\log_2\ceil{(1-\delta)2^m}}\) bits because every order string gives a distinct equiprobable trace. Disclosing the orders as \(Z_N\) removes this entire cost. This control separates frequency from conditional information.

\pagehead{26}{10.3\quad Weak preferences}{How small a bias changes the answer}
A fixed bias eventually settles the lead. The relevant comparison at a finite horizon is cumulative drift relative to the square root of the number of observations. Return to independent customers with \(p_N=(1+d_N)/2\), where \(d_N\ge0\) tends to zero. The probability is constant within each history. Write \(h_0\) for the fair passage entropy.

\topic{Theorem 10. A continuum of memory costs}
If \(d_N\sqrt N\to\lambda<\infty\), then \(b_N(\delta)/\sqrt N\to h_0 q_\lambda\), where \(q_\lambda>0\) uniquely solves
\[
    e^{-\lambda q_\lambda}\Phi(\lambda-q_\lambda)
      +e^{\lambda q_\lambda}\Phi(-\lambda-q_\lambda)=\delta.
\]
If \(d_N\sqrt N\to\infty\), then \(d_N b_N(\delta)\to h_0\ln(1/\delta)\). Thus \(d_N=N^{-\alpha}\) gives every power \(N^\alpha\) with \(0<\alpha<1/2\) in a family of independent substitution laws.

\textit{Proof.} Write \(d=d_N\). At the \(k\)th crossing the margin equals \(-e\), with \(e=k\bmod 2\). Every path ending there at time \(t\) has likelihood relative to the fair walk \((1-d^2)^{t/2}((1+d)/(1-d))^{-e/2}\). For \(H_k\) the first fair hit of \(k\), the crossing identity on page 24 gives
\[
 P_d(J_N\ge k)=\left(\frac{1+d}{1-d}\right)^{-e/2}
    {\rm E}_0\left[(1-d^2)^{H_k/2}\,{1}_{H_k\le N}\right].
\]
For \(k\sim x\sqrt N\), reflection and the central limit theorem give the limiting distribution function \(2\Phi(-x/\sqrt t)\) of \(H_k/N\) at \(t>0\). The weight converges uniformly on \([0,1]\) to \(e^{-\lambda^2 t/2}\). Integrating this weight against the limit up to time one gives the displayed tail with \(x\) in place of \(q_\lambda\), as can be checked by differentiating the expression with \(x/\sqrt t,\lambda\sqrt t\). The tail decreases strictly from one to zero by scaling the hitting time by \(x^2\).

In the second regime remove the cutoff with error at most \(e^{-Nd^2/2}\). The infinite-horizon probability of at least \(k\) flips is \(((1-d)/(1+d))^{\ceil{k/2}}\), by the passage law on page 25. At \(k\sim x/d\) this tends to \(e^{-x}\).

For both regimes pre-sample independent waits alternating between \(F_{(1-d)/2}\) and \(F_{(1+d)/2}\), including any infinite outcomes. Each finite atom is bounded by twice its fair counterpart for small \(d\). Since \(x\log^2 x\) increases for sufficiently small positive \(x\), each entropy tends to \(h_0\) and the log probabilities have bounded second moments, by summing \(O(j^{-3/2}\log^2 j)\) and bounding the single infinite atom separately. Chebyshev gives the prefix hypothesis of Theorem 7. \finish

\topic{A check at one million dates}
At \(N=2^{20}\) and \(\delta=.05\), the finite crossing probabilities at the rounded predicted quantiles were \(0.05000,0.05000,0.04988,0.04978\) for \(\lambda=0,1,2,4\). These check the crossing count. They do not certify a finite coding optimum. Direct propagation through 64 dates independently checked the weighted hitting formula at four biases.

\pagehead{27}{10.4\quad Finite checks}{Testing the predicted memory costs}
We sampled 12,000 independent histories for each rule and horizon, with seed 20261229. The program generated each next choice, then evaluated the probability of the observed answer trace as a product of completed passage masses and the survival probability of the unfinished wait. This identity was checked against direct sums over every binary history through 13 dates for each rule. At 13 dates all four laws have the same 610 possible traces. Their smallest 95\% catalogues have 332, 306, 479 and 115 entries in table order.

\topic{Bounds on optimal extra bits at 95\% coverage}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Choice rule & 256 & 1,024 & 4,096 & 16,384\\\midrule
Fair &76--96&181--222&393--468&829--993\\
55\% favor B &60--84&70--104&74--107&73--108\\
60\% contradict &145--160&538--563&2,039--2,084&7,891--7,973\\
60\% agree &13--27&13--28&13--27&13--28\\\bottomrule
\end{tabular*}}
{\small Each column gives the number of dates. Intervals include sampling uncertainty and slack in the coding converse. At 16,384 dates the fair leading term gives 965.4 bits. The corresponding linear term for correction gives 7,618.3 bits, still below its finite interval. An asymptotic equivalent can miss a finite budget.}

\topic{How the intervals were constructed}
For trace information \(L=-\log_2 P(Y_1,\ldots,Y_N)\), counting the most probable traces gives \(P(L\le b)\le s_N(b)\le P(L\le b+8)+2^{-8}\). The same argument underlies Theorem 7. With left-inverse empirical CDF quantile \(Q\) and \(\epsilon=\sqrt{\ln(3200)/24000}\), use
\[
 \ceil{Q(.95-\epsilon-2^{-8})-8}\le b_N(.05)\le \ceil{Q(.95+\epsilon)} .
\]
The Dvoretzky--Kiefer--Wolfowitz bound \refn{16} and a union bound give simultaneous confidence at least 99\% under independent sampling. The script rounds outward near integers. Floating-point error is outside this statistical guarantee. No sales data or spring trajectories entered these simulations.

\topic{What the comparison establishes}
Information per return and symbolic complexity have a substantial history \refn{12}\refn{13}. The list argument is closely related to classical source coding \refn{14}. Half-normal limits for other sign conventions are also known \refn{15}. Our specific question concerns a jointly correct set of dated answers after a correction, with shared evidence and a public tie rule. Priority for the resulting constants and crossover remains unestablished.

{\small\color{mut}Lean 4.34.1 checked four additional finite statements about prefix coverage, fair words, a count threshold and a bit lower bound. The probabilistic limits, renewal arguments and simulation intervals are outside that formalization.}

\pagehead{28}{11\quad Prediction test}{Can the solver forecast its own cost?}
Section 10 takes a law for the answer process as given. A learner facing an edit has a harder problem. It must estimate the relevant distinctions before seeing the revised history. We tested that step on the 300-node solver, keeping separate a question about its controller and a question about its later search decisions.

\topic{What was known at prediction time}
Eight development networks (931100--931107) and twenty held-out networks (932200--932219) used fresh 24-clock histories. In each panel half the networks passed the previous solution's feedback key into the next token. Graph parity controls this rule. Every test starts with a public checkpoint of fifteen rows. The reader sees that checkpoint, the policy, the graph and the current list. We charge only the additional label. The original stream journal and the deliberately embedded alternative codes are unavailable.

At clock 24 we tried all 97 training residues for the new row. At 25 the revision word equaled 15 modulo both 97 and 16, with all fifteen possible residues modulo 15. This isolates a decision hidden by a longer list. It also makes overwriting the addition likely when the probe chooses no row. Each graph has 1,455 equally weighted input pairs. They form a controlled test family, not a sample of ordinary user edits.

\topic{Two forecasts with different failure modes}
\textbf{Final lists.} Predict the largest number of distinct four-list profiles at one factual list. Each profile gives the final lists under neither, either or both withdrawals. If a factual list is shared by \(M\) additions, we forecast \(15M\) profiles there. Removing the revision reveals the addition. The factor fifteen assumes that removing the addition will leave the revised probe without a direct recommendation. A direct choice would instead leave one target. We required correct maximum counts and widths on all twenty networks.

\textbf{Dated decisions.} Withdraw the revision and keep 28 successive clocks blank, beginning with the suppressed clock. At each clock ask whether the search selects a bank row before the second optimization pass. We initialize the change count at a public zero. This binary decision is distinct from the final optimizer winner. The reader must recover all 28 decisions on at least 93 of 97 additions per graph. The fifteen revision variants are equivalent for this query.

\note{We fixed the protocol, inputs, forecast code and predictions by digest before the held-out evaluation. The archive includes the original prediction manifest. This was an internal prospective check. The new label counts concern a restricted family and do not revise the 4,510-clock storage guarantee.}

\pagehead{29}{11.1\quad Finite validation}{How much can a wrong trace cost?}
For each visible list \(z\), sort the counts of distinct answer vectors in decreasing order \(n_{z,1},n_{z,2},\ldots\), padding with zeros. In a finite population the largest number of correct histories at \(b\) bits is
\[
                        S_Y(b)=\sum_z\sum_{j=1}^{2^b} n_{z,j}.
\]
A decoder can name at most that many vectors per list. Giving the most frequent ones separate labels attains the bound. This is the fixed-confidence version of the conditional catalogue on page 5. We checked the counts by independent grouping and by encoding each ranked answer and reading it back. The resulting decoder is an oracle benchmark whose catalogue may be regenerated from the specified family. Its construction is outside the measured bit budget.

\topic{Proposition 11. Two finite error bounds}
For any proxy answer \(P\), let \(e(Y\mid P,Z)\) be the smallest number of errors in translating \((P,Z)\) to \(Y\) on the population. Then
\[
 S_P(b)-e(Y\mid P,Z)\ \le\ S_Y(b)\ \le\
 S_P(b)+e(P\mid Y,Z).
\]
Compose a best proxy decoder with a translator choosing the most frequent answer in each \((P,Z)\) group. Only translation errors can lose previously correct histories. Reverse the roles for the second inequality. This compares the partitions that the two answers induce. A systematic renaming can change every output while preserving the entire storage curve.

Let \(P_m\) record only the first \(m\) change dates of a binary trace, or all dates if fewer changes occur. Starting at a public bit, decode by toggling at each listed date and then holding the value constant. A trace with exactly \(m\) changes is recovered too. Thus for the number \(J\) of changes,
\[
           S_{P_m}(b)-\#\{J>m\}\ \le\ S_Y(b)\ \le\ S_{P_m}(b).
\]
The right inequality holds because every correct full answer determines its prefix. At \(m\) equal to the horizon both scores coincide. \finish

\topic{Formal coverage}
Lean 4.34.1 checked the decoder transformations, inversion of dated flips, the censored bound and the no-loss threshold at the full horizon. Six named results passed kernel replay. The argument maximizing the rank sum, numerical solver and predictive claims remain outside Lean. In particular, the translation error is available only after comparison with the actual answers.

\pagehead{30}{11.2\quad Four final lists}{Why two forecasts overcounted}
For a visible endpoint \(z\), write \(M_z\) for the number of compatible additions in the test. With the revision present, all fifteen word variants agree on the training residue and on the fallback index for a sixteen-row list. Therefore the factual endpoint depends on the addition alone. Removing both actions returns the checkpoint. Removing the revision alone restores the addition, whose token distinguishes all \(M_z\) possibilities.

\topic{One additional observation settles the count}
Blank the addition and ask the original solver to probe its fifteen-row checkpoint at clock 24. If the probe gives a row, all fifteen revision words target that row. Otherwise their residues select all fifteen targets. This choice is independent of the missing addition. Write \(F=1\) for a direct recommendation and \(F=15\) for fallback. The exact number of profiles at \(z\) is therefore
\[
                 M_z F,\qquad
                 b_{\rm exact}=\ceil{\log_2(F\max_z M_z)} .
\]
The two distinguishing withdrawals prove necessity. For sufficiency, number the compatible additions in increasing order, beginning at zero. Encode the addition rank \(i\) and the shorter-list choice \(j\) as \(Fi+j\), setting \(j=0\) on a direct recommendation. Quotient and remainder recover all four lists. The probe needed to obtain \(F\) is a counterfactual evaluation. It was withheld from the forecast, which fixed \(F=15\).

\topic{Held-out results}
The forecast matched both the maximum count and its width on 18 of 20 networks. Both misses were direct choices of row 14 (numbered from zero). Thus the strict test failed. One actual shorter-list probe per network resolved both errors, giving the following comparison.

{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
 &\multicolumn{2}{c}{Largest catalogue}&\multicolumn{2}{c}{Extra bits}\\
Graph&Forecast&Observed&Forecast&Observed\\\midrule
932204&30&2&5&1\\
932218&45&3&6&2\\\bottomrule
\end{tabular*}}

Ignoring the observed list gave the correct width on nine networks. Removing just the feedback suffix from an overwritten addition's revised token gave ten. Both controls use the observed response to a blank addition. The factual list substantially restricts the possible additions on networks whose controller passes feedback into the revised token.
\topic{What the reader received}
For all 29,100 pairs we serialized the label, recovered its integer value and reconstructed the four ordered lists using the checkpoint, current descriptors and graph-specific lookup information. The lookup was built once per graph from the same candidate family. The short probe and token suffixes were supplied from the public checkpoint branches for this decoding audit. We did not deploy the labels into the live streaming service. The reported widths count information, with byte padding and execution costs excluded.

\pagehead{31}{11.3\quad Dated search decisions}{What the forecasts missed}
The most consequential approximation was to hold the first-pass spring field at its checkpoint value. For each date we compared the lower of the starting and first-pass energies with the best checkpoint row and the new row trained on the factual branch. We predicted a bank choice if the bank was strictly better. Ranking those predicted traces gives the first estimate below. It uses the new row but misses the change in the field that steers the next search.

The timing estimate used the same proxy traces. It divided their conditional entropy by the mean number of changes, multiplied by the 95th percentile of changes, rounded up and capped the result at the cost of recovering the addition itself. We assigned zero to a constant process with no changes. This is a finite heuristic. The available input has only 97 values, so a positive long-run information rate cannot be inferred here.

\topic{Extra bits for the whole 28-date vector}
{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
Estimator&Exact hits&Mean absolute error&Underestimates\\\midrule
Frozen field, ranked answers&7/20&2.45&13\\
Frozen field, timing estimate&8/20&2.25&12\\
Development median&8/20&1.15&12\\
Recover the addition&8/20&1.05&0\\
Always zero&7/20&2.65&13\\
Reassign rows by 31 positions&7/20&2.45&13\\\bottomrule
\end{tabular*}}
{\small Errors are in bits per graph. The development baseline uses the lower middle of four widths under the same feedback rule. Recovering the addition at the same confidence is a sufficient upper bound because it determines every later probe. Reassignment permutes the proxy traces across additions within each graph.}

The primary forecast had to match at least 16 widths, including seven of ten without feedback, and beat the three simple baselines in mean absolute error. Both frozen-field estimates missed every width on the ten graphs without feedback. The largest shortfall was six bits. Even at a single date the apparent success of 17 correct widths tied an always-zero forecast.

{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}\toprule
Dates required&1&4&7&14&28\\\midrule
Correct ranked estimates out of 20&17&14&11&9&7\\
Mean absolute error in bits&0.15&0.40&0.80&1.40&2.45\\\bottomrule
\end{tabular*}}
\topic{Why the confidence threshold matters}
Seven graphs required no extra bits at 95\% coverage. Only one of them required none for exact reconstruction. A forecast that happens to be correct at the confidence threshold can still leave recoverable distinctions unrepresented.

\pagehead{32}{11.4\quad Diagnosis}{What changed when the field moved?}
The bank and the edge shifts are two distinct ways a training step can affect a later decision. A bank row competes directly with the initial configuration and the first optimized candidate. A change in the edge shifts can move that candidate even when the bank itself stays fixed. The forecast allowed only the first route.

\topic{Holding the stored rows fixed}
After the first misses we selected the first, middle and last addition residues among cases sharing a factual list with another addition. When all lists were unique we used the same three positions among the full 97. We replayed the 28 probes twice at full numerical budgets. The two runs shared the graph, stored rows, dates, inputs, noise and targets. In one we restored the checkpoint shifts. In the other we used the shifts learned from the addition.

\note{All 1,680 binary choices with the checkpoint shifts matched the forecast. Restoring the update changed 153 choices (9.1\%). Those changes affected 58 of the 60 whole traces. The comparison isolates a mechanism on selected histories. It gives no population frequency.}

\topic{Where the information went}
Of 1,940 additions, 1,011 shared a factual list with another candidate on the same graph. Singletons need no label and were credited directly. Across the shared groups, the predicted and actual traces differed for 948 additions. Only 2,431 of 28,308 individual dates differed. Under the all-dates criterion, each discrepancy can split an answer class.

Proposition 11 distinguishes splits from mere renaming. Translating a forecast trace and its list to the most frequent actual trace still left 728 errors. The reverse translation left 43. For example, on 932201 the proxy predicted that the list alone would suffice. The best decoder with no label recovered only 28 of 97 traces. Four bits covered 90 and five covered all 97. The proxy had merged distinctions that the real search exposed.

{\small For evaluation only, the second pass was shortened after the row choice was fixed. All 1,988 paired full-budget checks agreed on the selected index. An additional comparison against full probes in the diagnostic agreed on 1,596 shared-group dates. Training and the original solver source were unchanged.}

\topic{Implications for the storage budget}
The conditional count remains a valid way to size a label once the relevant answers are known. Forecasting it requires a model of which distinctions the edit will expose. In this learner the terminal list constrains the candidate histories, a single probe settles the shorter-list target count, and subsequent decisions depend on how the trained field changes the first optimization pass.

A timing code sized from the frozen field can fail even on this two-action family. We retain the exact journal for the 1 MiB service. To avoid an unnecessary replay, the solver would need to know when the updated field cannot change a particular decision. We turn to that narrower question.

\pagehead{33}{12\quad Energy margins}{When is a search decision safe?}
On a blank clock the solver first compares the start with sixteen stored configurations. It then optimizes under a modified objective and scores the resulting candidate under the original one. A small change in the objective could matter in either step. We hold the start, graph, bank and scoring target \(q\) fixed, so only the first optimization pass can change the comparison.

Write \(r(x)\) for the vector of smoothed edge lengths and \(E_q(x)=\|r(x)-q\|^2/2\). Let \(S\) be the start score, \(B\) the minimum bank score and \(A\) the score under \(q\) of the candidate returned by pass one. We ask for a single bit before pass two. The selected row, the final winner, and the trained state require additional information.

\note{\textbf{Proposition 12.} The bank wins exactly when \(B<S\) and \(B\le A\). Given independent closed intervals enclosing these three scores, the decision is forced precisely in the following cases.
\[
 \begin{array}{ll}
 \text{Bank}&B_{\rm hi}<S_{\rm lo}\ \text{and}\ B_{\rm hi}\le A_{\rm lo},\\
 \text{No bank}&S_{\rm hi}\le B_{\rm lo}\ \text{or}\ A_{\rm hi}<B_{\rm lo}.
 \end{array}
\]}

Every comparison replaces the incumbent only on strict improvement. The start therefore wins its tie with the bank, whereas the bank holds a tie with pass one. If neither interval test succeeds, the corner with the lowest bank score and the highest competing scores returns the bank. The opposite corner returns the other bit. This proves sharpness for the box alone. Correlations among reachable scores may rule out either corner. \finish

\topic{What the old margin can tell us}
If \(B<S\) and the frozen-field score is \(A_0\), a bound \(|A-A_0|\le e\) certifies the bank at \(A_0-e\ge B\), or excludes it at \(A_0+e<B\). The difficult quantity is \(e\). A known change in the spring target bounds the objective change at a \emph{fixed} configuration. The computed optimizer may return a different configuration. Treating the field increment as a bound on that movement would skip exactly the dependence exposed in Section 11.

For a vector of dates, use the certified bit where available and run the original calculation elsewhere. If each enclosure is valid, the resulting vector is exact. The statement concerns read-only blank probes. Skipping a state-changing update requires a separate argument.

\pagehead{34}{12.1\quad A deterministic bound}{A certificate during the corrected pass}
Let \(L=q+d_{\rm new}\) be the target actually used in the corrected search. At a checkpoint let \(U\) bound the best value of \(E_L\) seen so far and let \(W=\|L-q\|^2/2\). The solver keeps its best trial even when the line search rejects the step. Later improvements or restarts cannot increase that stored value.

\topic{Theorem 13. A strict exclusion test}
At any checkpoint the eventual candidate \(x_*\) satisfies
\[
        \sqrt{E_q(x_*)}\le \sqrt{E_L(x_*)}+\sqrt W
        \le \sqrt U+\sqrt W .
\]
Thus the following inequalities suffice to exclude the bank for this probe.
\[
                      B>U+W,\qquad (B-U-W)^2>4UW .
\]
The first inequality fixes the sign before squaring. Equality at the outer boundary permits a bank tie. The triangle bound is attained by aligned residuals in unrestricted vector space. This says nothing about whether a particular spring geometry attains equality. Conversely if \(B<S\) and \(\sqrt W\ge\sqrt U+\sqrt B\), the reverse triangle inequality forces a bank choice. We specified only the first direction for the prospective test. \finish

\topic{Two ways to get a false certificate}
Use the entire offset of the corrected objective from the scoring target. For one residual with \(q=0,L=3,r=4\), the shifted energy is \(1/2\) and the score is 8. With \(B=2,S=10\), putting zero in place of \(W=4.5\) would falsely exclude the bank. Nor can we substitute a current score for an upper bound on the final score. With the same targets, changing \(r\) from 1 to 2.5 improves the shifted objective and increases the score.

\topic{Numerical contract}
Treat the rounded radii as the common residual inputs and form \(L\) using the actual rounded addition. For each energy assume \(|\widehat E-E|\le\tau E+\eta\), with \(\tau=10^{-10},\eta=10^{-250}\). For stored scores use
\[
     G=(\widehat B-\eta)(1-\tau)/(1+\tau)
                       -\widehat U-\widehat W-2\eta.
\]
Require \(G>0\) and \(G^2>4(\widehat U+\eta)(\widehat W+\eta)\). This follows by bounding the exact shifted energy and offset from above and then allowing upward error in the final ordinary score. The decision threshold is the stored bank score itself. Comparisons used exact rationals of the recorded binary64 values. The error envelope and identical radius computation are assumptions about the native path.

\pagehead{35}{12.2\quad An obstruction}{A tiny target change can reverse a choice}
Allow three evaluations of the shifted objective in the original routine. The graph is a single edge and a disjoint complete bipartite graph with ten vertices per side, padded to 300 vertices by isolates. Place each part at one point on a line. No adjacent vertices coincide. Use ordinary targets one, initial edge lengths \(1.4,1\), and sixteen identical bank rows with lengths \(1+\sqrt{.12},1\). The scores are \(S=.08\) and \(B=.06\), up to smoothing and rounding.

\topic{Two modes and one change of incumbent}
For this derivation ignore the \(10^{-24}\) term under the square root. Set the shifted targets to \(1.2,1-cw\) with \(c=\sqrt{.00004}\). In normalized length coordinates \((r_1/\sqrt2,\sqrt5 r_2)\) the Hessian is \(D=\operatorname{diag}(2,20)\). Express gradients in units of \(.2\sqrt2\). The initial gradient is \(g=(1,w)\). The accepted first step of size .006 gives shifted energy, in units of .02,
\[
 F_1=.988^2+.88^2w^2/10.
\]
For the next trial put \(z=g-Dg(g^\top g)/(g^\top Dg)\) and \(\alpha=(g^\top Dg)/(g^\top D^2g)\). The one-pair inverse-Hessian update gives the normalized trial gradient \(z-\alpha(Dz-Dg(g^\top Dz)/(g^\top Dg))\). Since \(z\) is orthogonal to \(g\), direct substitution gives the second trial energy
\[
 F_2=\left(1-\frac{10(1+w^2)}{1+100w^2}\right)^2
                   \frac{8.1w^2}{1+10w^2}.
\]
The routine compares the trial with its best point before deciding whether to accept the step. The earlier point survives a tie.

{\normalsize\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}\toprule
\(w\)&\(F_2-F_1\) (exact model, rounded)&Native rescore \(A\)&Bank selected\\\midrule
.0501349&\(-1.155\cdot10^{-6}\)&.032724&No\\
.0501351&\( 2.912\cdot10^{-6}\)&.079043&Yes\\\bottomrule
\end{tabular*}}

The rational calculation and the stock smoothed routine agree on the switch. The target separation is about \(1.265\cdot10^{-8}\) in Euclidean norm, yet each decision is over .019 from its threshold. Neither three-call run restarted. At 64 calls both selected the nonbank candidate. These are constructed solver inputs. We have not shown that ordinary training produces this state.

In the ideal length model the switch persists for arbitrarily close targets. In the bracket above write \(\beta=1-10(1+w^2)/(1+100w^2)\). The normalized second gradient is \(\beta(9w^2,-9w)/(1+10w^2)\). Its components lie in \((-.16,-.15)\) and \((3,3.2)\). For normalized components \((u,v)\) the ordinary score is \(.02(1+u)^2+.002(v-w)^2\), below .041 here and above .079 for trial one. The rational difference \(F_2-F_1\) changes sign and has isolated zeros. Approaching a sign-changing zero from opposite sides proves the claim. The binary64 comparison establishes only the displayed finite pair.

At 64 calls a separate bisection on calibration graph 62465483 (addition 82, date 33) found opposite choices for interpolated targets \(7.75\cdot10^{-13}\) apart. This selected pair need not be reachable by training and establishes no real discontinuity.

\pagehead{36}{12.3\quad A statistical alternative}{Screening a whole network at once}
Can a decision be predicted before the corrected search begins? We allow some risk and calibrate it for a whole network.

\topic{A prospective split}
We randomly ordered 99 distinct fresh graph seeds without replacement. Each generated the same type of 24-clock prehistory as in Section 11. For eight fixed addition residues we withdrew the subsequent revision and compared the frozen and updated fields on 14 blank dates. There were 112 decisions per network. The protocol and graph order were committed before running the panel. The first 39 networks determined the cutoff. Predictions for the other 60 were fixed by digest before evaluating their corrected decisions.

\topic{Proposition 14. A simultaneous rank bound}
Write \(m=|A_0-B|\) for the frozen margin. For each calibration graph take the maximum \(m\) among incorrect frozen decisions, using zero if all decisions agree. Let \(Q\) be the 38th smallest of these 39 maxima. When \(B\ge S\) the rule can exclude the bank with certainty. Otherwise accept the frozen answer only for \(m>Q\), and replay the remaining probes.

A wrong acceptance requires the new graph's maximum to exceed \(Q\). Among forty scores, at most two indices strictly exceed the 38th smallest of the other 39 scores. This remains true with ties. Exchangeability therefore bounds the probability of \emph{any} wrong acceptance on one new graph by \(2/40=.05\). \finish

This probability averages over calibration and the new graph. It is neither conditional on this fitted cutoff nor a guarantee of success on all sixty networks together. Within a graph no independence among dates or additions is required. The rank construction is an application of simultaneous conformal prediction \refn{20}. A secondary comparison calibrates the same score on the pooled 4,368 decisions, losing the graph-level justification.

Four or more affected networks require at most one calibration case among the five largest scores, breaking ties randomly. The second largest calibration score sets \(Q\). The resulting probability bound is
\[
 \Pr(\text{at least four affected})\le
 \frac{\binom{60}{5}+39\binom{60}{4}}{\binom{99}{5}}\simeq .3423 .
\]
The sixty test outcomes share a fitted cutoff. See also \refn{22} on batch coverage. The three-network limit below is an engineering target.

\topic{What was measured}
The strict test had to avoid 10\% of first-pass evaluations without an error. We checked it after 8, 16, 32 and 48 calls, finishing at 64 on abstention. The statistical screen had to accept at least 25\% of decisions and make a wrong acceptance on no more than three graphs. Every comparison used a complete reference pass. Savings are potential evaluation counts. They do not include computing the frozen forecast, certification overhead or wall time.

\pagehead{37}{12.4\quad Fresh networks}{Which decisions can we skip?}
\topic{A corrected pass with a strict certificate}
The bound excluded the bank early on \val{0 of 6,720} held-out probes. All 430,080 first-pass evaluations remained necessary under this rule. The 10\% savings target failed. With no early decisions, zero observed errors provide no evidence of accuracy on accepted cases.

Even allowing a checkpoint after the last evaluation would have resolved no case using either direction of the bound. Among the 5,211 actual nonbank outcomes, the median ordinary score divided by \(B\) was .989. The median of \((\sqrt{U_{64}}+\sqrt W)^2/B\) on those same probes was 1.233. Discarding the angle between residuals cost more than the typical winning margin.
\topic{A decision before replay}
The frozen field alone changed 585 decisions on 53 graphs relative to replay. For each screen the middle column counts accepted probes. The final column counts graphs with any incorrect acceptance.

\begin{center}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
Rule & Cutoff & Accepted & Wrong & Graphs\\\midrule
Network & 60.213 & 907 & 1 & 1/60\\
Pooled & 9.001 & 5,860 & 335 & 47/60\\\bottomrule
\end{tabular*}
\end{center}
The network screen met the error criterion but accepted only 13.50\%, below the required 25\%. The other 5,813 probes needed a corrected pass. The single accepted error changed a storage requirement (page 39).
\topic{When the distribution changes}
On the same twelve graphs and 504 probes per condition the network rule accepted the same 75 forecasts. The strict rule used the actual modified target in each condition.

\begin{center}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
Modification & Strict exits & Calls saved & Wrong of 75 & Graphs\\\midrule
Reverse increment & 0 & 0 & 0 & 0/12\\
Fourfold increment & 0 & 0 & 22 & 5/12\\
16 calls & 0 & 0 & 18 & 5/12\\
Zero field & 432 & 20,640 & 0 & 0/12\\\bottomrule
\end{tabular*}
\end{center}
With identical objectives, the strict rule correctly excluded the bank in all 432 nonbank cases and saved 20,640 of 32,256 calls. This control locates the difficulty in the objective shift.

\pagehead{38}{12.5\quad Conditional storage}{Sizing a label before finishing every probe}
An unresolved date need not prevent an exact bit count. Fix the public evidence \(z\), including the factual list, and give each compatible history its partially known binary trace. Treat undecided positions as wildcards. The following interval uses only those constraints, allowing completions independently. Shared dynamics may couple the actual completions more tightly.

\topic{Proposition 15. Bounds from incomplete traces}
Apply the distinct-row completion equivalence of Ganian et al.\ \refn{27}. Connect two histories when both specify a bit at some date and those bits disagree. The fewest distinct completed traces is the chromatic number of this graph. A common completed trace can only serve mutually compatible histories. Conversely within any color class all specified bits agree coordinate by coordinate. Completing that class with a common trace proves attainability.

For the maximum, match histories to distinct compatible complete words. One representative per realized word gives a matching. A largest matching can be completed arbitrarily on unmatched histories without reducing the number of words. This is the distinct-value problem studied in constraint programming \refn{21}. For \(n\) histories it suffices to keep any \(n\) options from each larger domain. Preserve matches in small domains first. Each remaining matched history has at least one unused option when processed. \finish

\topic{A cheaper calculation for prefixes}
After evaluating the first \(t\) dates of a common horizon \(H\), let \(n_{z,u}\) be the number of histories with observed prefix \(u\). Distinct prefixes cannot merge. Histories with the same prefix may share a suffix or occupy up to \(2^{H-t}\) different ones. Thus the sharp endpoints using the prefixes alone are
\[
     l_z=\#\{u:n_{z,u}>0\},\qquad
     u_z=\sum_{u:n_{z,u}>0}\min\{n_{z,u},\,2^{H-t}\}.
\]
Every intermediate count occurs by adding one distinct suffix at a time. Maximize each endpoint over lists and round its base-two logarithm up. If the two widths agree, stop measuring for the purpose of sizing the label. Constructing its encoder or returning a particular future word can require more work.

\topic{What the factual list already settled}
On 34 graphs every compatible group was a singleton. They required zero extra bits before probing. Neither screen alone settled a width on any of the other 26 graphs. The full panel required zero, one, two and three bits on 41, 5, 12 and 2 graphs respectively.

For an exploratory comparison, evaluate the same prefix length for each history in a nonsingleton group. The two bit counts agreed early on only two of 26 graphs, at dates 7 and 12 of 14. This required 2,784 of 2,856 probe results, saving 72 (2.52\%). These are probes for a restricted width question. No reduction follows for the one-mebibyte replay service.

\pagehead{39}{12.6\quad An observed failure}{The one decision that cost a bit}
Consider network 58821607. All eight histories have the same factual list. The reader sees that list and knows the graph and the protocol, but does not see which addition was made. We ask for the fourteen bank decisions after suppressing the subsequent revision.

\topic{A confident error}
With addition 69 at probe date 31, the stored bank scored \(2{,}053.553\) against a start at \(3{,}254.628\). The frozen-field candidate scored \(1{,}990.614\). Its advantage of \(62.938\) exceeded the fitted threshold of \(60.213\). The updated candidate instead scored \(2{,}057.362\). The original solver selected bank row 11, counting from zero.

\begin{center}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}lcc@{}}\toprule
Addition & Exact trace & Screen plus fallback\\\midrule
69 & \texttt{001010\textcolor{sea}{1}0010000} & \texttt{001010\textcolor{sea}{0}0010000}\\
Other seven & \texttt{00101000010000} & \texttt{00101000010000}\\\midrule
Distinct answers & 2 & 1\\
Required bits & \textcolor{sea}{1} & \textcolor{sea}{0}\\\bottomrule
\end{tabular*}
\end{center}
The seventh position is the only difference in the entire table. A zero-bit decoder has a single possible message at this list, so it cannot answer both histories. One bit distinguishing addition 69 from the others suffices. Lean checks these statements for the displayed words. The numerical records establish which words occurred. This was the only wrong width on the primary panel after filling all abstentions by replay.

\topic{Can we calibrate the width directly?}
In an exploratory calculation, lower the acceptance threshold through each distinct positive margin, switching equal margins together. Record the largest margin at which the completed table just after a switch has the wrong width, or zero if none. A wrong width at any strict cutoff implies that this score exceeds the cutoff. It never exceeds the largest mistaken entry margin. The graph rank argument therefore also applies to this score for a fixed design.

The width can become correct again as further errors merge or split groups. Two of the 99 graphs showed such a return by the end of the sweep. The revised cutoff of 50.833 accepted 1,246 of 6,720 decisions, with two wrong entries and one wrong width. We chose this analysis after inspecting the failure. It still missed the acceptance target.

\pagehead{40}{12.7\quad A second implementation}{Does the failure depend on one history generator?}
A large offset can arise from how a network was trained. To check whether the same limitation occurs without the sequence of earlier revisions, we implemented the first-pass routine and training equations again in JavaScript. We used a different random generator and a disjoint set of 99 networks. This is a sensitivity check by the same investigators.

Each graph has 300 vertices with edge probability one half. We trained on fifteen consecutive additions and branched on three alternatives for the sixteenth. Training used 32 calls per pass. For each branch we tested the updated bank with the old and new fields at seven targets, using 64 calls per first pass. This gives 21 decisions per graph. We randomized the order of the graphs, calibrated on 39, then committed all predictions before scoring the remaining 60. The four scores in the constructed example on page 35 agreed with the native implementation to the digits shown.

\topic{Held-out decisions}
The deterministic bound again saved no calls, this time out of 80,640. The frozen forecast made 112 errors on 41 networks. The whole-network cutoff was 46.351. It accepted 238 of 1,260 decisions (18.89\%) without error, again below the 25\% target. Pooling 819 calibration decisions gave a cutoff of 10.735. It accepted 1,048 decisions and missed 55 on 25 networks.

\begin{center}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
Modification & Strict exits & Calls saved & Wrong of 39 & Graphs\\\midrule
Reverse increment & 0 & 0 & 0 & 0/12\\
Fourfold increment & 0 & 0 & 6 & 2/12\\
16 calls & 0 & 0 & 3 & 1/12\\
Zero field & 216 & 10,320 & 0 & 0/12\\\bottomrule
\end{tabular*}
\end{center}
Each row covers 252 decisions on the first twelve held-out graphs. The zero-field condition again allowed correct early exits. Increasing the displacement or changing the search budget again exposed mistaken acceptances.

\topic{Changing what the reader can see}
Here the reader knows the graph and the common fifteen additions. The three possible continuations gave zero, one and two bits on 24, 24 and 12 graphs respectively. A common prefix sufficed early on twelve graphs, requiring 1,170 of 1,260 probes overall. The different evidence and shorter horizon prevent pooling these widths with those on page 38.

\pagehead{41}{13\quad Deletion requests}{One truthful sign per deletion request}
The statistical screen discarded a necessary distinction between histories (page 39). We now change the evidence deliberately. Suppose a request to withdraw a vote includes its original sign. How much less must the writer retain? This isolates a feature of the reader while keeping the history, the learner and every requested decision fixed.

\topic{One message, many possible questions}
Let \(X_i\in\{-1,+1\}\), \(S_t=\sum_{i\le t}X_i\), \(S_0=0\) and \(Y_t=1\{S_t\ge0\}\). The writer sees \(X_1,\ldots,X_N\). The reader gets the entire factual log \(Y\) free plus a single fixed \(b\)-bit message prepared before the question. At any \(1\le i\le t\le N\) the required answer is
\[
                       1\{S_t-X_i\ge0\}.
\]
A public set \(D\subseteq\{1,\ldots,N\}\) is fixed independently of the votes. At indices in \(D\) the caller supplies just \((i,t)\). Elsewhere the caller also supplies the true \(X_i\). Each request starts fresh. There is no accumulated transcript, sign oracle, validation requirement or charge for a public codebook. A history succeeds only when \emph{every} legal request succeeds. Fix any random coins for the whole experiment. Averaging shows randomization cannot raise optimal joint success under a specified input law.

\topic{Theorem 16. Which histories can share a label?}
Write \(V=\{1\le t\le N:S_t\in\{-1,0\}\}\), \(L=\max(V\cup\{0\})\) and \(d(l)=|D\cap[1,l]|\). For a given \(Y\), histories can use one common message exactly when they agree on
\[
                 K_D=(V,X_{D\cap[1,L]}).
\]
This holds on any proposed successful subset. The set of legal requests may itself vary with the history, so Lemma 1 alone does not give this conclusion.

\textit{Proof.} At a visit \(t\in V\) the answer is \(1\{X_i=-1\}\). Elsewhere it is \(Y_t\). If two histories disagree on a visit at a positive decision, one prefix has \(t/2\) positive votes and the other has more. They share a positive voter. For a negative decision both have a strict majority of negative votes, so share a negative voter. Either index gives one legal request for both histories with opposite answers, even when a sign is required.

Once \(V\) agrees, querying at \(L>0\) forces equality of every omitted sign through \(L\). Conversely the reader uses the stored sign or the caller's sign at a visit, and the log everywhere else. This defines one decoder for the whole class. \finish

\note{The bit is supplied on each eligible request. A single bit of advice shared across the entire problem could save at most one stored bit, since the writer could simply append it.}

\pagehead{42}{13.1\quad Exact coding}{The two zero-error catalogues}
Let \(s_D(b)\) denote maximum joint success and \(b_D(\delta)\) the least integer width giving success at least \(1-\delta\). Rank classes by their conditional mass at each \(Y=y\). The best code keeps the largest \(2^b\) masses there and averages the covered mass over \(y\). Theorem 16 forces this upper bound, and ranking attains it. With \(\imath(A\mid B)=-\log_2 P(A\mid B)\) evaluated at the realization and \(I_D=\imath(K_D\mid Y)\), for every \(g>0\),
\[
        P(I_D\le b)\ \le\ s_D(b)\ \le\ P(I_D\le b+g)+2^{-g}.        \tag{6}
\]
The first set fits in the list. Selected entries below mass \(2^{-b-g}\) weigh at most \(2^{-g}\) together. This is the usual conditional list argument \refn{14}\refn{23}.

\topic{Proposition 17. Maximum class count over factual logs}
Assume every binary path is possible. Write \(C_j=\binom{2j}{j}/(j+1)\) and \([N]=\{1,\ldots,N\}\). With no errors the exact catalogue sizes are
\[
        D=[N]\colon\quad \sum_{j=0}^{\lfloor N/2\rfloor} C_j ,
        \qquad D=\emptyset\colon\quad 2^{\lfloor N/2\rfloor}.
\]
The widths are the ceilings of the base-two logarithms.

\textit{All signs omitted.} Fold a level \(s\) to \(\max(s,-1-s)\). Changes of \(Y\) are precisely the flat steps at height zero. Every change occurs by \(L\). Delete the \(J\) flat steps in the prefix through \(L\). What remains is a nonnegative bridge of length \(2j=L-J\). Its \(C_j\) possible shapes follow by reflection. The log locates the flat steps and unfolds the bridge, recovering the prefix and hence the key. Summing over \(j\) gives the bound. For the all-positive log every such bridge can be followed by positive steps, attaining the sum.

\textit{All signs supplied.} Both endpoints of each flip are visits, counting zero as an initial visit. Remaining optional dates are even with a positive decision or odd with a negative decision. Date one cannot be optional. Two adjacent optional dates would require a flip and hence both would be forced. There are at most \(\lfloor N/2\rfloor\) choices of dates on which to vary membership. Set every odd level to 1 and choose each even level independently from 0 and 2. These paths realize all choices under the same log. \finish

\note{At zero error even the sign-supplied width is linear. In the following limits \(\delta\) is fixed strictly between zero and one. Substituting \(\delta=0\) into the placement formula would incorrectly predict a zero limiting fraction for this catalogue.}

\pagehead{43}{13.2\quad Fair histories}{The cost of the last relevant date}
Now let the signs be independent and fair. Put \(M=|V|\), and count flips \(J\) starting with \(Y_0=1\). Zero is the initial visit and is excluded from \(M\). For \(u_j=2^{-j}\binom{j}{\lfloor j/2\rfloor}\), a visit occurs at date \(j\) with probability \(u_j\) by parity. Reflection gives the same probability for a walk to stay nonnegative for \(j\) steps. A last visit before \(N\) requires an outward step and then survival. Thus
\[
 P(L=k)=\tfrac12 u_k u_{N-k-1}\quad(0\le k<N),\qquad P(L=N)=u_N.
\]
Since \(u_j\sim\sqrt{2/(\pi j)}\), interior Riemann sums give \(L/N\Rightarrow A\) with density \(1/(\pi\sqrt{x(1-x)})\) on \((0,1)\). Its integral is one, leaving no endpoint mass. The \(1-\delta\) quantile is \(q_\delta=\cos^2(\pi\delta/2)\). This is a two-level version of the last-zero arcsine law \refn{24}.

\topic{The information in visits after observing decisions}
With time zero included, consecutive visits one step apart are exactly flips. Thus \(V\) determines \(Y\). From either boundary level, the next wait \(W\) equals 1 with probability \(1/2\), and otherwise equals \(1+F\) for a fresh passage time \(F\) from page 24. Reflection and the strong Markov property give independent identically distributed waits. Therefore \(H(W)=1+h_0/2\), where \(h_0=H(F)\). Flips themselves have independent waits of law \(F\).

On an infinite tape both counts diverge almost surely by recurrence. The strong law for the fraction of unit waits gives \(J/M\to1/2\). Page 24 gives \(J/\sqrt N\Rightarrow |G|\) for standard normal \(G\). In particular both counts are tight on the square-root scale. The likelihood of either record factors into completed waits and a final survival probability. Both survival laws are of order \((r+1)^{-1/2}\) at age \(r\), so the final information is \(O(\log(N+1))\). Apply the almost sure laws for the two empirical mean log losses along their respective diverging counts. No independence of the stopping indices is required. It follows that
\[
 I_\emptyset=\imath(V)-\imath(Y)
       =(1+h_0/2)M-h_0J+o_P(\sqrt N)=M+o_P(\sqrt N).
\]
\note{\textbf{Corollary 18.} By (6), with \(g\to\infty\) and \(g=o(\sqrt N)\), \(b_\emptyset(\delta)/\sqrt N\to c_\delta=2\Phi^{-1}(1-\delta/2)\). The first-passage entropy cancels because the reader already has the decision log. At 95\% coverage this coefficient is 3.91993.}

\topic{Why charging the log would change the problem}
The free record has information \(h_0J+o_P(\sqrt N)\), on the same scale as the message when signs are supplied. Removing the log could also change the classes. With signs supplied, a path and its sign reversal have no common truthful request. They can share a message when considered in isolation without the log, even though their visit sets may differ. Adding the two separate storage costs need not be optimal.

\pagehead{44}{13.3\quad Omitted signs}{When do missing signs cost less than a bit each?}
There are \(d(L)\) missing signs that might matter. Some are already forced by the visits. Write \(m=|D|\), \(h=H(W)=1+H(F)/2\simeq2.924082\) bits, and
\[
 R_D=I_D-I_\emptyset=\imath(X_{D\cap[1,L]}\mid V),\qquad
 \Delta_D={\rm E}[d(L)-R_D].
\]
Given \(V\), the log \(Y\) supplies no further direction information. Each boundary state is fixed by parity, and a sign change occurs exactly at a unit gap, including a first visit at time one. This gives the identity in the original vote coordinates. The mean saving \(\Delta_D\) is the expected divergence in bits from fair independent signs on the selected coordinates through \(L\), conditional on the visits. Give position \(i\) weight \(u_{i-1}\), the chance of a visit just before it. Let \(Q_D\) be the sum of weights in \(D\), and \(B_D\) the sum over starts of consecutive runs in \(D\), including position one if selected.

\topic{Theorem 19. Sharp information bound and equality in the limit}
For every deterministic \(D\), including the empty set,
\[
 \tfrac12 Q_D\le \sum_{i\in D}u_i\le \Delta_D
       \le h Q_D-B_D/32,\qquad
 {\rm E}|R_D-d(L)|\le hQ_D+2/\ln2 .                              \tag{7}
\]
Both constants \(1/2\) and \(h\) multiplying \(Q_D\) are best possible. For any sequence of nonempty sets,
\[
            \Delta_D/Q_D\ \longrightarrow\ h
       \quad\Longleftrightarrow\quad B_D/Q_D\ \longrightarrow\ 0.      \tag{8}
\]
Thus the best saving per unit of weight requires that a vanishing fraction of that weight begin new runs. We do not claim that \(1/32\) is optimal.

\textit{Proof.} At a visit \(i\), knowing \(Y_i\) fixes \(S_i\) and \(Y_{i-1}\) distinguishes its two predecessors. Every such selected sign is forced. Average this count and use \(u_{2j-1}=u_{2j}=(1-1/(2j))u_{2j-2}\) for \(j\ge1\). The case \(N=1,D=\{1\}\) attains \(1/2\). A visit at \(i-1\) followed by an outward step and a later return adds a disjoint forced case of probability \(u_{i-1}(1-u_{N-i})/2\).

\topic{A budget for each position}
Extend the fair tape by two steps and call the extended visit record \(V^+\). At fixed \(V\), projecting a uniform word on \(D\) to dates through \(L\) preserves uniformity. Data processing and the chain rule imply
\[
 \Delta_D\le m-H(X_D\mid V)\le I(X_D;V^+)
 \le \sum_{i\in D} a_i,\qquad a_i=I(X_i;V^+\mid X_{<i}).
\]
The last inequality conditions on all earlier votes in place of only earlier omitted votes. The input signs are independent. The next page bounds each \(a_i\) and measures the loss in this last step.

\pagehead{45}{13.4\quad The sharp constant}{A first return and a six-vote obstruction}
Start at folded distance \(d=\max(s,-1-s)\) from the boundary. For \(d\ge1\), the time \(T_d\) to reach it has the law of the sum of \(d\) independent copies of \(F\), by successive first passages. Let \(e_d=H(T_d)\) and \(e_0=0\). Thus \(e_d\le dH(F)<\infty\) by page 24. Conditioning on the added summand gives \(e_{d+1}\ge e_d\).

\topic{Why the constant is exactly the return entropy}
Given the past, future visits depend on the next step through the next hitting time. After the hit, fresh increments and reflection about \(-1/2\) give the same visit law from either side. The remaining finite observations can only reveal less than the full next wait. At distance zero, the next visit indicator determines the step, giving \(g_0=1\) bit. For \(d\ge1\), conditioning on the first step gives information
\[
        g_d=I(X_{\rm next};T_d\mid S_{\rm start}=s)
            =e_d-\tfrac12(e_{d-1}+e_{d+1})\ge0 .
\]
The two levels at distance \(d\) are \(d,-1-d\). At time \(i-1\) only one has the correct parity, and its probability is at most the central mass \(u_{i-1}\). Telescoping gives, for any cutoff \(r\),
\[
           \sum_{d=0}^r g_d=1+\tfrac12 e_1-\tfrac12(e_{r+1}-e_r)\le h .
\]
Thus \(a_i\le h u_{i-1}\). For \(i\le3\) the distance 3 cannot occur. This saves at least \(u_{i-1}/8\) in the bound on \(a_i\), since \(T_3=3\) has probability \(1/8\) and forces the first step, giving \(g_3\ge1/8\). This follows by averaging the divergence of the posterior step from a fair bit.

\topic{How a break in a run loses information}
For \(Z_i=(X_j:j<i,\ j\in D)\), independence of the input signs makes the exact loss at \(i\)
\[
 a_i-I(X_i;V^+\mid Z_i)=I(X_i;X_{<i}\mid Z_i,V^+).
\]
We can lower-bound this last quantity on any event measurable from the conditioning variables, because each conditional mutual information is nonnegative. At a run start \(i\ge4\), consider a visit at \(i-4\) followed by a next visit exactly six steps later. This is why we extended the log through \(N+2\). In outward coordinates the only paths are
\[
                        +++---\qquad\text{and}\qquad ++-+-- .
\]
They are equiprobable given the extended visits. Swapping them preserves the starting side, the endpoint and the rest of the path. It also preserves all earlier selected signs, because \(i-1\notin D\). The fourth step, at \(i\), is fair under that conditioning and fixed given the whole past and visits. This event is visible in \(V^+\), so it contributes a full bit on its probability mass to the chain-rule loss. The loss is charged to coordinate \(i\) alone.

The event has probability \(u_{i-4}\,2/64\ge u_{i-1}/32\). Losses add by the chain rule, even for overlapping events. Together with the early unused contributions, this proves the upper bound in (7).

\pagehead{46}{13.5\quad Consecutive omissions}{When consecutive omissions attain the bound}
Given the visits, at most \(2^{d(L)}\) sign words are possible. Hence \(P(R_D>d(L)+r\mid V)\le2^{-r}\) for \(r\ge0\). Integrating and adding twice the mean excess to \(\Delta_D\) gives the absolute bound in (7). In particular the error is \(O(\sqrt m)\) for \(m\ge1\), since \(u_j=O(1/\sqrt{j+1})\). It vanishes when \(m=0\).

\topic{A matching estimate from complete intervals}
Write \(p_w=P(W=w)\), \(h_w=-\log_2 p_w\) on the support, and \(\tau_k=\sum_{w>k}p_w h_w\). Given \(V\), the votes in distinct completed intervals are independent. Indeed the visits fix the sides, each completed interval allows exactly the words giving that first return, and the unfinished tail imposes only its own survival constraint. Under the fair law every admissible concatenation has equal weight.

The following lower bound uses completed intervals alone and requires no approximation of the masses at individual distances. A completed interval of length \(w\) has \(2^w p_w\) possible words. Its entire saving \(h_w\) counts if all its dates are omitted. A partly omitted interval contributes a nonnegative saving by projection. For \(i\in D\) let \(r_i\) be the number of dates from \(i\) through the end of its run, inclusive. A visit at \(i-1\) starts an interval of length \(w\le r_i\) with unconditional joint probability \(u_{i-1}p_w\). Consequently
\[
 \sum_{i\in D}u_{i-1}(h-\tau_{r_i})\le\Delta_D,\qquad
 \frac{B_D}{32}\le hQ_D-\Delta_D\le
                  \tau_k Q_D+hkB_D \quad(k\ge1).                      \tag{9}
\]
For the last inequality take integer \(k\ge1\). Only the final \(k\) dates of each run might have remaining length below \(k\). Their total weight is at most \(kB_D\), since the weights are nonincreasing.

Divide by \(Q_D>0\). Necessity in (8) follows from the left side. For sufficiency first fix \(k\), let the run-start fraction tend to zero and then send \(k\) to infinity. The tail tends to zero by finite entropy. For the first \(m\) positions \(B_D=1\) and \(Q_D\to\infty\), proving sharpness of \(h\). \finish

\topic{A bound for finite blocks}
If all runs have length \(b\), their weights are nonincreasing within each run while \(\tau_{r_i}\) is nondecreasing. The weighted mean of these tails is at most their ordinary mean (sum the pairwise products of opposite differences). Thus
\[
       \Delta_D\ge (h-\bar\tau_b)Q_D,\qquad
       \bar\tau_b=\frac1b\sum_{j=1}^b\tau_j
                  =\sum_w p_w h_w\min\{1,(w-1)/b\}.
\]
This estimate is uniform in the block locations and in \(N\). It also proves sharpness for a single growing block even when its total weight tends to zero.

\topic{How large can the dependence between the two parities be?}
For \(w\ge4\), the first two and last two signs are fixed in outward coordinates. The entropies of the odd and even subsequences therefore sum to at most \(w-4\). The joint entropy is \(w-h_w\), so their mutual information is at most \(h_w-4\). At lengths 1 and 2 it is zero. Since \(p_1=1/2,\ p_2=1/4\), averaging gives \(c_*\le h-2\) for the coefficient defined on page 47.

\pagehead{47}{14\quad Alternation and blocks}{The cost of separating adjacent signs}
For the expected-length comparisons, allow a variable-length binary message. Require zero errors and a prefix-free set of messages at each factual log. Let \(\ell_D\) be the minimum expected number of bits. Conditional on \(Y\), a correct message determines \(K_D\) by Theorem 16. The entropy bound for a prefix code follows by applying nonnegative relative entropy to normalized code weights \(2^{-\ell}\) and using Kraft's inequality. Rounding each conditional information up gives an attainable prefix code. Thus
\[
 0\le\ell_D-\big[H(V\mid Y)+{\rm E}d(L)-\Delta_D\big]<1 .
\]
This is a different objective from the fixed-width, fixed-error experiment on page 63.

\topic{Corollary 19.1. Same density, different expected lengths}
Here \(b\) is a block length and \(2b\) divides \(N\). Schedule \(A\) omits signs on odd dates. Schedule \(C\) repeats \(b\) dates with signs supplied followed by \(b\) dates with signs omitted. Each omits half the signs. At every prefix \(d_C(l)\le d_A(l)\), and the counts differ by at most \(\lceil b/2\rceil\). At \(N=2^{32}, b=2^{18}\), the optimal expected length for \(A\) exceeds that for \(C\) by more than \textbf{4,500 bits}. If \(b\to\infty\) and \(b=o(\sqrt N)\), then
\[
 \frac{\ell_A-\ell_C}{\sqrt N}
                 \ \longrightarrow\ \sqrt{2/\pi}\,c_*>0,\qquad
 c_*=\sum_w p_w I(O_w;E_w).
\]
Here \(O_w,E_w\) are the odd and even subsequences of a uniformly chosen first-return word of length \(w\), in outward coordinates. Both schedules have the same limiting density at each macroscopic date and the same leading fixed-width rate at positive error by Theorem~20.

\textit{Proof.} At length \(w\) the two projected savings are their respective word lengths minus their entropies. They are nonnegative and sum to \(h_w-I(O_w;E_w)\). Hence \(c_*\le h\), and the two length-six words on page 45 give \(c_*\ge1/32\). Pair potential interval starts \(t,t+1\) with \(t\) even, starting at zero. The omitted parity within a fresh interval alternates between them. Since \(u_{t+1}\le u_t\), together they contribute at most \(u_t(h-c_*)\) in expectation, including at the right edge where unfinished intervals contribute zero. Thus \(\Delta_A\le Q_A(h-c_*)\).

For the reverse estimate fix \(k\). Pairs with \(t+1+k\le N\) contribute at least \(u_{t+1}(h-c_*-\tau_k)\) by retaining lengths through \(k\). The discarded starts have total weight at most \(k+1\) uniformly in \(N\), and \(\sum_{t\ {\rm even}<N}(u_t-u_{t+1})\le1\). Since \(Q_A=N u_N\sim\sqrt{2N/\pi}\) by the central binomial recurrence, taking \(N\) and then \(k\) to infinity gives \(\Delta_A/Q_A\to h-c_*\).

For \(C\), page 46 gives \(\Delta_C/Q_C\to h\). The weight comparison on page 48 gives \(Q_A-Q_C=O(\sqrt b)\). The difference of the mean counts is \(O(b)\). Subtracting the two expected lengths proves the limit. The next page checks the finite claim. \finish

\topic{A comparison that matches every date}
Choose a schedule or its complement by a fair coin known to both parties, independently of the votes. Write \(\bar\ell_A,\bar\ell_C\) for the resulting averages. For each family every date has omission probability \(1/2\), and every prefix has mean count \(l/2\). Thus the difference in expected lengths isolates the saving from dependence up to one bit of coding overhead.
\pagehead{48}{14.1\quad Finite verification}{Certifying the difference in expected bits}
\topic{A lower bound from thirteen even lengths}
For \(w=2j+2\), omit the forced endpoints and count the \(n=C_j\) nonnegative bridges of length \(2j\). Let \(m_z\) denote multiplicities of their projections onto one parity. Reversal and sign change exchange the parities, preserving the multiset of counts. Since a pair of projections determines the whole word,
\[
              n I(O_w;E_w)=n\log_2 n-2\sum_z m_z\log_2 m_z .
\]
Write \(a(v)=\lfloor\log_2(v^{1024})\rfloor\), found exactly by integer bit length. A lower numerator for \(1024 n I\) is \(T_w=\max(0,na(n)-2\sum_z m_z(a(m_z)+1))\). Since \(p_w=n2^{-w}\), dropping the nonnegative remaining terms gives
\[
        c_*\ \ge\ \frac{\sum_{w=2,4,\ldots,26}2^{26-w}T_w}{2^{36}}
                   =\frac{14{,}065{,}277{,}436}{68{,}719{,}476{,}736}>.204 .
\]
One program enumerated the words. A second advanced counts by current height and projected prefix, dropping steps below zero or too high to return. Both gave the same integer. At length 26 the calculation used 208,012 words and 2,048 nonempty classes per parity.

\topic{Bounding the uncomputed tail}
Write \(K=b/2=2^{17}\). For \(j\ge1\), \(p_{2j}=u_{2j-2}/(4j)\le1/(4j^{3/2})\) by induction on the central binomial recurrence. Since \(x\log_2(1/x)\) increases up to \(1/4\), this bounds the entropy term by \((2+1.5\log_2 j)/(4j^{3/2})\). The bound decreases on \(j\ge1\). Summing its first term and integral and adding the half-bit from \(W=1\) gives \(h\le1+(2+3/\ln2)/2<4.25\). In the block average use \(j/K\) up to \(K\), bound \(\sum_{j\le K}j^{-1/2}\le2\sqrt K\), then integrate the remainder. Thus
\[
             \bar\tau_b\le\frac{2(2+1.5\log_2 K)+3/\ln2}{2\sqrt K}<.083 .
\]
Wallis' lower bound \(u_N\ge\sqrt{2/(\pi(N+1))}\) gives \(Q_A>52{,}000\). Let \(P\) denote the complementary first blocks of length \(b\). By monotonicity, \(Q_{P}-Q_C\le\sum_{j<b}u_j\) by telescoping successive blocks. Also \(0\le 2Q_A-Q_{P}-Q_C\le1\) by the alternating sum. Hence \(Q_A-Q_C\le(1+1+1.6\sqrt b)/2<411\), using \(u_j<.8/\sqrt j\) for \(j>0\).

The expected saving exceeds \((.204-.083)52{,}000-4.25(411)-1=4{,}544.25\) bits. The final bit allows for integer code lengths.

\topic{Matching every marginal probability}
Let \(A',P\) be the complements and \(U=\sum_{j<N}u_j\). At each possible start, the two alternating phases project onto opposite parities. Their combined saving is at most \(U(h-c_*)\). Both block phases have runs of length \(b\), so their combined saving is at least \(U(h-\bar\tau_b)\). Thus
\[
  \bar\ell_A-\bar\ell_C\ \ge\ \tfrac12 U(c_*-\bar\tau_b)-1
                     >6{,}290\ \text{bits},
\]
since \(U\ge2Q_A-1>103{,}999\). This comparison charges the same expected number of signs through every possible last date. The schedule is public. Neither a hidden phase nor a data-dependent choice is allowed.
\pagehead{49}{14.2\quad Reversing the blocks}{When does the order outweigh the saving?}
A schedule can save more information per unit of weight and still cost more. The reason is that the reader may need more of those signs before the last visit. This distinction becomes visible when a block spans about \(\sqrt N\) dates.

\topic{Corollary 19.2. A change of order at the square-root scale}
Let \(P\) omit the first block in each period and supply the second. Keep \(A,C\) as on page 47. Set \(\gamma=\sqrt{2/\pi}\,c_*\). For \(N\) a multiple of \(2b\), \(b\to\infty\), and \(b=o(N)\),
\[
 \begin{aligned}
   \ell_A-\ell_C   &= \gamma\sqrt N + b/4 + o(\sqrt N+b),\\
   \ell_A-\ell_{P}&= \gamma\sqrt N - b/4 + o(\sqrt N+b).
 \end{aligned}
\]
If \(b/\sqrt N\to\lambda<\infty\), the second difference divided by \(\sqrt N\) tends to \(\gamma-\lambda/4\). For \(\lambda<4\gamma\) either block order eventually costs less than alternation. For \(\lambda>4\gamma\) the order decides which costs less. At equality see the finer scale on page 67. Pages 46 and 48 give \(.204\sqrt{2/\pi}<\gamma\le(h-2)\sqrt{2/\pi}\). Away from this scale the remainder may absorb the smaller term.

\textit{Proof.} Let \(U=Q_P+Q_C\). Page 48 gives \(0\le 2Q_A-U\le1\) and \(0\le Q_P-Q_C\le 1+1.6\sqrt b\). Thus both block weights differ from \(Q_A\) by \(O(\sqrt b)\). The proof on page 47 gives \(\Delta_D-\Delta_A=\gamma\sqrt N+o(\sqrt N)\) for either block schedule \(D\) throughout this range. To compare the counts put \(r=l\bmod 2b\), \(z_b(l)=\min(r,2b-r)\). Counting within the last period gives
\[
 2(d_A(l)-d_D(l))=(l\bmod 2)\ \pm z_b(l),
\]
with plus for \(C\) and minus for \(P\). The mean of \(z_b/b\) in a full period is \(1/2\), by summing the two arithmetic progressions.

On each compact subinterval of \((0,1)\), page 43 and the central binomial estimate give \(N P(L=l)=1/(\pi\sqrt{x(1-x)})+o(1)\) uniformly for \(x=l/N\). The density varies by \(o(1)\) across each period since \(b=o(N)\). Replace it by its first value in each complete period. At most two partial periods remain, of total mass \(O(b/N)\). The excluded endpoint mass tends to zero as the compact intervals exhaust \((0,1)\), by the arcsine law. Since \(0\le z_b/b\le1\), we obtain \({\rm E}z_b(L)/b\to1/2\). Combine the two estimates with the one-bit rounding allowance. \finish

\topic{A finite reversal at the same horizon}
Take \(N=2^{32}\) and now \(b=2^{22}\). For \(l<N\), Wallis gives \(u_j\ge\sqrt{2/(\pi(j+2))}\) for either parity, hence \(P(L=l)\ge2/(\pi(N+3))>1/(2N)\). Therefore \({\rm E}z_b(L)>b/4\). Each ordered mean count gap, from \(P\) to \(A\) and from \(A\) to \(C\), exceeds \(b/8-1/2>524{,}287\). Any saving is at most \(hU<4.25(104{,}858)\), using \(U\le2Nu_N<1.6\sqrt N\). Allowing one bit for coding, each gap still exceeds \textbf{78,000 expected bits}. The two orders put alternation on opposite sides of the comparison.
\note{As a check, exact arithmetic verified the phase identities and central masses for all 645 admissible pairs through \(N=256\). At \(b=\sqrt N\), numerical summation of the law on page 43 gave \({\rm E}z_b(L)/b=0.46217\) at \(N=2^{10}\) and \(0.49554\) at \(2^{22}\). This checks the count term alone.}

\pagehead{50}{14.3\quad A shared count}{The contribution of a shared count}
Write \(\lambda_*=4\gamma\). The deterministic bound on page 74 places this threshold above two. We first isolate the quantities needed to establish its sign, then compare a sampling estimate with certified bounds. At \(b/\sqrt N\to\lambda\), the limiting difference between alternation and omitting the first block, divided by \(\sqrt N\), is \((\lambda_*-\lambda)/4\). A useful numerical question is whether \(\lambda=2\) lies above or below the threshold. First we derive a bracket that requires no random samples.

\topic{A statistic visible in both strings}
Remove the forced endpoints of an excursion of length \(2j+2\). The interior is uniform among \(C_j\) Dyck paths. Put \(p_j^*=C_j/4^{j+1}\), and let \(I_j\) denote the mutual information of its two parities. Removing fixed signs and interchanging parities preserves this information. If \(K\) counts the upward steps at odd interior positions, the even positions contain \(j-K\) upward steps. Each string determines \(K\). Hence \(I_j\ge H(K)\) by data processing.

The count has the Narayana law \refn{32}. To see this, mark odd and even rises by \(x,y\) and count semilength with \(z\). The two generating series for paths starting in opposite phases satisfy \(A=1+zxBA,\ B=1+zyAB\) by first-return decomposition. With \(T=zAB\), \(T=z(1+xT)(1+yT)\). Lagrange inversion in \(A=1+xT\) at \(y=1\) gives
\[
 P(K=k)=\frac{\binom j{k-1}\binom jk}{jC_j}\quad(1\le k\le j).
\]
Writing \(C(j,k)\) for a binomial coefficient, Wallis gives \(C(j,k)\le .8\,2^j/\sqrt j\) and \(C_j\ge4^j/[2\sqrt j(j+1)]\). Thus for \(j\ge16\) the largest atom is at most \(1.5/\sqrt j\), so \(I_j\ge\tfrac12\log_2 j-.6\).

\topic{Summing the unresolved lengths}
For \(J=2^r,\ r\ge4\), define \(T_r=\sum_{j\ge J}p_j^* I_j\). Since \(2p_j^*=u_{2j}-u_{2j+2}\), the tail mass is \(u_{2J}/2\), between \(.277/\sqrt J\) and \(.283/\sqrt J\). On each band \(2^i\le j<2^{i+1}\), the lower bound is \(i/2-.6\). Page 46 gives \(I_j\le-\log_2 p_j^*-4\le1.5(i+1)\). Summing the initial value times the tail mass, then each increment times the subsequent mass, gives
\[
 \frac{.277}{\sqrt J}(r/2-.6+2.414/2)\le T_r\le
 \frac{.283}{\sqrt J}\,1.5(r+1+2.415).
\]
Here \(\sum_{s\ge1}2^{-s/2}=1+\sqrt2\). For \(r=4\) one can improve the upper bound. Since \(p_j^*\le .142j^{-3/2}\) and \(x(-\log_2 x-4)\) is increasing over this range, integrate the decreasing majorant from 15 to infinity. This gives \(T_4\le .284[1.5\log_2 15+3/\ln2-\log_2(.142)-4]/\sqrt{15}<.661\).

\note{Counting through \(j=15\) as on page 48 with log denominators 4,096 and rounding both ways gives \(.230053< c_*-T_4 <.230217\). Thus \(.4105<c_*<.892\) and \(\mathrm{1.30}<\lambda_*<\mathrm{2.85}\) using only deterministic bounds.}

\pagehead{51}{14.4\quad Estimating the middle lengths}{Sampling one parity at a time}
We can reduce the interval on page 50 if we accept a sampling model. We keep the short sum and the remaining infinite tail deterministic. Only semilengths \(16\le j<131{,}072\) are sampled. No long vote histories are simulated in this calculation.

\topic{Why one projection suffices}
Set \(p=C_j/4^j=4p_j^*\), the probability that a fair word of length \(2j\) is a Dyck path. Draw a uniform Dyck path, and call its odd subsequence \(O\). Let \(q(o)\) be the probability that uniform even steps complete a fixed odd string \(o\) to a Dyck path. Then
\[
 P(O=o)=2^{-j}q(o)/p,\qquad
 Z=\log_2(q(O)/p),\qquad I_j=-\log_2 p-2{\rm E}Z .
\]
Indeed \({\rm E}Z=j-H(O)\). Reversal with sign change makes the two projected entropies equal, while the joint entropy is \(\log_2 C_j\). This calculation removes the need to store a frequency table for exponentially many strings.

We draw \(j\) positive and \(j+1\) negative steps in a uniform random order. Rotate immediately after the first global minimum, then drop the last negative step. The rotation is the unique one with nonnegative proper prefix sums, since the net sum is \(-1\). There are no periodic words with this net sum. Thus every valid path has exactly \(2j+1\) preimages.

\topic{Evaluation and clipping}
At each pair of steps the first sign is fixed. Kill paths that pass below zero, then split the remaining mass equally over the two possible second signs and kill any negative outcome again. The final mass at zero is \(q\). For speed the program also discards heights too large to return and tracks mass lost to a separate computational ceiling. It doubles that ceiling until the latter lost mass is at most \(10^{-10}\max(q_{\rm kept},p/1024)\). The lost mass bounds any missing contribution to \(q\). The unrestricted recurrence agreed with direct counts on all odd strings through \(j=10\).

Replace \(Z\) by \(Z'=\max(Z,-10)\). The likelihood formula shows \(P(Z<-t)\le2^{-t}\) by summing over at most \(2^j\) strings. The resulting estimate is biased downward. The total bias is at most \(2(.071)2^{-10}/\ln2<.000201\) using the mass beyond \(j=15\).

\topic{Frozen allocation}
For each \(B=2^i,\ 4\le i\le16\), sample \(j\) uniformly from \(B,\ldots,2B-1\), then sample the path. Each observation contributes
\[
 Y=Bp_j^*(-\log_2 p-2Z'),\qquad
 n_B=\max(192,\lfloor5{,}120{,}000/B\rfloor)
\]
with \(n_B\) independent observations in the band under the sampling model. Here \(Y\) denotes a scalar score only on pages 51--52. The sum of band means estimates the clipped middle contribution. A separate pilot determined fixed centers. The production design and seed rule were committed before the run.

\pagehead{52}{14.5\quad Sampling uncertainty}{A statistical estimate of the crossover}
Let \(g_B\) be the pilot mean rounded to four decimals, zero for the last band. Condition on the pilot. Index all production draws by \(s\), and write \(X_s=(Y_s-g_B)/n_B\) within each band. Denote the sum of the band means by \(M\), its expectation by \(\mu\), and \(\sum_s X_s^2\) by \(R\).

\topic{A finite confidence calculation}
Use the fixed number \(t=1800\). Since \(-10\le Z'\le-\log_2 p\) and \(p_j^*\le .142 j^{-3/2}\),
\[
 |Y|\le .142\,[22+1.5\log_2(2B)]/\sqrt B.
\]
Substitution of the centers and sample sizes gives \(|tX_s|<.39\) for every possible draw. For either sign, with \(m=\sum_s{\rm E}X_s\), independence and \(1+x\le e^x\) give
\[
 {\rm E}\left[e^{\mp t m}\prod_s(1\pm tX_s)\right]\le1 .
\]
The variable is nonnegative. Apply Markov's inequality at 200 and use \(\ln(1+x)\ge x-x^2\) for \(x\ge-1/2\). Taking a union bound over both signs yields, with probability at least .99,
\[
               |M-\mu|\le\ln(200)/t+tR .
\]
The centers cancel in the difference. The argument allows distinct laws and sample sizes. Choosing centers or \(t\) after seeing the production output would require a different justification.

\topic{Observed values and remaining error}
Across 640,071 draws, \(M=0.39449632\) and \(R\simeq5.59069\,10^{-7}\). The radius is below .003951. We allow another .000010 for numerical error in the estimate and radius together. This allowance is an assumption. The implementation uses double precision and reproducible pseudorandom streams. The confidence statement assumes independent ideal draws and that the numerical allowance holds. Exact replay cannot prove either assumption.

By page 50, \(.006967<T_{17}<.023938\). Add the exact short-sum bracket, the two-sided error above and the one-sided clipping correction. With outward rounding the resulting 99\% interval is
\[
  .627<c_*<.653,\qquad .500<\gamma<.522,\qquad
                    2.001<\lambda_*<2.085 .
\]
The last step uses \(.79788<\sqrt{2/\pi}<.79789\). The uncomputed tail contributes more interval width than sampling. More draws limited to the same bands cannot remove that uncertainty.

\note{At \(b/\sqrt N\to2\), the statistical interval favors both block orders over alternation asymptotically. Page 74 gives the final deterministic comparison. The leading limits alone do not fix a finite-horizon ordering. Page 67 studies the critical window. The next pages give a deterministic bound.}

\pagehead{53}{15\quad Deterministic bounds}{What one tape reveals about the stopping time}
The confidence interval raises a question about the proof itself. Can we locate the crossing without assuming an ideal random generator? We now replace the sampling argument by a finite calculation with a bound on the cost of every approximation.

\topic{Proposition 19.3. A stopping-time identity}
Condition on the first step going outward and use outward coordinates. That step is now fixed at \(+1\). Group signs into pairs starting at the first step. Write \(R\) for the pair of first return, so \(W=2R\) under this condition. Let \(U,V'\) denote the entire odd and even tapes, continued independently after the return. They are independent before conditioning on \(R\).
\[
  2c_*=I(U;V'\mid R)=H(R\mid U)+H(R\mid V')-H(R).
\]
Indeed the unit wait contributes zero in the original mixture. After a specified return the unused tails are independent fresh signs. The second identity follows from the chain rule, independence and the fact that both tapes determine \(R\). All terms concerning \(R\) are finite by page 24. Equivalently one may first censor the time and then pass to the limit, with entropy error bounded by the vanishing tail entropy.

Let \(R_n=\min(R,n+1)\), \(E_n=H(R_n\mid V')\), and \(s=P(R>n)=u_{2n}\). On survival put \(K=R-n\) and let \(F_n=H(K\mid V',R>n)\). At the first pair \(V'\) decides whether we stop, whereas \(U\) leaves one bit of uncertainty. On survival the first pair is \(++\). From a positive even height the order within any subsequent pair is immaterial to first return. The two signs are exchangeable, including in the pair that hits zero. Hence \(H(R_n\mid U)=1+E_n\), with the same residual entropy for either tape. Splitting at the censoring event gives
\[
 c_*=\tfrac12(1-H(R_n))+E_n+
       \tfrac{s}{2}\big[2F_n-H(K\mid R>n)\big].                    \tag{10a}
\]
The walk survives \(n\) pairs precisely when the \(2n-1\) steps after the forced step stay nonnegative relative to their start. Reflection gives \(u_{2n-1}=u_{2n}\).

\topic{Why the identity helps}
We only need the uncertainty of a sequence of stop decisions conditional on one tape. The unobserved signs can be integrated out one at a time. A finite list of distributions replaces the list of every possible observed string. We bound the error when two distributions share a label. The last term in (10a) requires a separate bound because the mean return time is infinite.
\pagehead{54}{15.1\quad The remaining pairs}{How much uncertainty survives the cutoff?}
In this argument all laws condition on \(R>n\). Let \(D\) be half the height at pair \(n\). Absorption of the mean-zero pair increments gives \({\rm E}D=1/(2s)\). Future signs are fresh.

\topic{An upper bound and a useful moment}
The survival ratio \(P(K>j)=u_{2(n+j)}/u_{2n}\) lies between \(\sqrt{n/(n+j)}\) and \(\sqrt{m/(m+j)}\) for \(m=n+1/2\). Square the single-step recurrence on page 44 and multiply. Thus \(K\) lies in stochastic order between the ceilings of \(nZ\) and \(mZ\), where \(Z=A^{-2}-1\) for uniform \(A\) on \((0,1)\). Integration gives \({\rm E}\log_2 K\ge\log_2 n+2\) since \({\rm E}\ln Z=\ln4\).

Code against the law of \(\lceil mZ\rceil\). Its mass at \(k\) is at least the density of \(mZ\) at \(k\), namely \((1+k/m)^{-3/2}/(2m)\). The resulting cross entropy, using \({\rm E}\ln(1+Z)=2\), gives for \(n=2^r\ge1024\)
\[
 H(K)\le\log_2(2m)+1.5(2+1/m)/\ln2<r+5.34.
\]
Given \(K=k\), the final even sign has to be negative. Relative to the unconditioned fresh even tape, this costs at least one bit of divergence. Hence \(F_n\le H(K)-1\).

\topic{Two counts in the remaining walk}
Revealing \(D\) can only lower the residual entropy. At fixed \(D=d\), the fresh tapes are independent and exchangeable, and determine \(K\). If \(A_1\) counts rises on one tape through pair \(K\), the other has \(K-d-A_1\). As on page 50, both determine the same count given \(K,d\). The identity on page 53 and data processing now give
\[
                     2F_n\ge H(K,A_1\mid D).
\]
For \(k\ge d\), \(a+b=k-d\), the joint probability at \(k,a\) given \(d\) is
\[
                \frac{d}{k}\,4^{-k}\binom ka\binom kb.             \tag{10b}
\]
To see the factor, reverse and negate the half-height increments in the \(k\) pairs. They are at most one, have sum \(d\), and must have strictly positive partial sums. Exactly \(d\) cyclic starts work, counting indices even for periodic words. Extend the sums to all integer times with shift \(d\) per period. Each integer level is visited and its last occurrence is precisely a valid start, since any later descent below it would require crossing it again. Shifting by one period shifts levels by \(d\). Uniform choices with the two counts fixed are invariant under these rotations.
\pagehead{55}{15.2\quad A bound on the tail entropy}{The cost of hitting at a specified time}
The two binomial masses in (10b) are each at most \(.8/\sqrt k\). Taking negative logarithms and averaging gives
\[
 H(K,A_1\mid D)\ge 2{\rm E}\log_2 K-\log_2(.64\,{\rm E}D)
          \ge 2(r+2)-\log_2(.32/s).
\]
This uses Jensen's inequality only on \(D\). The ratio \(.32/s<2^{r/2-.8}\) follows from Wallis for the cutoffs used here. The following refinement matters because we need to distinguish two close coefficients.

\topic{Charging the displacement from the central binomial mass}
For \(0\le a\le k\) we can multiply the bound \(.8/\sqrt{k}\) by
\[
           \exp\!\left[-\frac{2}{k+1}
                  \left((a-k/2)^2-\tfrac14\right)\right].
\]
Indeed, from the central mode outwards each ratio of adjacent masses is \((1-x)/(1+x)\) with \(x=(2a+1-k)/(k+1)\) on the upper side for the step from \(a\) to \(a+1\). Use \(\ln((1-x)/(1+x))\le-2x\), sum and reflect. At fixed \(k,d\), (10b) gives a hypergeometric count with mean \((k-d)/2\) and variance \((k^2-d^2)/(4(2k-1))\). Thus the expected gain in natural log units from both factors is at least
\[
                \frac{d^2-1+(k^2-d^2)/(2k-1)}{k+1}.
\]
This is nonnegative. For \(d\ge16\), \(k\ge d\), it is at least \((30/31)d^2/(k+1)+7/17\), by separating the coefficient of \(d^2\).

\topic{A reciprocal moment}
The first passage through \(2d\) levels has generating function \({\rm E}[x^K\mid d]=v^d\), where \(v=x/(1+\sqrt{1-x})^2\). This follows by multiplying independent one-level generating functions, each solving \(f=z(1+f^2)/2\) at \(z=\sqrt x\). Integrate against \(dx/x\) using \(x=4v/(1+v)^2\) to obtain
\[
 {\rm E}[1/K\mid d]=\int_0^1 v^{d-1}\frac{1-v}{1+v}\,dv
 \ge\frac{1}{2d(d+1)}.
\]
Since \(K\ge d\), the expectation of \(d^2/(K+1)\) is at least \(d^2/[2(d+1)^2]\). Ballot counting gives \(P(D=d)=(2d/n)4^{-n}C(2n,n+d)/s\le2d/n\). Thus \(P(D<16)\le240/n\). For \(n\ge4096\) the gain in bits exceeds
\[
        (1-240/4096)\left[\tfrac{30}{31}\tfrac{256}{578}
                  +\tfrac7{17}\right]/.694>1.12 .
\]
\pagehead{56}{15.3\quad Information lost in a merge}{A finite computation with a charge for compression}
Use nonnegative vectors \(v\) of joint masses on surviving half-heights \(h\ge1\), one vector per observed prefix or group of prefixes. Write \(m=|v|=\sum_h v_h\) and \(G(v)=mH(v/m)\) with \(G(0)=0\). After pair one the sole surviving vector has mass \(1/2\) at height one. There is no first-pair uncertainty on the even tape.

\topic{Branch, stop, then group}
For an observed positive or negative sign the next surviving vectors, in joint mass units, have entries
\[
       v^+_h=(v_h+v_{h-1})/4,\qquad v^-_h=(v_h+v_{h+1})/4,
               \qquad v_0=0.
\]
Only the negative branch can stop, with mass \(v_1/4\). Add \(G((v_1/4,|v^-|))\) to the running total. This is the mass-weighted entropy of the next stop indicator conditional on the observed sign. Later signs are independent. The entropy chain rule therefore gives \(E_n\) exactly when all surviving children are kept separate.

For any group of children \(v_i\) replace them by \(v=\sum_i v_i\). The computed future uncertainty can increase by at most
\[
                            G(v)-\sum_i G(v_i).
\]
Indeed revealing the old label reduces the entropy of the remaining stop time given the future observed tape by a conditional mutual information. Given the present height, the fresh tape and remaining signs are independent of that label. Data processing bounds the reduction by the information the height carries about the label, exactly the displayed charge after multiplying by mass. Applying this argument to the exact remaining entropy at each stage telescopes. The bound allows arbitrary choices of groups.

\topic{Integer masses and disappearing paths}
Each branch entry is rounded down to a multiple of \(2^{-62}\) after division. A height ceiling also drops mass. Regard each loss as deleting a subpopulation after the next observed sign and before charging the stop indicator. The remaining entropy can only decrease. At a stage losing total mass \(\delta\), revealing a discarded flag costs at most \(H_2(\delta)\) by concavity, padding to unit mass. The discarded paths contribute at most \(\delta\log_2(n+1)\). A tangent at \(2^{-50}\) gives \(H_2(\delta)\le 2^{-49}+50\delta\).

Let \(A\) be the computed stop sum, \(B\) the sum of merge charges, and \(d_0\) the total mass discarded. With the arithmetic allowance \(\epsilon\) on the next page we obtain
\[
             A-B-\epsilon\le E_n\le
                     A+\epsilon+n2^{-49}+65d_0 .
\]
The lower limit pays for grouping and the upper limit pays for discarded mass. A small change in the raw estimate alone would give neither guarantee.
\pagehead{57}{15.4\quad Initial enclosure}{A first deterministic enclosure}
For the recurrence on page 56 we grouped vectors by rounded mean and standard deviation of the surviving height. These choices affect tightness only. Every grouping pays the entropy charge. The finer partition at \(n=4096\) yielded the narrowest interval.

\begin{center}\small
\begin{tabular*}{.99\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Pairs & Peak groups & Stop sum & Charge & Lower limit & Upper limit\\\midrule
1,024 & 4,299 & 1.852416 & .011176 & 1.8880 & 2.1736\\
4,096 & 4,299 & 1.947393 & .016159 & 1.9548 & 2.1298\\
16,384 & 4,299 & 2.009085 & .031273 & 1.9564 & 2.1251\\
4,096 fine & 10,632 & 1.945734 & .012614 & 1.9608 & 2.1245\\
\bottomrule
\end{tabular*}
\end{center}
The limits for \(\lambda_*\) are rounded outwards. The shortest run omits the optional variance gain on page 55. The stop sums and charges are displayed to six decimal places. The calculation uses the unrounded integers.

\topic{What the computation needs to certify}
Mass-weighted entropy is \(f(\sum x)-\sum f(x)\), with \(f(x)=x\log_2 x\) and \(f(0)=0\). The checker uses integer masses, rescales by \(2^{62}\), and approximates logarithms with a uniform error below \(2^{-32}\). The total error in the stop sum and charge is below \(\epsilon=8n\,2^{-32}\) because each positive or negative sum of \(f\) terms uses at most one unit of mass per stage. The archive derives the interpolation bound, specifies the integer widths and checks the discarded mass. It also checks small cases by enumerating full tapes and by retaining each prefix separately.

For the fine run \(s\in(.008815,.008816)\), \(H(R_n)\in(3.695412,3.695413)\) from the central recurrence and the censor mass. With rounding and dropped paths included, \(1.933111<E_n<1.945744\). Pages 54--55 bound the residual bracket in (10a) between \(6.58\) and \(15.34\). Substitution yields
\[
     .614400<c_*<.665660,\qquad 1.9608<\lambda_*<2.1245 .
\]
These are computer-assisted bounds. The exact integer computations and analytic inequalities are part of the evidence. The formal checks cover only selected steps.

\topic{Where the remaining uncertainty comes from}
The merge charge contributes about .0126 of the width in \(c_*\), and the tail bracket contributes about .0386. Even eliminating the entire charge at this cutoff while keeping the same upper estimate would give a lower endpoint near .627, barely above \(\sqrt{\pi/8}\). Changing the partition changes the estimate as well. Increasing the cutoff alone need not improve both endpoints.

\note{This first calculation still allows both signs at \(\lambda=2\). The sampling interval on page 52 favors one sign. Pages 58--60 sharpen both deterministic endpoints without using the samples.}
\pagehead{58}{15.5\quad Information at the cutoff}{The height the reader cannot see}
Page 54 gave the reader the exact height at the cutoff. This made the remaining problem easier. We can now measure part of what that gift cost. Keep \(n=4096\). Given survival, let \(P\) be the observed prefix, \(V\) the fresh even tape and \(D\) the current half-height. Then
\[
 F_n=H(K\mid D,V)+I(D;K,V\mid P).
\]
Indeed \(V\) is independent of \(D,P\), and the future given \(D\) does not depend on the prefix. A channel \(Z\) computed from \(K,V\) therefore gives a lower bound on the second term. We use the time of return and the number of positive signs observed by that time. At a fixed height their joint law is (10b).

\topic{Proposition 19.4. A lower bound with the height retained}
Let \(v_g\) be the terminal vectors of the filter on page 56. For a vector \(v\) of positive total mass, write \(J(v)=|v|I_v(D;Z)\), using \(v/|v|\) as the prior. Put \(J(0)=0\). With the charges and units of page 56,
\[
 E_n+sF_n\ \ge\ A-B-\epsilon
       +\tfrac{s}{2}H(K,A_1\mid D)+\sum_g J(v_g).                \tag{11}
\]
The terms on the right share one error budget. In particular the last sum need not itself be a lower bound on the information at the original, unmerged prefixes.

\topic{Proof}
Apply the recursion to the entropy of the entire remaining return time given the observed tape. Subtract, on paths surviving the cutoff, the expected future entropy \(H(K\mid D=d,V)\) at their final height \(d\). This subtraction is linear in every current vector because the evolution from each current height is fixed. Thus it cancels in a merge. Knowing the old group can still reduce the first term by at most the information the present height carries about that group, just as on page 56.

A removed subpopulation has nonnegative residual after subtraction. Reveal whether it survives to the cutoff, its observed prefix and its final height on survival. Its future signs are still fresh because removal uses only the transition reached so far. Conditioning proves the claim, so dropping that subpopulation remains valid for a lower bound. At the cutoff the residual is exactly the mass-weighted information about the height, which dominates \(J\). Telescope and restore the subtracted term using page 54. \finish

\note{The joint accounting matters. In a finite test with nine initial pairs and five future pairs, putting all live prefixes together raised the residual from .89831 to .95888 bits. The merge charge covered the difference. Page 60 gives the scope of the test.}
\pagehead{59}{15.6\quad A second source of evidence}{How the last signs predict a return}
A forced final sign costs one bit. Earlier signs also tend to point toward the boundary. We can count the effect without simulating the walk.

\topic{Proposition 19.5. The reverse drift}
Condition on \(R=t=m+1\), \(m\ge1\). Reverse the excursion and negate its signs. Let \(d_i\) be the mean sign at position \(2i+1\) of this reversed walk, for \(0\le i\le m\). These are the negated observations from the even tape in reverse order. Write \(u_{2i}=4^{-i}\binom{2i}i\). Then
\[
 d_i=\frac{m-2i}{m}\frac{u_{2i}u_{2(m-i)}}{u_{2m}} .             \tag{12}
\]
To prove this, remove the two forced endpoints. The interior is uniform on the \(C_m\) Dyck paths. Interchanging adjacent unequal signs preserves validity unless they are an up-down pair starting at zero. Thus consecutive interior means agree at positions \(2i,2i+1\), and the drop between \(2i+1,2i+2\) is \(2C_iC_{m-i-1}/C_m\). Such an exceptional pair separates two arbitrary Dyck paths. The first interior step is positive, so \(d_0=1\) and the displayed drops give \(d_i-d_{i+1}\). Substitution of \(u_{2a+2}/u_{2a}=(2a+1)/(2a+2)\) verifies (12). \finish

\topic{Turning drift into bits}
For \(K=k\), the last \(k\) pairs lie after the cutoff and \(m=n+k-1\). Relative to the fair future tape, the divergence of its conditional law dominates the sum of the individual divergences by entropy subadditivity. The last sign contributes one bit. The others give at least \(d_i^2/(2\ln2)\) each, by twice integrating the lower bound \(1/\ln2\) on the second derivative of \(1-H_2((1+x)/2)\).

For fixed \(i\), the drift increases with \(m\) on \(m>2i\). Indeed each subtracted ratio \(C_{m-a-1}/C_m\) decreases by the increasing ratios of consecutive Catalan numbers. For \(j=2^a,\ 1\le a\le18\), use \(m=n+j-1\) and sum \(d_i^2\) over \(1\le i<j,\ 2i<m\). Call the result \(L_j\), with \(L_1=0\). On \(K\ge j\) this sum is a lower bound. The events are nested, so
\[
 H(K)-F_n\ge I(K;V)\ge 1+
     \frac{1}{2\ln2}\sum_j (L_j-L_{j/2})\,\frac{u_{2(n+j-1)}}{u_{2n}}
        >2.8258 .
\]
The final inequality uses the integer lower sums described in the archive.
\pagehead{60}{15.7\quad Tighter bounds}{How much the hidden height changes}
\topic{Recovering information at the cutoff}
On each terminal vector we keep heights \(1\) through \(192\). The discarded part can be ignored by revealing the membership flag in the height information. Next we pool vectors whose conditional mean height falls in the same interval of width three. This saves computation. It also incurs one last charge. If \(Q\) is the pool and \(G\) the finer label, then
\[
 I(D;Z\mid G)=I(D;Z\mid Q)-I(G;Z\mid Q)
       \ge I(D;Z\mid Q)-I(G;D\mid Q).
\]
Here \(G\) determines \(Q\) and \(Z\) depends on the labels only through \(D\). All three amounts are weighted by retained mass.

Through \(k=16{,}384\) the observation records a time band and one of 24 bins for the centered even count. For longer times it records only a dyadic time band, with one final overflow bin. Integer lower masses from (10b) and reflection leave less than \(2^{-30}\) per height unassigned. After accounting for that deficit and the last pooling charge, the gain in (11) exceeds .003015 bits in original mass units.

\topic{Averaging at each height}
Instead of replacing \({\rm E}\log_2 D\) by \(\log_2{\rm E}D\) on page 55, use the ballot probabilities there. For \(d\ge2\), the conditional gain in natural units is at least
\[
 \frac{2d-2}{2d-1}\frac{d^2}{2(d+1)^2}+\frac{d-2}{2(d+1)} .
\]
This follows by using \(k\ge d\) in the coefficient of \(d^2\), then bounding \(k^2/(2k-1)\ge k/2\) in the remaining term. Use zero at \(d=1\). The finite average gives \(H(K,A_1\mid D)>24.4000\) bits.

\topic{The resulting comparison}
Insert these two lower estimates in (11), and use page 59 for the upper estimate. With \(H(K)<17.34\) and the fine run on page 57, equation (10a) gives
\[
 \boxed{.619536<c_*<.649561,\qquad 1.9772<\lambda_*<2.0732.}
\]
For the schedules on page 49, either block order beats alternation in expected length for a fixed limiting ratio below 1.9772. Above 2.0732 the order decides. This interval straddles 2. Pages 72--74 sharpen both the merge charge and the residual estimate.

The archive checks the drift by enumerating excursions through ten pairs. A separate floating-point diagnostic censors the future after one, three or five pairs. Among 1,536 tests of merging and removal, the uncharged estimate exceeded the exact finite target in 959 cases. Charging the merges left zero violations at tolerance \(10^{-10}\). This tests the accounting on small inputs. It does not certify the entropy inequalities.
\pagehead{61}{16\quad Placement and width}{Why the same number of omissions can cost more}
Return to fixed-width messages, with error at most \(\delta\) over histories and no errors on any request within a successful history. For this objective the first-order cost of dense omissions is determined by their cumulative count. The separation of expected prefix lengths on pages 47--49 concerns a finer scale and a different coding rule.

\topic{Theorem 20. Dense and sparse placement}
Fix \(0<\delta<1\). Uniformly over deterministic sets \(D=D_N\),
\[
             b_D(\delta)=d(\lfloor q_\delta N\rfloor)+o(N).
\]
In particular, if no signs are supplied the rate is \(q_\delta\), about \(0.993844\) at 95\% coverage. If \(m=o(N)\), the sharper extreme widths are
\[
 \begin{aligned}
 \max_{|D|=m} b_D(\delta)&=m+c_\delta\sqrt N+o(\sqrt N),\\
 \min_{|D|=m} b_D(\delta)&=\phantom{m+{}}c_\delta\sqrt N+o(\sqrt N).
 \end{aligned}
\]
The first and last \(m\) indices attain the respective expansions.

\textit{Proof.} Theorem 19 and Markov's inequality give \(I_D=d(L)+o_P(N)\) uniformly. Choose \(x<q_\delta<y\) in \((0,1)\). By the arcsine limit and (6), for any fixed \(\eta>0\) the width eventually lies between \(d(\lfloor xN\rfloor)-\eta N\) and \(d(\lfloor yN\rfloor)+\eta N+1\). Use \(g\to\infty\), \(g=o(N)\). Counts change by at most one per date. Take \(x,y\) to the quantile and then \(\eta\) to zero. This works even where the counting function is flat.

For \(m=o(N)\), \(I_D=I_\emptyset+d(L)+o_P(\sqrt N)\). A reader receiving a sign on every request can ignore it when the index lies in \(D\), and one can always append \(m\) signs. These facts bound every width between \(b_\emptyset\) and \(b_\emptyset+m\). For the first block \(P(L\ge m)\to1\), for the last \(P(L\le N-m)\to1\). Subtract \(m\) in the first case and zero in the second. The remaining information divided by \(\sqrt N\) tends in law to \(2|G|\). Apply (6) at its strict quantile. \finish

\topic{A check on the uniform estimate}
We computed \(\Delta_D\) by summing the projected savings of completed intervals for all 131,054 nonempty masks through 16 dates. The upper bound in (7), the stronger forced-sign lower bound on page 44, and the first inequality in (9) all held numerically. Independently grouping full paths at every mask through 10 dates agreed within \(10^{-10}\) bit, including empty masks. With every sign omitted, the ratio \(\Delta_D/Q_D\) rose from 1.5245 at 16 dates to 2.9041 at 1,048,576 dates. The finite sums illustrate slow convergence to \(h\).

\pagehead{62}{16.1\quad Intermediate placements}{The last date and the number of visits move together}
Suppose \(m=O(\sqrt N)\). A placement spread through the history can be as important as the information in the visits. Adding separate quantiles for the two costs would ignore their dependence.

\topic{Proposition 21. A joint limit and its coding consequence}
Let \(A\) have the arcsine law of page 43 and \(R\) be independent with \(P(R>r)=e^{-r^2/2}\) for \(r\ge0\). Then
\[
            (L/N,M/\sqrt N)\ \Rightarrow\ (A,2\sqrt A\,R).
\]
If \(d(\lfloor Nx\rfloor)/\sqrt N\to f(x)\) at continuity points of a bounded nondecreasing \(f\) on \((0,1)\), \(b_D(\delta)/\sqrt N\) tends to the \(1-\delta\) quantile of
\[
                           2\sqrt A\,R+f(A).
\]
For evenly distributed omissions with \(m/\sqrt N\to c\), \(f(x)=cx\). A block of this size concentrated at fraction \(a\in(0,1)\) instead contributes \(c\,1\{A>a\}\).

\textit{Proof.} Conditional on \(L=k>0\), the prefix has the law conditioned on a visit at \(k\). The remaining survival chance is the same on either side. Let \(w(z)={\rm E}z^W\) and \(U(z)=\sum_{j\ge0}u_jz^j=(1-w(z))^{-1}\). At a visit, \(M\) counts completed waits through \(k\). For integer \(p\ge1\) its conditional falling factorial moment is
\[
 \frac{[z^k]\sum_{j\ge0}(j)_p w(z)^j}{u_k}
 =\frac{p!\,[z^k](U-1)^p U}{u_k}.
\]
For any fixed positive integer \(h\),
\(
 [z^k]U^h\sim 2^{h/2}k^{h/2-1}/\Gamma(h/2).
\)
Induct by convolution from \(u_k\sim\sqrt{2/\pi k}\). The interior sum is a beta integral with parameters \(h/2,1/2\) for the step to \(h+1\). After normalization the two end strips of relative width \(\epsilon\) are \(O(\epsilon^{h/2}+\sqrt\epsilon)\), using bounds by constants times \((j+1)^{h/2-1}\) and \((j+1)^{-1/2}\).

After division by \(k^{p/2}\) the moments tend to \(p!2^{p/2}\sqrt\pi/\Gamma((p+1)/2)=2^{3p/2}\Gamma(1+p/2)\), those of \(2R\), which has a finite moment generating function. Since \(L\to\infty\) in probability, conditioning on \(L\) gives the independent limit for \(M/\sqrt L\) and \(L/N\) (set the ratio to zero at zero). Rescale. Monotonicity gives convergence of the profiles along moving arguments at every continuity point, and \(A\) has no atoms. Apply Theorem 19, page 43 and (6). The mixture has a continuous distribution strictly increasing above the essential infimum of \(f(A)\). \finish

\par\smallskip
{\small\bfseries\color{ink}Moving the same block at 95\% coverage\par}
{\small\color{mut}\setlength{\unitlength}{1pt}
\begin{picture}(440,114)
\put(26,29.80){\makebox(0,0)[r]{4.0}}\put(30,29.80){\color{mist}\rule{248pt}{1pt}}
\put(26,68.80){\makebox(0,0)[r]{4.5}}\put(30,68.80){\color{mist}\rule{248pt}{1pt}}
\put(26,107.80){\makebox(0,0)[r]{5.0}}\put(30,107.80){\color{mist}\rule{248pt}{1pt}}
\put(30,14){\makebox(0,0){0\%}}
\put(92,14){\makebox(0,0){25\%}}
\put(154,14){\makebox(0,0){50\%}}
\put(216,14){\makebox(0,0){75\%}}
\put(278,14){\makebox(0,0){100\%}}
\put(154,2){\makebox(0,0){Location of block in history}}
\put(296,58){\makebox(0,0)[l]{\parbox{146pt}{{\small\bfseries Limiting coefficient}\\[4pt]For a block of length \(\sqrt N\), moving halfway lowers the coefficient by only 0.0205. At the 99\% point the coefficient is still 4.1314. See page 75 for the integral.}}}
{\color{sea}\linethickness{1.45pt}
\qbezier[18](30.00,101.55)(30.05,101.55)(30.10,101.55)
\qbezier[18](30.10,101.55)(30.24,101.55)(30.38,101.55)
\qbezier[18](30.38,101.55)(30.62,101.55)(30.86,101.55)
\qbezier[18](30.86,101.55)(31.19,101.55)(31.53,101.55)
\qbezier[18](31.53,101.55)(31.95,101.55)(32.38,101.55)
\qbezier[18](32.38,101.55)(32.90,101.55)(33.43,101.55)
\qbezier[18](33.43,101.55)(34.04,101.55)(34.66,101.55)
\qbezier[18](34.66,101.55)(35.36,101.55)(36.07,101.55)
\qbezier[18](36.07,101.55)(36.87,101.55)(37.66,101.55)
\qbezier[18](37.66,101.55)(38.55,101.55)(39.44,101.55)
\qbezier[18](39.44,101.55)(40.41,101.55)(41.39,101.55)
\qbezier[18](41.39,101.55)(42.45,101.55)(43.52,101.55)
\qbezier[18](43.52,101.55)(44.66,101.55)(45.81,101.55)
\qbezier[18](45.81,101.55)(47.04,101.55)(48.27,101.55)
\qbezier[18](48.27,101.55)(49.59,101.55)(50.90,101.55)
\qbezier[18](50.90,101.55)(52.29,101.55)(53.68,101.55)
\qbezier[18](53.68,101.55)(55.15,101.55)(56.62,101.55)
\qbezier[18](56.62,101.55)(58.17,101.55)(59.71,101.55)
\qbezier[18](59.71,101.55)(61.33,101.55)(62.94,101.55)
\qbezier[18](62.94,101.55)(64.63,101.55)(66.32,101.55)
\qbezier[18](66.32,101.55)(68.07,101.55)(69.83,101.55)
\qbezier[18](69.83,101.55)(71.65,101.55)(73.47,101.55)
\qbezier[18](73.47,101.55)(75.35,101.55)(77.23,101.55)
\qbezier[18](77.23,101.55)(79.17,101.55)(81.11,101.55)
\qbezier[18](81.11,101.55)(83.11,101.55)(85.11,101.55)
\qbezier[18](85.11,101.55)(87.16,101.55)(89.21,101.55)
\qbezier[18](89.21,101.55)(91.31,101.54)(93.41,101.54)
\qbezier[18](93.41,101.54)(95.56,101.53)(97.71,101.53)
\qbezier[18](97.71,101.53)(99.90,101.52)(102.09,101.51)
\qbezier[18](102.09,101.51)(104.32,101.50)(106.55,101.48)
\qbezier[18](106.55,101.48)(108.81,101.46)(111.08,101.44)
\qbezier[18](111.08,101.44)(113.38,101.42)(115.68,101.39)
\qbezier[18](115.68,101.39)(118.01,101.35)(120.34,101.32)
\qbezier[18](120.34,101.32)(122.70,101.27)(125.05,101.22)
\qbezier[18](125.05,101.22)(127.43,101.16)(129.81,101.10)
\qbezier[18](129.81,101.10)(132.21,101.03)(134.60,100.95)
\qbezier[18](134.60,100.95)(137.01,100.86)(139.43,100.77)
\qbezier[18](139.43,100.77)(141.85,100.65)(144.27,100.54)
\qbezier[18](144.27,100.54)(146.70,100.41)(149.13,100.27)
\qbezier[18](149.13,100.27)(151.57,100.11)(154.00,99.96)
\qbezier[18](154.00,99.96)(156.43,99.77)(158.87,99.59)
\qbezier[18](158.87,99.59)(161.30,99.38)(163.73,99.17)
\qbezier[18](163.73,99.17)(166.15,98.93)(168.57,98.69)
\qbezier[18](168.57,98.69)(170.99,98.41)(173.40,98.14)
\qbezier[18](173.40,98.14)(175.79,97.84)(178.19,97.53)
\qbezier[18](178.19,97.53)(180.57,97.19)(182.95,96.85)
\qbezier[18](182.95,96.85)(185.30,96.48)(187.66,96.10)
\qbezier[18](187.66,96.10)(189.99,95.69)(192.32,95.27)
\qbezier[18](192.32,95.27)(194.62,94.82)(196.92,94.37)
\qbezier[18](196.92,94.37)(199.19,93.87)(201.45,93.38)
\qbezier[18](201.45,93.38)(203.68,92.85)(205.91,92.31)
\qbezier[18](205.91,92.31)(208.10,91.73)(210.29,91.16)
\qbezier[18](210.29,91.16)(212.44,90.54)(214.59,89.92)
\qbezier[18](214.59,89.92)(216.69,89.25)(218.79,88.59)
\qbezier[18](218.79,88.59)(220.84,87.88)(222.89,87.17)
\qbezier[18](222.89,87.17)(224.89,86.41)(226.89,85.65)
\qbezier[18](226.89,85.65)(228.83,84.85)(230.77,84.05)
\qbezier[18](230.77,84.05)(232.65,83.20)(234.53,82.35)
\qbezier[18](234.53,82.35)(236.35,81.45)(238.17,80.56)
\qbezier[18](238.17,80.56)(239.93,79.61)(241.68,78.67)
\qbezier[18](241.68,78.67)(243.37,77.68)(245.06,76.68)
\qbezier[18](245.06,76.68)(246.67,75.65)(248.29,74.61)
\qbezier[18](248.29,74.61)(249.83,73.52)(251.38,72.43)
\qbezier[18](251.38,72.43)(252.85,71.30)(254.32,70.17)
\qbezier[18](254.32,70.17)(255.71,68.99)(257.10,67.81)
\qbezier[18](257.10,67.81)(258.41,66.58)(259.73,65.36)
\qbezier[18](259.73,65.36)(260.96,64.09)(262.19,62.82)
\qbezier[18](262.19,62.82)(263.34,61.51)(264.48,60.20)
\qbezier[18](264.48,60.20)(265.55,58.84)(266.61,57.49)
\qbezier[18](266.61,57.49)(267.59,56.10)(268.56,54.70)
\qbezier[18](268.56,54.70)(269.45,53.27)(270.34,51.84)
\qbezier[18](270.34,51.84)(271.13,50.38)(271.93,48.91)
\qbezier[18](271.93,48.91)(272.64,47.41)(273.34,45.91)
\qbezier[18](273.34,45.91)(273.96,44.38)(274.57,42.85)
\qbezier[18](274.57,42.85)(275.10,41.29)(275.62,39.73)
\qbezier[18](275.62,39.73)(276.05,38.15)(276.47,36.57)
\qbezier[18](276.47,36.57)(276.81,34.97)(277.14,33.36)
\qbezier[18](277.14,33.36)(277.38,31.74)(277.62,30.12)
\qbezier[18](277.62,30.12)(277.76,28.48)(277.90,26.85)
\qbezier[18](277.90,26.85)(277.95,25.20)(278.00,23.55)
}
\end{picture}\par}

\pagehead{63}{16.2\quad Finite guarantee}{One mebibyte and two placements}
Take \(N=2^{32}\) independent fair votes. Exactly \(m=2^{24}\) positions omit their signs, one in 256. The entire supplementary message has \(b=2^{23}\) bits. The log is free. Any description of the visits must fit within these same bits.

\note{\textbf{Proposition 22.} If the first \(m\) positions omit their signs, every code succeeds on less than 4.1\% of histories. If the last \(m\) positions omit their signs, a code succeeds on more than 95.8\%. Both claims concern simultaneous correctness and follow from finite inequalities.}

\topic{Two tail estimates}
Set \(k=2^{18}=4\sqrt N\), \(U=\sqrt{2/(\pi(N-m))}\) and \(B=U(1/2+\sqrt{2m/\pi})\). Wallis' inequality gives \(u_j\le\sqrt{2/(\pi j)}\) for \(j\ge1\) (for odd \(j\), \(u_j=u_{j+1}\)). In the formula on page 43 bound the long factor by \(U\), separate \(u_0\), and sum \(j^{-1/2}\) by integration. Hence
\[
             P(L<m)\le B,\quad P(L>N-m)\le B+U<0.040 .
\]
The last term includes the atom at \(N\). For example \(U<1/80000\), and the other contribution is \(2/(\pi\sqrt{255})\).

Reflection and Hoeffding's inequality give \(P(J>k)\le2e^{-8}\). If \(M>2k\), one of the two levels has more than \(k\) visits at positive dates. After its first such visit there must be \(k\) returns within \(N\) steps. By the strong Markov property a return takes \(1+F\) steps in law. The sum of \(k\) copies has the law of \(k\) plus the first hitting time of \(k\). Reflection and a union bound give \(P(M>2k)\le4e^{-8}\).

\topic{Counting messages}
For at most \(r\) marked dates the number of sets is at most \((eN/r)^r\). Weight the binomial expansion by \((r/N)^j\) and bound \((1+r/N)^N\) by \(e^r\).

\textbf{First block.} On \(J\le k\) there are at most \(2^{16k}\) logs. If \(L\ge m\), every successful log-message pair fixes the first \(m\) votes, hence has mass at most \(2^{-m}\). Success is bounded by \(B+2e^{-8}+2^{16k+b-m}<.041\).

\textbf{Last block.} Rank the visit sets of size at most \(2k\). This needs at most \(15(2k)<b\) bits. When \(L\le N-m\) no omitted sign matters. Use any existing label on exceptions. Success is at least \(1-B-U-4e^{-8}>.958\). \finish

{\color{mut}The rational checks use \(e<4\) and \(e^8>2900\). This is a storage bound for an ideal code. The measured learner on pages 9--18 has a different accounting boundary.}

\pagehead{64}{16.3\quad Computational checks}{Two ways to sample the same histories}
The first program drew 50,000 histories at each horizon by sampling waits directly. A separate program drew 16,384 raw sign strings per horizon with another generator, accumulated every partial sum and counted compatible paths. In the table, the first two columns of estimates show the renewal sampler. The last four use the raw votes. First and last refer to \(m=\sqrt N\) omitted signs.

\topic{Intervals for the optimal width in bits at 95\% coverage}
{\small\setlength{\tabcolsep}{2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{}}\toprule
 &\multicolumn{2}{c}{Waits}&\multicolumn{4}{c}{Votes}\\
 \(N\)& All omit & None omit & All omit & None omit & First & Last\\\midrule
256&200--216&38--51&197--219&37--52&42--57&38--54\\
1,024&894--922&96--115&889--930&94--117&109--132&97--121\\
4,096&3,793--3,848&217--244&3,776--3,875&214--256&250--292&218--263\\
65,536&63,667--64,047&938--1,023&63,586--64,262&913--1,059&1,107--1,251&926--1,071\\\bottomrule
\end{tabular*}\par}
For each panel separately take \(g=10\) in (6), and \(\epsilon=\sqrt{\ln(2r/.01)/(2n)}\) for \(r=8,16\) intervals and \(n\) draws per horizon. Apply the quantile construction on page 27. Each panel has at least 99\% simultaneous confidence under ideal independent sampling, excluding numerical error. Overlap is a consistency check. At \(N=65{,}536\), the index-only leading term is 65,133 bits to the nearest bit, above both estimated intervals.

\topic{How the independent likelihood was evaluated}
Put \(T(s)=\binom{s}{\lfloor s/2\rfloor}\). A log has \(T(s)\prod C_j\) paths, with \(s\) dates since the last flip and a factor per flip interval of length \(2j+1\). Within the log a fully omitted key has \(T(\max(N-L-1,0))\) paths. With all signs supplied multiply this by \(C_j\) for every outward return of length \(2j+2\). Take the base-two log of the log count divided by the key count.

For a block at either end, count only excursions on the unfixed side. If the cutoff splits an excursion, the free part of length \(r\) at distance \(h>0\) from the boundary contributes \(h\binom{r}{(r-h)/2}/r\) by the ballot theorem, reversing time for a free prefix. Direct class counts on every path at \(N=4,9,16\) agreed with all four likelihoods within \(10^{-7}\) bit.

\topic{A check on the joint law}
Exact integer renewal counts agreed with enumeration of \((L,M)\) through \(N=16\). A further 20,000 raw paths at each horizon gave maximum absolute differences from the limiting joint CDF on a fixed 30-point grid of .0382, .0210, .0100 and .0047 respectively. These are exploratory discrepancies without a claimed rate.

\pagehead{65}{16.4\quad Falsification}{When moving an omission earlier helps}
For every \(1\le N\le10\), we recalculated each deletion response by summing the remaining votes. For each pair with the same log we checked for a conflict on requests legal for both, for every omission pattern. All 53,114,132 pair-and-pattern comparisons agreed with Theorem 16. We ranked the classes for all 2,046 patterns across those horizons. The extreme zero-error formulae also passed a separate enumeration through 16 dates.

\topic{A finite reversal at the operational threshold}
The table gives the largest number of histories covered by the indicated code. At nine votes a 95\% guarantee requires at least 487 successes. The first sign is already public through \(Y_1\). The third sign can distinguish two otherwise identical visit records.

\begin{center}\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}rlrrr@{}}\toprule
\(N\)& Omitted indices & 3 bits & 4 bits & Least bits at 95\%\\\midrule
9 & 1 or 9, separately &493&512&3\\
9 & 3 &485&509&\val{4}\\
10 & 1, 2, 3 &948&997&4\\
10 & 3, 5, 7 &909&972&\val{5}\\
10 & 8, 9, 10 &954&999&4\\\bottomrule
\end{tabular*}
\end{center}
At six dates \(+++---\) and \(++-+--\) have the same positive log and visit only at six. Omitting sign 1 preserves compatibility. Omitting sign 3 breaks it at \(t=6\). Adding omissions can only increase the required width weakly. Relocating them has no such finite ordering.

\topic{Three ways the conclusion can fail}
\textbf{Allow abstentions.} With signs supplied, \((+1,-1),(0,0),(+1,0)\) share the log \((1,1)\). The middle history is compatible with each neighbor, yet the outer two disagree on deletion of their common first vote at date two. Compatibility is no longer transitive. This invalidates the key reduction, without implying a complexity lower bound.

\textbf{Score a single random date.} At \(t\) uniform on \([N]\), independent of the votes, simply returning \(Y_t\) has error at most \(\sum_{t=1}^Nu_t/N=O(N^{-1/2})\), regardless of which eligible index is chosen. Zero additional bits eventually suffice at fixed error.

\textbf{Introduce fixed drift.} With independent signs of fixed nonzero mean, the walk visits the boundary only finitely often almost surely. Choose a fixed cutoff covering the last visit with probability at least \(1-\delta\). A stored prefix through that cutoff and the factual log suffice at every horizon. Both widths are then bounded.

{\color{mut}Even the deficit in Theorem 19 can be negative on a particular path. At \(N=8,V=\{8\},D=\{3\}\), two of five paths have \(X_3=-1\). On these paths \(1-\log_2(5/2)<0\).}

\pagehead{66}{17\quad Higher-order timing}{Three dates at a time are insufficient}
What information about the schedule predicts the cost of a message? In this section a public draw chooses the schedule before encoding, independently of the votes. We average the optimum at each draw. Prices refer to the zero-error prefix convention on page 47.

\topic{Proposition 22. A fourth-order distinction}
For fourteen fair votes take four bits \(r,s,t,u\) uniformly subject to a specified parity. A one means that the caller omits the sign. Read a bar as complementation. Use
\[
 (r,r,r,\bar r,s,t,\bar t,u,\bar r,\bar u,\bar t,t,\bar s,\bar r).
\]
Every realization has seven omissions. For each symbol the run lengths in sorted order are \(1,1,2,3\). The two laws agree on every triple of dates. Yet the odd choice costs \(7/131072\) bit less in optimal expected length. The conditional entropy also decreases.

\textit{Proof.} Each triple touches at most three seed coordinates. Flipping an untouched coordinate pairs the two populations without changing that triple. Dates \(1,5,6,8\) together reveal the parity. The run statement follows by inspecting sixteen seeds.

For each row below, enumerate the \(2^{14}\) paths. Within each factual log count the multiplicities of the keys on page 41. Repeatedly join the two smallest weights, accumulating their sum until a single weight remains. This gives the minimum total length by the binary Huffman rule. Two least weights can occupy deepest sibling leaves by interchange, and contracting them leaves the same problem. Sum over logs, using length zero for a singleton.

\begin{center}\small
\begin{tabular*}{.98\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}\toprule
Parity & \multicolumn{4}{c}{Totals for the four choices of \(s,t\), in order \(11,10,01,00\)}&Sum\\\midrule
Odd, \(r=1\)&55299&56198&54500&53925&219922\\
Even, \(r=1\)&55792&55915&53937&54284&219928\\
Odd, \(r=0\)&57155&57183&55702&56010&226050\\
Even, \(r=0\)&56634&57487&56306&55624&226051\\\bottomrule
\end{tabular*}
\end{center}
The difference is \(445972-445979=-7\) over \(8\cdot 2^{14}\) equiprobable cases. Replacing the tree cost by log-size minus log-multiplicity, the entropy difference has numerator \(-12+60\log_2 3-40\log_2 5<0\). Direct deletion gives the same totals. Only six of 987 logs contribute to the length difference. Their signed numerators are \(-3,-2,-2,-2,1,1\). \finish

\note{The omission sets form a minimum-volume \(3\)-\((14,7)\) trade \refn{34}\refn{35}. The difference concerns the code cost when each symbol has the same sorted run lengths. Neither growth nor minimality at fourteen follows.}

\pagehead{67}{17.1\quad Boundary timing}{What a cut through an excursion costs}
For six votes, mix each of \(110010\) and \(100110\) with its own complement by a fair coin. Counts and run lengths agree. The first schedule puts dates 3 and 4 together. The second separates them. Only the two six-step completions on page 45 can contribute sign uncertainty. The second law costs \(1/64\) bit more in both entropy and expected length. Through five votes all completed words are forced. At eight votes the analogous change from \(11001100\) to \(01100110\) costs \(3/128\) bit. This last shift also changes the end runs. In the six-vote test the integer tree costs summed over all 64 histories are 46 if neither of the middle two signs is omitted and 47 otherwise.

\topic{Proposition 23. The order of the correction}
Keep the independent fair signs of page 49 and \(2b\mid N\). Uniformly when \(b/\sqrt N\) stays in a fixed compact subinterval of \((0,\infty)\), for \(D=P,C\),
\[
 \ell_A-\ell_D=\gamma\sqrt N\ \mp b/4-\Theta(N^{1/4}\log N),
\]
with minus for \(P\), plus for \(C\). The last term is strictly negative for large \(N\). In particular if \(b-\lambda_*\sqrt N=o(N^{1/4}\log N)\), then alternation beats \(P\). A limiting ratio alone at equality does not fix the sign. For example put \(N=2kb\) and round \(b=2k\lambda_*^2\) to the nearest integer. The offset is bounded. Subtracting \(\lfloor k^{3/4}\rfloor\) from this choice of \(b\) before setting \(N\) preserves the ratio limit but makes the positive term dominate.

\textit{Proof.} Write \(J_D(t,w)\) for the mutual information of the two complementary projections of a fresh word of length \(w\) starting just after \(t\). A word has joint entropy \(w-h_w\). Its two projected savings sum to \(h_w-J_D(t,w)\). Given the visits, the completed words are independent. Averaging a schedule with its complement therefore gives
\[
 \bar\ell_A-\bar\ell_P
 =\tfrac12\sum_{t+w\le N}u_t p_w[J_A(t,w)-J_P(t,w)]+O(1).
\]
Here \(t\ge0,w\ge1\), and \(0\le J_D\le h_w\) by the lengths of both projections. The alternating contribution is \(\gamma\sqrt N+O(\log(N+1))\). Indeed \(\sum_{t<N}u_t=2\sqrt{2N/\pi}+O(1)\), and \(p_w h_w=O(w^{-3/2}\log(2w))\) by the Catalan estimate. Extending each inner sum costs at most a constant times
\(\sum_{t<N}(t+1)^{-1/2}\log(2N)(N-t)^{-1/2}=O(\log(2N))\).

The block contribution vanishes unless the word crosses a cut. For \(w\le b\), at most \(w\) starting dates per block qualify. In the first block these are its last \(w\) dates, of total weight \(O(w/\sqrt b)\) by decreasing weights. Summing over the other blocks gives \(O(w\sqrt N/b)\) overall.

\pagehead{68}{17.2\quad The critical window}{Why the correction has a definite sign}
For \(w>b\) use all starts. Summing the two ranges bounds the block term by
\[
 O\left(\sqrt N\sum_{w\ge1} p_w h_w\min(1,w/b)\right)
   =O\left(\sqrt{N/b}\log b\right).
\]
For a lower bound take only even \(w\in[b/2,3b/4]\) and cuts between \(N/4\) and \(3N/4\). Each cut admits order \(b\) starts for which it splits the word in its middle third. These starts have weight of order \(1/\sqrt N\). Each such word crosses exactly one cut. Each side determines the cut height, given which the sides are independent. This is the Dyck path identity in \refn{36}, Eq. (3.12), after stripping the endpoints.

To bound this entropy, the number of strictly positive walks to height \(z>0\) in \(a\) steps is \((z/a)\binom a{(a+z)/2}\) on the correct parity, by reflection. Multiply by the analogous count for \(w-a\) and divide by \(C_{w/2-1}\). For both lengths in the middle third the resulting mass is at most
\(C z^2 w^{-3/2}\exp(-c z^2/w)\le C'/\sqrt w\),
by the binomial estimate on page 55 and Stirling's formula. The entropy is at least \(\tfrac12\log_2 w-O(1)\). Since the selected lengths have total probability of order \(b^{-1/2}\), we obtain the matching lower order.

\topic{Restoring the individual phases}
At each fixed \(w\) the difference of the two block savings as a function of the start has opposite values \(b\) dates apart and magnitude at most \(h_w\). Group in consecutive blocks of \(b\) starts. In each residue class the alternating sum of decreasing weights, cut off at \(N-w\), is bounded by its first weight. Thus \(|\Delta_P-\Delta_C|\le h\sum_{t<b}u_t=O(\sqrt b)\). For \(A\) the same argument uses \(b=1\).

Finally \({\rm E}z_b(L)=b/2+O(b\sqrt{b/N})\). Indeed the first and last periods have mass \(O(\sqrt{b/N})\) by page 43. On the interior the mass sequence has total variation \(O(1/\sqrt{bN})\). On the left half expand the difference of the two factors in the product on page 43. One varies by \(O(1/\sqrt b)\) while the other is \(O(1/\sqrt N)\), and conversely for the second term. Reflect on the right. Centering \(z_b\) on each period costs at most \(2b^2\) times that variation. These phase errors are \(O(N^{1/4})\) in the stated range. Page 49 now gives the result. \finish

\pagehead{69}{18\quad Correlated votes}{A change from square-root to linear cost}
Keep the caller and the public log exactly as on page 41. Change only the vote law. Take a fair first sign and independent repeat decisions with probability \((1+\rho)/2\), where \(|\rho|<1\). Write \(h_j=H_2((1+\rho^j)/2)\), \(g=h_2-h_1\) (the subscript on \(h_j\) denotes a spacing). Continue to assume \(2b\mid N,\ b\to\infty,\ b=o(N)\).

\topic{Theorem 24. Dependence and spacing}
For fixed \(\rho\ne0\) and either \(D=P,C\),
\[
              (\ell_A-\ell_D)/N\ \longrightarrow\ g/4>0.
\]
For the averages with complementary phases, let \(\rho=\rho_N\to0\). Then
\[
 \bar\ell_A-\bar\ell_P
 =\gamma\sqrt N+\tfrac14 N g+o(\sqrt N+N\rho^2).
\]
In particular at \(\rho=\alpha N^{-1/4}\) the coefficient of \(\sqrt N\) is \(\gamma+\alpha^2/(8\ln2)\). Both persistence and a tendency to alternate raise it. The result concerns an excess in expected prefix length. Both lengths are linear under independence. The cases \(\rho=\pm1\) are excluded. There the first decision reveals the entire history.

\topic{Returns under the new law}
The martingale differences \(X_i-\rho X_{i-1}\), \(i\ge2\), have variance \(1-\rho^2\) conditionally and are bounded by two. Their sums equal \((1-\rho)S_t+O(1)\). After scaling by \(\sqrt{N(1-\rho^2)}\) the jumps vanish and the predictable quadratic variation tends to time. The martingale functional limit theorem (W. Whitt, \href{https://arxiv.org/abs/0712.1929}{Proofs of the martingale FCLT}, Theorem 2.1(ii)) therefore gives standard Brownian motion for \(S_{\lfloor Nx\rfloor}/(\sigma\sqrt N)\), \(\sigma^2=(1+\rho)/(1-\rho)\). These estimates are uniform on closed subintervals of \((-1,1)\).

The last visit divided by \(N\) converges to the last Brownian zero before one. After that zero the limiting path stays away from zero on each shorter closed interval bounded away from the zero. Arbitrarily close on the left it takes both signs, forcing a discrete crossing. Indeed a one-sided neighborhood would give an extremum of value zero on some rational interval strictly inside \((0,1)\), a null event by the continuous Gaussian value at its left endpoint and independent increments. By the arcsine law, \({\rm E}L/N\to1/2\). For the mean alone one can also condition on the Brownian value at time \(x\). By reflection the probability of no subsequent zero is \({\rm P}(\sqrt{1-x}|G'|<\sqrt x|G|)\) for independent standard normals. By exchangeability this distribution is symmetric around \(1/2\).

\pagehead{70}{18.1\quad Counting dependence}{Keeping the last visit in the calculation}
Put \(B_t=2Y_t-1\). A flip adds one to \(B_{t-1}X_t\) in the increment of \(|S_t+1/2|\), and two in \(B_tX_t\). Summing expectations and using \({\rm E}B_{t-1}X_t=\rho\,{\rm E}B_{t-1}X_{t-1}\) after the first date gives
\[
 {\rm E}|S_N+1/2|=\tfrac{1+\rho}{1-\rho}{\rm E}J+O(1).
\]
At each potential start (time zero or a visit before \(N\)) the flip probability is between \((1-|\rho|)/2\) and \((1+|\rho|)/2\). Thus the expected number of starts is \(O(\sqrt N)\), and for \(\rho\to0\) it is asymptotic to \(2\sqrt{2N/\pi}\) by page 69 and bounded second moments after scaling.

\topic{Cross entropy of the selected signs}
Conditional on \(V\), completed words are independent. Each word's first and last signs are fixed by its length and the side of departure, so all transition factors between words and into the unfinished part are fixed or integrate to a constant. Compare each word's selected signs to the projection of a fresh stationary chain. Let \(R_D\) denote the expected sum of the resulting relative entropies (actual relative to reference). Theorem 16 and the prefix bound give
\[
 \ell_D=H(V\mid Y)+{\rm E}\,q_D(L)-R_D+O(1+|\rho|\sqrt N).
\]
Here \(q_D(l)\) is zero for an empty selection, otherwise one plus the sum of \(h_j\) for successive selected positions through \(l\) with gaps \(j\). Indeed products of the independent repeat signs over disjoint gaps are independent. Their centered log losses have magnitude \(O(|\rho|)\), so the expected maximum absolute partial sum is \(O(|\rho|\sqrt N)\) by the \(L^2\) maximal inequality. This works even though \(L\) looks into the future. Restarting at each completed word changes at most one transition per word into a fair first sign, another \(O(|\rho|\sqrt N)\).

By projection \(R_D\) is bounded by the expected sum of minus log probabilities of the word events under the fresh chain. The length law given a start differs by at most a constant factor from that reference, since only the first sign's probability changes. Its entropy tails vanish uniformly. Indeed survival to \(m\) requires a strictly positive outward path. Conditional on a circular sign word, cyclic starts have comparable weights (only one transition is removed). For positive sum \(z\) exactly \(z\) starts work by the rotation argument on page 54, counting repeated shifts separately. Nonpositive totals admit none. Thus survival is \(O({\rm E}|S_m|/m)=O(m^{-1/2})\). Grouping lengths in dyadic ranges above \(k\) bounds the entropy tail by \(O(\log(2k)/\sqrt k)\). Hence \(R_D=O(\sqrt N)\).

\pagehead{71}{18.2\quad The local limit}{When weak dependence matters}
For fixed \(\rho\), alternation has \(q_A(l)=lh_2/2+O(1)\). For either block phase \(q_D(l)=lh_1/2+O(b+N/b+1)\) by counting the gaps that cross a block. This proves the first limit on page 69. Strict positivity follows from \(\rho^2<|\rho|\) and the symmetry and strict decrease of binary entropy away from its center.

\topic{Averaging the phases}
Under the public coin each selected count has mean \(l/2\). For either schedule the first selected sign adds an error of at most \(1-h_1=O(\rho^2)\) relative to the regular spacing. At most \(1+N/b\) spacings cross a supplied block, each with the same error bound. Therefore
\[
 {\rm E}(\bar q_A(L)-\bar q_P(L))
 =\tfrac12 g\,{\rm E}L+O(\rho^2(1+N/b)).
\]
It remains to identify \(\bar R_P-\bar R_A\) as \(\rho\to0\). Truncate completed lengths at fixed \(k\). Starts within \(k\) dates of a block end are negligible on the square-root scale. To see this, condition on all even votes through \(t\). The odd votes are independent with probabilities bounded away from zero and one. For their number of positive signs the modulus of the characteristic function is bounded by \(\exp(-c t\sin^2(\theta/2))\) by multiplying the Bernoulli factors. Fourier inversion gives \(\Pr(t\in V)=O(t^{-1/2})\), so the exceptional weight is \(O(k\sqrt N/b+k)\), including the right edge.

For every other start, the two block projections are all and none. The two alternating projections split the word by parity. At a fixed length the projected divergences converge to their fair values by continuity on the finite support. The probabilities of each next length also converge uniformly over the two possible incoming signs and both sides. At independence the difference of the phase-averaged divergences is half the mutual information between parities. Thus each start contributes in the limit \(\frac12\sum_{w\le k}p_w I(O_w;E_w)\). Use page 70 for the number of starts and the uniform tail, then take \(k\to\infty\). This gives \(\bar R_P-\bar R_A=\gamma\sqrt N+o(\sqrt N)\). Finally \(g=\rho^2/(2\ln2)+O(\rho^4)\). \finish

\note{Finite exception. At \(N=16,b=4\), exact multiplicities and binary trees give \(\bar\ell_A-\bar\ell_P=0.121376\) bit under independence, but \(-0.004745\) at \(\rho=.8\) and \(+0.009453\) at \(\rho=-.8\), rounded. The fixed-parameter limit has the same positive sign for the latter two.}

As a check on the conditional factorization, a separate calculation propagated the position, incoming sign and previous boundary date. It averaged the entropy of projected first-return words over all completed intervals. We compared this with summing the masses of complete keys at \(N=8,12,16\), every admissible \(b\), and repeat probabilities \(.1,.3,.5,.7,.9\). The 55 entropy differences agreed within \(3\cdot10^{-16}\) bit in floating point. This verifies small examples only. It does not estimate the convergence rate in Theorem 24.

\pagehead{72}{19\quad The crossover certificate}{Information left after the totals are known}
We return to the independent fair model. To decide which schedule wins at two, we sharpen (11) without assuming a law for the uncomputed long excursions. Keep \(n=4096\). Given \(D=d\), write the fresh tapes as \(A,B\). Given also \(K\), either tape determines both counts of positive signs. Page 54 retained only this common information. The exact identity is
\[
 2H(K\mid D,V)=H(K,A_1\mid D)+I(A;B\mid D,K,A_1),
\]
where \(V\) here is the observed fresh tape of page 58. Indeed \(K\) is a deterministic function of two independent, exchangeable tapes given \(D\). Expand their information conditional on \(K,D\) first by the chain rule and then by the common count. The unused tails stay independent.

\topic{Proposition 25. A lower sum without overlapping charges}
Reverse the first \(K\) pairs and negate the signs. The half-height starts at zero, stays strictly positive at positive times and ends at \(D\). For \(j=4,8,\ldots,512\) on \(K\ge j\), let \(a,b\) be the two counts of rises through \(j\), and \(x,y\) those through \(r=j/2\). Compute the mutual information between \(x,y\) at these fixed \(j,a,b\). Weight by the probability of \(K\ge j\) and these counts, conditional on survival at the original cutoff. The sum over all counts and all eight scales is at most \(I(A;B\mid D,K,A_1)\) and exceeds \(0.42748\) bit.

\textit{Why the terms add.} With \(K,D,A_1\) given, first retain the largest listed prefix fitting \(K\), if any. For two strings and local functions of each, their information is at least the information of those functions plus the residual information of the strings conditional on both functions. For functions \(f(A),g(B)\), the omitted cross terms are \(I(f(A);B\mid g(B))\) and \(I(A;g(B)\mid f(A))\), both nonnegative. Apply this first to the prefix totals, dropping their own information. Conditional on the totals the prefix is uniform among strictly positive words with those counts. Every such prefix ends at the same height and admits exactly the same completions.

Now split that prefix in half. Keep the information of the shorter counts, condition on them, and retain just the shorter strings by data processing. Their conditional law is uniform by the same completion argument. Iterating gives each advertised term once. Averaging removes the outer conditioning because the inner law no longer depends on any larger totals. \finish

The bound can be raised at the bottom of this recursion. Stop splitting at 16 and retain the information between the two full strings given their totals. This replaces the terms at \(4,8,16\). For \(K<16\) simply take zero. At each fixed pair of totals let \(m_z\) be the number of positive words with first tape \(z\), and \(m'_z\) the analogous count for the other tape. With \(m\) joint words the new numerator is
\[
 m\log_2 m-\sum_z m_z\log_2 m_z-\sum_z m'_z\log_2 m'_z.
\]
Summing with the weights on page 73 gives more than .362873 bit at 16 alone. Together with the five larger splits this gives more than \textbf{.603309 bit}.

\pagehead{73}{19.1\quad Evaluating the lower sum}{A finite computation with an infinite horizon}
Put \(d=a+b-j>0,\ e=x+y-r>0,\ l=j-r,\ u=a-x,\ v=b-y\). With impossible binomials set to zero, the number of positive prefixes in one cell is
\[
 \frac er\binom rx\binom ry
 \left[\binom lu\binom lv-\binom l{u+e}\binom l{v+e}\right].
\]
The first factor follows by rotation. Reflect the remaining walk up to its first zero, exchanging and negating the signs in each reflected pair. It starts at \(-e\) instead of \(e\), and both rise counts increase by \(e\). Every walk from \(-e\) to \(d\) hits zero, giving the subtracted term.

\topic{Summing over the unknown start time}
Multiply a cell count by \(4^{-j}G(d)\), with
\[
                G(d)=4\,{\rm E}[\min(D,d)\mid R>n].
\]
Indeed the original forward walk can begin the specified final segment at any visit to \(d\) before absorption. Each visit has the same continuation probability. The resulting events are disjoint since they fix the time of absorption. From \(D=z\), the expected number of visits to \(d\) is \(4\min(z,d)\). To see this, kill also at \(m>\max(z,d)\). The answer \(4\min(z,d)-4zd/m\) vanishes at the boundaries and has unit source at \(d\) under the lazy transition with probabilities \(1/4,1/2,1/4\). Uniqueness follows by the maximum principle. Take \(m\to\infty\) by monotone convergence.

\topic{A reproducible lower bound}
For each \(j\) keep only a central range of \(a,b\). At fixed totals restrict \(x,y\) to separate central ranges and bin them. This is valid by first conditioning on the two local membership flags as on page 72, retaining only their joint success, then projecting to bins. Each retained table is weighted by its actual mass. Omitting the other terms costs no error allowance on the lower side.

The successive contributions in millionths of a bit, rounded down, are
\[
 66420,\ 64464,\ 56159,\ 52085,\ 50303,\ 49417,\ 45230,\ 43398 .
\]
The lower sum before rounding these entries exceeds .4274803. For the stronger version, enumerate the first tape through 16 pairs. Both initial steps must be positive. For each subsequent fixed sign, branch over the other sign and keep counts at each strictly positive half-height. The endpoint and the first count fix the other count. Multiplying the resulting numerator on page 72 by \(4^{-16}G(d)\) gives the contribution at each pair of totals.

 The program uses integer counts and downward log bounds with explicit slack. Enumeration of every pair string through seven pairs checks the reflection counts for every interior split. The argument does not extrapolate a constant gain to later scales.

\pagehead{74}{19.2\quad The numerical test}{The crossover lies above two}
The charge for a merger measures how much the height distributions differ. Two distributions can have similar means and standard deviations yet put different amounts of mass close to absorption. They will then predict different chances of a return on the next step.

\topic{A partition that uses more of the distribution}
At each stage we keep up to 32,768 groups. Each branch supplies a scaled mean and standard deviation and the square roots of ten probabilities in successive height bands. Split on the feature of greatest weighted variance at its median. Give each child a share of the group budget in proportion to the sum of the square roots of its branch masses. The resulting groups are chosen for computational convenience. No smoothness or contraction hypothesis enters the bound. Each actual merger pays its entropy charge, using the integer recurrence on page 56.

At the cutoff we use the same 1,255 possible channel outputs as on page 60. Pool the retained vectors in bins of width one in mean height. The calculation deducts the pooling charge and the missing mass allowance. The new lower sum on page 73 enters only the analytic part at fixed height, with multiplier \(s/2\).

\topic{Corollary 26. A deterministic decision at two}
The integer calculation in the archive gives
\[
 \boxed{.627793<c_*<.645047,\qquad 2.003614<\lambda_*<2.058706.}
\]
For \(2b\mid N\) and \(b/\sqrt N\to2\), both block orders eventually cost less than alternation. Even the less favorable difference, \((\ell_A-\ell_P)/\sqrt N\), has limit greater than .000903. This does not specify a first winning horizon.

\textit{Verification.} The stop sum was \(1.941228074\) and the charge was \(.002540227\), rounded. After rounding allowances the charged lower term exceeds \(1.938680\). The net terminal contribution exceeds .003042. Combining (10a), (11) and Proposition 25, we can already decide the sign using weaker inputs.
\[
\begin{split}
 c_* &>\tfrac12(1-3.695413)+1.937900+.003000\\
     &\quad+\tfrac{.008815}{2}(24.400000+.603300-17.340000)\\
     &=.62696949475 .
\end{split}
\]
Multiplication by \(3.19152<4\sqrt{2/\pi}\) gives more than \(2.000985\). The displayed enclosure uses the unweakened lower inputs and the upper estimate on page 59 with the new stop sum. The archive includes checkpoint totals, final vectors and the interval calculation. \finish

\note{With the earlier grouping the new tail argument gives only \(c_*>.622204\). With the new grouping but without the added counts, the lower calculation gives .625134. Both improvements matter here. Lean checks the weakened implication only. A second calculation checks the same interval with a shared grouping rule. See the audit in the archive.}

\pagehead{75}{20\quad Discussion}{What the reader can reconstruct after an edit}
The conditional information theorem counts the answer profiles compatible with each revised observation. In the voting problem the query itself carries evidence. Theorem 16 first has to establish that histories can still be put into disjoint classes. Only then can the same counting principle be used. One answer reveals at most a bit. A whole prefix is forced in the lower-bound argument because the same message must work for every possible index.

\topic{What the placement theorem adds}
Theorem 19 controls arbitrary placements. The fraction of weight at the starts of runs gives the exact criterion for attaining the largest mean saving per unit of weight. A simple explanation appears on page 45. If one of two related signs is supplied only when its own deletion is queried, the reader cannot use it to answer the other deletion. Keeping the two signs together preserves that opportunity for compression. The matched calculation on page 48 keeps each date's omission probability fixed and changes only which omissions occur together. Page 49 explains when the extra signs needed early in the record can overwhelm that saving.

With \(m/\sqrt N\to1\), Proposition 21 gives the following 95\% limiting widths, in units of \(\sqrt N\). Writing \(x=\sin^2\theta\), we solved for \(z\) by averaging \(\exp[-(z-f(x))_+^2/(8x)]\) over \(\theta\) uniform on \((0,\pi/2)\) and setting the average to .05.

\begin{center}\small
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}\toprule
Omissions & First block & Center block & Evenly spread & Last block\\\midrule
Limiting coefficient &4.91993&4.89945&4.77563&3.91993\\\bottomrule
\end{tabular*}
\end{center}
Midpoint integration at 4,096, 32,768 and 262,144 panels agreed at the precision shown. These values approximate limits. They do not predict the integer width at a specific horizon.

The example on page 66 holds every three-date distribution fixed. It isolates a higher-order dependence, with a small finite effect. The linear change on page 69 has a different origin. Correlation between votes makes gaps between selected dates affect nearly every transition. Thus changing the source can matter more than refining the public schedule.

\topic{What changes in the spring learner}
The visible endpoint, the supplementary history and a caller's evidence are separate resources. The one-mebibyte file pays for both current state and history. The majority experiment gives the entire factual decision log away and charges only for the message. Transferring its rates to the spring system would require a proof about that solver's response classes.

The calibrated rule accepted 907 of 6,720 decisions. Its single error destroyed a distinction. The compact journal remains the reference for exact replay. The strongest engineering conclusion is that a storage claim requires a precise account of what the reader can still see. None of these tests establishes a general improvement in search.

\pagehead{76}{20.1\quad Limitations and prior work}{Where the claims stop}
\topic{The closest results}
Conditional support \refn{3} and ranked codes \refn{14}\refn{23} supply the counting tools. Theorem 1 gives the exact losses in a union bound for \(B=f(A)\). Theorem 16 gives a complete multipartite conflict graph at each log \refn{2}\refn{33}. Its parts are precisely the keys. The caller can supply a sign only on its own query. Erasure recovery \refn{37} allows different evidence and a different target.

Ticketed learning--unlearning \refn{6} allocates storage to the learner and to individual examples. Cherapanamjeri et al.\ \refn{7} explicitly use deletion answers to recover a hidden string in a space lower bound (full version, Section 1.2). Here a returned sign is raw data already known to the caller. We fix one binary process and require every earlier dated deletion decision under a single message. We make no privacy claim.

Arcsine and bridge laws \refn{24}\refn{25}, return information \refn{12}\refn{13}\refn{26}\refn{28}, predictive renewal memory \refn{29}\refn{30} and local sampling \refn{31} have precedents. For a single cut Alcaraz and Rittenberg \refn{36} already give logarithmic information growth. Proposition 23 sums over random excursions and schedule boundaries. In Proposition 22 the parity construction is classical \refn{34}\refn{35}. Any cost expressible as a sum of functions of at most three dates would average equally. We compute the discrepancy for this particular cost. Priority for the combined results remains open.

The earlier certificate has precedents in sensitivity analysis \refn{17}, trajectory enclosures \refn{18}, distance screening \refn{19}, conformal bands \refn{20} and completion problems \refn{21}\refn{27}. Its specific application concerns a search that selects under one energy and scores under another. The tests measure how often that structure permits an exact early decision.

\topic{Formal scope and review}
Lean 4.34.1 checked 58 results in \texttt{Deletion.lean}, including auxiliary lemmas. They cover shared legal queries, an arbitrary successful subset and decoder alphabet, the exact last-visit key, recovery of the decision log, forced signs, the finite early counting bound, a late decoder, and the six-vote and abstention examples. The formal count uses zero-based indices \(i<t\). Additional lemmas cover the six-step alternatives, finite sums with supplied premises, block counts, pair exchange, drift recurrences, the telescoping of supplied charge inequalities and arithmetic with external inputs.

Lean's kernel replayed the module. A false response equality failed as intended. We exported the 58 declarations and their dependencies. Both con-ron in verified mode and Nanoda accepted the export. The only recorded axioms were propositional extensionality, classical choice and quotient soundness. The Catalan maxima, entropy and probability arguments, limiting laws, numerical results and native programs remain outside this formalization. The 23 margin results cover finite inequalities, ranks, prefixes and traces with supplied premises.

Twelve further results in \texttt{Timing.lean} cover the parity coupling, run counts, supplied totals and a sufficient arithmetic test for the sign on page 74. For this module the formal check is confined to Lean replay. In particular the test takes the numerical bounds as inputs. The separate interval computation supplies them.

\pagehead{77}{21\quad Conclusion}{Which distinctions must survive?}
A withdrawal can reduce the set of questions and still increase the storage needed to answer them. It can erase the observation that told the reader which answers were possible. Theorem 1 counts that loss together with the mergers among answers. Theorem 2 supplies the operational test. If two histories agree on the updater's record but require different revised observations or answers, extra space allocated after the edit cannot recover the difference.

The spring experiment exposes the practical cost of making that test exact. A journal fits the stated budget, but preserving inputs in the physical state did not reliably improve search. The deterministic screen certified no savings on the main panel. The statistical screen identified potential savings on recorded traces, at the price of a single error that merged two answers. A low error rate per decision therefore gives insufficient grounds for a guarantee about an entire record.

In running majority, the reader's evidence can instead be specified exactly. One truthful sign travels with each request. The last pivotal date determines how far back the writer must retain missing signs. Which dates occur together affects the expected cost even when all three-date distributions agree. The size of that finite effect is small. The change in growth rate comes from the information available on each query.

\topic{Publication and attribution}
{\small\textbf{Suggested citation.} Justin Candler (2026). \emph{What Must Memory Preserve? Conditional Information, Revision and the Timing of Deletion}. Nous Enterprises LLC, preprint v1.0. \href{https://doi.org/10.5281/zenodo.25801763}{10.5281/zenodo.25801763}.

\textbf{Research disclosure.} The text is primarily AI-generated. The author checked and understood some, but not all, of the work. AI systems assisted with analysis, software, proofs and writing. Claude, Gemini and Google Co-Scientist challenged earlier designs. The preprint has not undergone journal peer review. The archive separates kernel checks, numerical certificates and empirical tests.
 
\textbf{Availability.} The version DOI above links to the complete companion archive. The paper, documentation and original data are available under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. Original software and Lean sources carry the MIT license.

\textbf{Scholarly Attribution and AI-Assisted Utilization.} This work is available for independent verification, criticism, replication and extension. When using its results, please credit the author and preserve the title, version, source identifier, assumptions, limitations and corrections. Distinguish the original results from later modifications, including in AI-assisted summaries and bibliographies. Attribution implies no endorsement and adds no license conditions.\par}
\pagehead{78}{References}{References 1--16}
{\small\setlength{\parskip}{6pt}
\textbf{[1]} J. Candler (2026). \href{https://doi.org/10.5281/zenodo.25517445}{The Morphogenesis of Memory: What Search Can Reuse and Revision Must Preserve}. Preprint, Hexagon 2612.05890v1. Zenodo 25517445.

\textbf{[2]} H. S. Witsenhausen (1976). \href{https://doi.org/10.1109/TIT.1976.1055607}{The zero-error side information problem and chromatic numbers}. \emph{IEEE Transactions on Information Theory} 22(5), 592--593.

\textbf{[3]} G. N. Nair. \href{https://arxiv.org/abs/1112.3471}{A nonstochastic information theory for communication and state estimation}. arXiv:1112.3471, Section II.

\textbf{[4]} E. D. Demaine, J. Iacono and S. Langerman (2004). \href{https://erikdemaine.org/papers/Retroactive_SODA2004/}{Retroactive data structures}. \emph{Proceedings of the 15th ACM--SIAM Symposium on Discrete Algorithms}, 274--283.

\textbf{[5]} B. S. Arab and B. Glavic (2017). \href{https://www.usenix.org/conference/tapp17/technical-sessions/presentation/arab-poster}{Answering historical what-if queries with provenance, reenactment, and symbolic execution}. \emph{9th USENIX Workshop on the Theory and Practice of Provenance}.

\textbf{[6]} B. Ghazi, P. Kamath, R. Kumar, P. Manurangsi, A. Sekhari and C. Zhang (2023). \href{https://proceedings.mlr.press/v195/ghazi23a.html}{Ticketed learning--unlearning schemes}. \emph{Proceedings of Machine Learning Research} 195, 5110--5139.

\textbf{[7]} Y. Cherapanamjeri, S. Garg, N. Rajaraman, A. Sekhari and A. Shetty (2025). \href{https://proceedings.mlr.press/v291/cherapanamjeri25b.html}{The space complexity of learning-unlearning algorithms (extended abstract)}. \emph{Proceedings of Machine Learning Research} 291, 1185--1193.

\textbf{[8]} V. Gupta, C. Jung, S. Neel, A. Roth, S. Sharifi-Malvajerdi and C. Waites (2021). \href{https://proceedings.neurips.cc/paper_files/paper/2021/hash/87f7ee4fdb57bdfd52179947211b7ebb-Abstract.html}{Adaptive machine unlearning}. \emph{Advances in Neural Information Processing Systems} 34.

\textbf{[9]} N. Pashine, D. Hexner, A. J. Liu and S. R. Nagel (2019). \href{https://doi.org/10.1126/sciadv.aax4215}{Directed aging, memory, and nature's greed}. \emph{Science Advances} 5(12), eaax4215.\par}
{\small \textbf{[10]} \href{https://papers.ssrn.com/sol3/papers.cfm?abstract_id=1271270}{Assortment planning and inventory decisions under stockout-based substitution}. SSRN 1271270.

\textbf{[11]} S. Bongers et al. (2021). \href{https://arxiv.org/abs/1611.06221}{Foundations of structural causal models with cycles and latent variables}. \emph{Annals of Statistics} 49, Section 4.\par}
{\small\setlength{\parskip}{3pt}\textbf{[12]} E. M. Klimko and L. Sucheston (1968). \href{https://doi.org/10.1007/BF00536276}{On convergence of information in spaces with infinite invariant measure}.

\textbf{[13]} R. Zweim\"uller (2006). \href{https://doi.org/10.3934/dcds.2006.15.353}{Asymptotic orbit complexity of infinite measure preserving transformations}.

\textbf{[14]} I. Kontoyiannis and S. Verd\'u (2014). \href{https://doi.org/10.1109/TIT.2013.2291007}{Optimal lossless data compression. Non-asymptotics and asymptotics}, Theorems 3--4.

\textbf{[15]} M. Wallner. \href{https://arxiv.org/abs/1610.00541}{A half-normal distribution scheme for generating functions}, Section 3.4.

\textbf{[16]} P. Massart (1990). \href{https://doi.org/10.1214/aop/1176990746}{The tight constant in the Dvoretzky--Kiefer--Wolfowitz inequality}.\par}

\pagehead{79}{References and data}{Certification and reproducibility}
{\small\textbf{[17]} S. Okumura, Y. Suzuki and I. Takeuchi (2015). \href{https://arxiv.org/abs/1504.02870}{Quick sensitivity analysis for incremental data modification and its application to leave-one-out CV in linear classification problems}, Theorem 6 and Section 5.2.

\textbf{[18]} P. Sosnin, M. Wicker, J. Collyer and C. Tsay (2026). \href{https://www.jmlr.org/papers/v27/25-2206.html}{Abstract gradient training. A unified certification framework for data poisoning, unlearning, and differential privacy}. JMLR 27(128), 1--58.

\textbf{[19]} C. Elkan (2003). \href{https://cseweb.ucsd.edu/~elkan/kmeansicml03.pdf}{Using the triangle inequality to accelerate k-means}. ICML.

\textbf{[20]} J. Diquigiovanni, M. Fontana and S. Vantini (2022). \href{https://arxiv.org/abs/2106.01792}{Conformal prediction bands for multivariate functional data}. Journal of Multivariate Analysis.

\textbf{[21]} C. Bessiere, E. Hebrard, B. Hnich, Z. Kiziltan and T. Walsh (2006). \href{https://doi.org/10.1007/s10601-006-9001-9}{Filtering algorithms for the NValue constraint}. Constraints 11, 271--293.

\textbf{[22]} P. C. Marques F. (2023). \href{https://arxiv.org/abs/2303.02770}{Universal distribution of the empirical coverage in split conformal prediction}. arXiv:2303.02770.\par}

\topic{Reproducing the margin study}
The \texttt{margin8} directory in the accompanying archive contains the design, seed split, numerical panel, locked predictions, summary tables, analysis and 23 Lean declarations with replay records. Its sibling \texttt{bridge7} supplies the original solver. The private branch recorded the design at \texttt{6208511} and the forecast hashes at \texttt{d4a2853}. The second implementation in \texttt{margin8/replica} used design \texttt{d8ba2af} and predictions \texttt{93d4685}. We retained both original cutoffs. The stress tests reuse twelve held-out networks. The target interpolations and constructed graphs are separate diagnostics.

The instrumentation records the incumbent after each call to the shifted objective. We compared it with the unchanged full routine on 1,728 fixed probe pairs, checking exact equality of the selected index and the ordinary rescore. The gate was evaluated retrospectively on these recorded prefixes, so call savings are potential savings. Fresh native runs depend on the compiler, architecture and numerical environment. A read-only audit of the supplied numbers requires no solver build. A device interruption left seven native forecasts to regenerate before locking the predictions. We retained every seed and verified the completed input grid.

\topic{Data, code and proof records}
{\small The accompanying \texttt{Memory-Reproducibility.zip} contains the manuscript source, solver and analysis code, predictions, measurements, formal proofs and verification records. Its \texttt{accounting} directory covers the physical budget and paired search tests. The supplied outputs support independent arithmetic checks. Fresh native trajectories can depend on the numerical environment. No external replication is claimed.\par}

\pagehead{80}{References and replication}{Deletion, coding and placement}
{\small\setlength{\parskip}{3pt}\textbf{[23]} L. Gavalakis and I. Kontoyiannis (2021). \href{https://arxiv.org/abs/1912.05734}{Fundamental limits of lossless data compression with side information}. See Theorems 3.1--3.2 for bounds on optimal codelengths given side information. Equation (6) uses a fixed list with an allowed failure set.

\textbf{[24]} R. Durrett (2019). \href{https://sites.math.duke.edu/~rtd/PTE/PTE5_011119.pdf}{Probability. Theory and Examples}, fifth edition, Theorem 4.9.5 on the last visit to zero. The mass function on page 43 uses two boundary levels.

\textbf{[25]} J. Pitman (1999). \href{https://www.numdam.org/item/SPS_1999__33__388_0.pdf}{The distribution of local times of a Brownian bridge}. S\'eminaire de Probabilit\'es XXXIII, 388--394, especially equations (10)--(11). Page 62 derives the discrete normalization directly.

\textbf{[26]} J. Aaronson and K. K. Park (2009 preprint version). \href{https://arxiv.org/abs/0705.2148}{Predictability, entropy and information of infinite transformations}. Propositions 4.1 and 6.1 concern return information and normalized distributional limits.

\textbf{[27]} R. Ganian, I. Kanj, S. Ordyniak and S. Szeider (2018). \href{https://proceedings.mlr.press/v80/ganian18a/ganian18a.pdf}{Parameterized algorithms for the matrix completion problem}. Lemma 8 reduces distinct-row completion to clique cover in a compatibility graph, equivalently coloring its complement.

\textbf{[28]} X. Duan, M. George and F. Bullo. \href{https://motion.me.ucsb.edu/pdf/2017o-dgb.pdf}{Markov chains with maximum return time entropy for robotic surveillance}. Definition 6 averages return-time entropies under a stationary distribution.

\textbf{[29]} S. E. Marzen and J. P. Crutchfield (2015). \href{https://doi.org/10.3390/e17074891}{Informational and causal architecture of discrete-time renewal processes}. \textit{Entropy} 17, 4891--4917.

\textbf{[30]} S. E. Marzen and J. P. Crutchfield (2016). \href{https://arxiv.org/abs/1512.01859}{Statistical signatures of structural organization. The case of long memory in renewal processes}. See the past--future information for heavy-tailed renewal processes.

\textbf{[31]} A. S. Biswas, R. Rubinfeld and A. Yodpinyanee (2020). \href{https://doi.org/10.4230/LIPIcs.ITCS.2020.27}{Local access to huge random objects through partial sampling}. See Section 4 on height and first return in sampled Dyck paths.

\textbf{[32]} P. R. G. Mortimer and T. Prellberg. \href{https://arxiv.org/abs/1208.3061}{A bijection on bilateral Dyck paths} (2014 revision). Odd-height rises have the Narayana distribution.

\textbf{[33]} N. Charpenay, M. Le Treust and A. Roumy (2024). \href{https://doi.org/10.3390/e26040338}{Side information design in zero-error coding for computing}. \emph{Entropy} 26, 338, Definition 4.

\textbf{[34]} H. L. Hwang (1986). \href{https://doi.org/10.1016/0378-3758(86)90131-X}{On the structure of \((v,k,t)\) trades}. \emph{Journal of Statistical Planning and Inference} 13, 179--191.

\textbf{[35]} E. Ghorbani, S. Kamali, G. B. Khosrovshahi and D. Krotov (2020). \href{https://doi.org/10.37236/8367}{On the volumes and affine types of trades}. \emph{Electronic Journal of Combinatorics} 27(1), P1.29.

\textbf{[36]} F. C. Alcaraz and V. Rittenberg (2010). \href{https://arxiv.org/abs/0912.2963v2}{Shared information in stationary states at criticality}. Section 3, uniform Dyck paths.

\textbf{[37]} S. Verd\'u and T. Weissman (2008). \href{https://doi.org/10.1109/TIT.2008.929968}{The information lost in erasures}. \emph{IEEE Transactions on Information Theory} 54, 5030--5058.

\textbf{Full version of [7].} Y. Cherapanamjeri et al. (2025). \href{https://arxiv.org/abs/2506.13048}{The space complexity of learning-unlearning algorithms}, arXiv:2506.13048.\par}

\topic{Reproducing Sections 13--19}
The companion archive has two guides. Use the one in \texttt{deletion} for pages 41--65 and 75, and the one in \texttt{timing} for pages 66--74. Both folders contain a Lean replay script. The deletion export has separate external checks. The \texttt{audit} folder documents the second calculation, the six contributing logs and the limits of the review.

\end{document}